\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage[noadjust]{cite}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{fact}[theorem]{Fact}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\newtheorem{openproblem}[theorem]{Open Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\cC}{\mathcal{C}}

\newcommand{\cB}{\mathcal{B}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\rk}{r}
\newcommand{\ML}{\mathrm{ML}}
\newcommand{\mat}{\mathrm{mat}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\X}{\mathsf{X}}
\newcommand{\Zop}{\mathsf{Z}}
\newcommand{\Mop}{\mathsf{M}}
\newcommand{\Sbar}{\overline{S}}
\DeclareMathOperator{\charop}{char}
\DeclareMathOperator{\colsp}{col}
\DeclareMathOperator{\rank}{rank}

\tikzset{
  vtx/.style={circle,fill,inner sep=1.4pt},
  dir/.style={-{Stealth[length=2.2mm]}},
  faint/.style={black!30},
  bal/.style={very thick,green!45!black},
  unb/.style={very thick,red!75!black},
  sel/.style={very thick,blue!75!black},
  dealer/.style={very thick,dashed,black}
}
\newcommand{\fatsquare}{%
  \coordinate (v0) at (0,1.9); \coordinate (v1) at (1.9,1.9);
  \coordinate (v2) at (1.9,0); \coordinate (v3) at (0,0);
  \foreach \a/\b in {v0/v1,v1/v2,v2/v3,v3/v0}{%
    \draw[faint] (\a) to[bend left=32] (\b);
    \draw[faint] (\a) to[bend right=32] (\b);}}
\newcommand{\fatsquaredots}{%
  \fill (v0) circle (1.6pt); \node[above left,inner sep=1pt] at (v0) {$0$};
  \fill (v1) circle (1.6pt); \node[above right,inner sep=1pt] at (v1) {$1$};
  \fill (v2) circle (1.6pt); \node[below right,inner sep=1pt] at (v2) {$2$};
  \fill (v3) circle (1.6pt); \node[below left,inner sep=1pt] at (v3) {$3$};
  \node[inner sep=1pt] at (0.95,2.43) {$d$};}
\newcommand{\fatoctagon}{%
  \foreach \i in {0,...,7}{\coordinate (v\i) at ({90-45*\i}:2.0);}
  \foreach \i in {0,...,7}{\pgfmathtruncatemacro{\j}{mod(\i+1,8)}%
    \draw[faint] (v\i) to[bend left=30] (v\j);
    \draw[faint] (v\i) to[bend right=30] (v\j);}}
\newcommand{\fatoctagondots}{\foreach \i in {0,...,7}{\fill (v\i) circle (2pt);}}
\newcommand{\fatoctagoncodeword}{%
  \draw[sel] (v0) to[bend left=30] (v1);
  \draw[sel] (v1) to[bend right=30] (v2);
  \draw[sel] (v2) to[bend left=30] (v3);
  \draw[sel] (v3) to[bend right=30] (v4);
  \draw[sel] (v4) to[bend left=30] (v5);
  \draw[sel] (v5) to[bend right=30] (v6);
  \draw[sel] (v6) to[bend left=30] (v7);
  \draw[sel] (v7) to[bend right=30] (v0);}

\title{Doubly Exponentially Many Access Structures with Ideal Multilinear Secret Sharing Schemes}
\author{Oriol Farr\`as\\ {\small Universitat Rovira i Virgili, Tarragona, Spain}}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
In an ideal secret sharing scheme, each share has the same size as the secret. By the theorem of Brickell and Davenport, the access structures of ideal schemes are matroid ports, and the ports of representable matroids admit ideal linear schemes. While the number of matroid ports on $N$ parties is doubly exponential in $N$, only $2^{O(N^3)}$ of them admit ideal linear schemes. Multilinear schemes, in which the secret is a vector of field elements, are a natural generalization of linear schemes, and their ideal access structures are the ports of multilinear matroids. Prior to this work, no nontrivial bound on the number of these access structures was known.

We show that the number of access structures on $N$ parties that admit ideal multilinear schemes is doubly exponential: for every $N\ge7$, at least $2^{2^{\lfloor (N+1)/8\rfloor}}$ of them admit ideal multilinear schemes over every finite field. In terms of matroids, there are doubly exponentially many multilinear matroids. We also obtain doubly exponential families for which the characteristic of the field is prescribed.

Our schemes are explicit. They generalize the scheme of Benaloh and Rudich for undirected connectivity to gain graphs, whose edges are oriented and labelled with invertible matrices. The parties are the edges, the dealer chooses random labels at the vertices, and the share of an edge is the difference between the labels of its two ends, after one of them is multiplied by the matrix of the edge. If every cycle of the gain graph is either balanced or fixed-point-free, which we call a perfect gain graph, then the scheme is an ideal scheme for a port of the frame matroid of the gain graph. The main ingredient is a family of generalized permutation matrices, coming from the lamplighter group, for which a commutator along a cycle is the identity exactly for an arbitrary prescribed set of binary codewords. %We give short proofs based on Zaslavsky's theory of biased graphs, and self-contained proofs that only use basic linear algebra and elementary facts about finite fields.
\end{abstract}


\section{Introduction}\label{sec:intro}

In a secret sharing scheme~\cite{Bla79,Sha79,ISN93}, a \emph{dealer} distributes a secret among several parties by giving a share to each of them, in such a way that some predefined sets of parties, called \emph{authorized}, can recover the secret from their shares, while all the other sets obtain no information about it, in the information-theoretic sense. The family of the authorized sets is the \emph{access structure} of the scheme. Secret sharing schemes are a basic tool in cryptography; see~\cite{Bei25} for a survey. In this work, we study a structural question about them: which access structures, and how many of them, admit schemes in which the shares are as small as possible compared with the secret.

The share of every party that belongs to some minimal authorized set is at least as large as the secret~\cite{KGH}. The schemes in which all the shares have the size of the secret are called \emph{ideal}, and so are the access structures that admit them. More generally, the \emph{information ratio} of a scheme is the ratio between the size of its largest share and the size of the secret. These notions compare the shares with the secret, and they put no restriction on the length of the secret itself. In the ideal schemes that we present, the secrets, and hence the shares, are extremely long. So our results are about the expressive power of ideal multilinear schemes, and not about schemes to be used in practice. We next describe some relevant previous works.

\paragraph{The size of the shares.} The current best schemes for general access structures have shares of exponential size in the number of parties~\cite{LV18,ABFNP19,ABNP20,AN21,ABL24,Nir26}, while the best lower bound on the information ratio is only $\Omega(n/\log n)$ for $n$ parties~\cite{Csi94}. In \emph{linear} schemes, the secret is an element of a finite field, and the shares are vectors whose entries are linear functions of the secret and of random field elements. Most access structures require linear schemes with shares of exponential size~\cite{BGW99,RBG01,BF20}. So it is natural to look for families of access structures that admit much better schemes, and to study how much can be gained with schemes that are not linear. Access structures defined by graphs illustrate the first problem. The scheme of Benaloh and Rudich~\cite{BR89} is an ideal linear scheme for undirected connectivity, in which the parties are the edges of a graph and the authorized sets are those that connect two fixed vertices, while for directed connectivity Beimel and Paskin~\cite{BP08} proved superpolynomial lower bounds on the share size of linear schemes; see also~\cite[Section~10.3.4]{Bei25}.

\paragraph{Ideal access structures.} Brickell and Davenport~\cite{BD91} showed a fruitful connection between ideal schemes and matroids: every ideal access structure is a \emph{matroid port}, that is, its minimal authorized sets are the sets $C\setminus\{d\}$, where $C$ runs over the circuits that contain a fixed element $d$ of some matroid (Section~\ref{sec:matroids}). Conversely, if the matroid is representable over a finite field, then its ports admit ideal linear schemes~\cite{Bri89,BD91}. These two conditions do not coincide, and the characterization of the ideal access structures is a long-standing open problem~\cite{Mat99,MP10,Bei25,BBFMtech}. The ports of the V\'amos matroid are not ideal~\cite{Sey92}, and there are infinitely many matroids with this property~\cite{Mat99}. The access structures that are not matroid ports require information ratio at least $3/2$~\cite{MP10}. The problem has been solved for schemes in which the secret and every share take $k$ values, with $k\in\{2,3\}$~\cite{BC94,Mat93,GJ98} and $k\in\{4,6\}$~\cite{BBFMtech,KK26}, and within some families of access structures~\cite{BD91,BDSV95,BTW05,PS00,FMP12}. It is open even for the access structures whose minimal authorized sets have at most three parties~\cite{Mat99,MP09,Far20}.

\paragraph{Linear and multilinear schemes.} In \emph{multilinear} schemes, the secret is a vector of $k$ field elements, instead of a single one~\cite{BK94,BI93,Dij94,BBPT14}. The access structures that admit ideal multilinear schemes are the ports of the \emph{multilinear} matroids, which are represented by families of $k$-dimensional subspaces of a vector space (Theorem~\ref{thm:ports}). Multilinear schemes are more powerful than linear ones. In the ideal case, Simonis and Ashikhmin~\cite{SA98} showed that the ports of the non-Pappus matroid admit ideal multilinear schemes, but no ideal linear schemes. This matroid is not representable over any field, because of Pappus's theorem, but it is representable over non-commutative division rings, and its multilinear representations fit in the framework of the skew partial fields of Pendavingh and van Zwam~\cite{Pen13}. Other separations in the ideal case were given in~\cite{BBPT14,Ben16,BBFP21}, and Mat\'u\v{s} and Ben-Efraim~\cite{MB20} showed that a Dowling geometry of rank at least $3$ of a group $H$ is the matroid of an ideal scheme if and only if $H$ is a Frobenius complement, and that it is then multilinear; it is not linear if $H$ is not cyclic. All these separations concern specific access structures or small families. For schemes that are not ideal, much more is known: doubly exponentially many access structures admit multilinear schemes with constant information ratio, for very long secrets, while most of them require exponential information ratio in linear schemes~\cite{AA18,BF20}. For ideal schemes, as observed in~\cite{BBFMtech}, no nontrivial bound on the number of access structures that admit ideal multilinear schemes was known.

\subsection{Our Results}\label{sec:results}

The number of matroids on $n$ labelled elements is $2^{2^{(1+o(1))n}}$~\cite{Knu74,BPvdP15}. So at most $2^{2^{(1+o(1))N}}$ access structures on $N$ parties are ideal, and the number of matroid ports is also doubly exponential in $N$~\cite{Far20}. Ideal linear schemes are much more restricted. A theorem of Nelson~\cite{Nel18} states that at most $2^{n^3/4}$ matroids on $n\ge12$ elements are representable over some field, so, for $N\ge11$, at most $2^{(N+1)^3/4}$ access structures on $N$ parties admit an ideal linear scheme over some finite field. For ideal multilinear schemes whose secrets are vectors of $k$ elements of $\F_q$, counting the matrices that define the schemes, as in~\cite{BGW99}, gives the bound $2^{O(k^2N^2\log q)}$, which is useless if $k$ is not bounded. This leads to the question that motivates this work.

\begin{quote}
\emph{Is the number of access structures that admit ideal multilinear schemes exponential, as for linear schemes, or doubly exponential, as the trivial upper bound for ideal schemes allows?}
\end{quote}

Our main result is that it is doubly exponential, even if the field is fixed in advance.

\begin{theorem}\label{thm:main}
Let $N\ge7$. There is a family of at least $2^{2^{\lfloor (N+1)/8\rfloor}}$ access structures on $N$ parties such that each of them admits an ideal multilinear secret sharing scheme over every finite field $\F_q$.
\end{theorem}

Since $2^{\lfloor(N+1)/8\rfloor}>(N+1)^3/4$ for $N\ge167$, for these values of $N$ this single family is already larger than the set of all the access structures on $N$ parties that admit an ideal linear scheme over some finite field. So, from the point of view of ideal schemes, the gap between linear and multilinear schemes is the gap between exponentially many and doubly exponentially many access structures. By contrast, the access structures that admit ideal \emph{linear} schemes over every finite field form a very small family: they are the ports of the regular matroids, and there are at most $2^{O(N^2)}$ of them (Section~\ref{sec:related}).

Theorem~\ref{thm:main} can also be stated in terms of matroids. A matroid is \emph{multilinear} if, for some $k\ge1$, it is \emph{$k$-linear} over some field, that is, representable by a family of $k$-dimensional subspaces of a vector space (Definition~\ref{def:klinear}).

\begin{corollary}\label{cor:matroids}
For every $n\ge8$ there are at least $2^{2^{\lfloor n/8\rfloor}}$ connected matroids on $n$ labelled elements that are multilinear over every field. Hence the number $\ML(n)$ of multilinear matroids on $n$ labelled elements satisfies $\log_2\log_2\ML(n)\ge\frac n8-O(1)$.
\end{corollary}

In particular, no upper bound of the form $2^{\mathrm{poly}(n)}$ holds for multilinear matroids, in contrast with Nelson's bound for linear ones. Moreover, every matroid that is multilinear over a finite field is entropic, so there are also doubly exponentially many entropic matroids. A variant of our construction improves the constant $\frac18$ to $\frac{\log_23}{12}\approx0.132$ (Remark~\ref{rem:ternary}).

The proof is constructive, and its main tool is a family of schemes of independent interest. A \emph{gain graph} is a graph whose edges are oriented and labelled by invertible $k\times k$ matrices $g_e$, the \emph{gains}. A cycle is \emph{balanced} if the product of the gains along it is the identity matrix $I$, and \emph{fixed-point-free} if this product minus $I$ is invertible. The gain graph is \emph{perfect} if each of its cycles is of one of these two kinds. We write $e^-$ and $e^+$ for the tail and the head of an edge $e$.

\begin{theorem}[see Theorem~\ref{thm:gainscheme}]\label{thm:introgain}
Let $(H,g)$ be a perfect gain graph with gains in $\GL_k(\F_q)$, and let $d$ be an edge of $H$. Consider the scheme in which the parties are the other edges of $H$, the dealer chooses labels $\rho_v\in\F_q^k$ for the vertices $v$ of $H$, uniformly at random subject to $\rho_{d^-}g_d-\rho_{d^+}$ being the secret, and the share of an edge $e$ is $\rho_{e^-}g_e-\rho_{e^+}$. This is an ideal multilinear scheme over $\F_q$. Its access structure is the port at $d$ of the frame matroid of $(H,g)$, and the scheme gives a $k$-linear representation of this matroid over $\F_q$.
\end{theorem}

If $k=1$ and all the gains are $1$, this is the scheme of Benaloh and Rudich~\cite{BR89}, and for $k=1$ it is the scheme given by the known linear representations of the frame matroids of gain graphs~\cite{Dow73,Zas03}. Frame matroids were introduced by Zaslavsky~\cite{Zas89,Zas91} (Section~\ref{sec:graphs}). To prove Theorem~\ref{thm:main}, we construct perfect gain graphs with matrix gains whose sets of balanced cycles can be prescribed in doubly exponentially many ways.

Finally, by combining our gain graphs with small matroids, we can prescribe the characteristic of the fields over which the schemes exist.

\begin{theorem}\label{thm:char}
\begin{enumerate}[label=(\alph*)]
\item Let $p$ be a prime and $N\ge2p+9$. There are at least $2^{2^{\lfloor(N-2p-1)/8\rfloor}}$ access structures on $N$ parties each of which admits an ideal multilinear scheme over $\F_q$ if and only if $q$ is a power of $p$.
\item Let $N\ge13$. There are at least $2^{2^{\lfloor(N-5)/8\rfloor}}$ access structures on $N$ parties each of which admits an ideal multilinear scheme over $\F_q$ if and only if $q$ is odd.
\end{enumerate}
\end{theorem}

\subsection{Our Techniques}\label{sec:techniques}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,every node/.style={font=\small}]
\node[vtx,label=left:{$\rho_x$}] (x) at (0,0) {};
\node[vtx,label=right:{$\rho_y$}] (y) at (3.2,0) {};
\node[vtx,label=above:{$\rho_w$}] (w) at (1.6,2.2) {};
\draw[dealer,dir] (x) -- node[below] {$d$, gain $g_d$} (y);
\draw[very thick,dir] (y) -- node[right] {$e_1$, gain $g_1$} (w);
\draw[very thick,dir] (w) -- node[left] {$e_2$, gain $g_2$} (x);
\node at (1.6,-1.4) {(a)};
\end{tikzpicture}
\hspace{1.2cm}
\begin{tikzpicture}[scale=0.95,every node/.style={font=\small}]
\fatoctagon
\fatoctagoncodeword
\fatoctagondots
\draw[black!55,thin] (86:2.6) arc (86:4:2.6);
\draw[black!55,thin] (-4:2.6) arc (-4:-86:2.6);
\draw[black!55,thin] (-94:2.6) arc (-94:-176:2.6);
\draw[black!55,thin] (-184:2.6) arc (-184:-266:2.6);
\node at (45:3.15) {$T_x\X$};
\node at (-45:3.15) {$T_x\Zop$};
\node at (-135:3.15) {$T_x\X^{-1}$};
\node at (-225:3.15) {$T_x\Zop^{-1}$};
\node[align=center] at (0,0) {\small product along\\ \small the thick cycle:\\[2pt] $[T_x\X T_x,\Zop]$};
\node[above] at (v0) {\small $0$};
\node at (0,-3.55) {(b)};
\end{tikzpicture}
\caption{(a) The scheme on a gain graph. The dealer chooses random labels $\rho_x,\rho_y,\rho_w$ with $\rho_xg_d-\rho_y=s$, and the share of an edge $e$ is $\sigma_e=\rho_{e^-}g_e-\rho_{e^+}$. The parties $e_1,e_2$ recover the secret if the triangle is balanced, $g_dg_1g_2=I$, and they learn nothing if $g_dg_1g_2$ is fixed-point-free. If $g_dg_1g_2$ is neither, they may learn partial information about the secret (Example~\ref{ex:leak}). (b) The fat cycle $H_8$, in which the outer and the inner edge at each position have the letters $0$ and $1$, and the long cycle of the codeword $x^{(4)}=01010101$ for $x=(0,1)$. Before the lock, the gains along the four blocks multiply to $T_x\X$, $T_x\Zop$, $T_x\X^{-1}$ and $T_x\Zop^{-1}$, so the gain of the cycle is the commutator $[T_x\X T_x,\Zop]$, which is $I$ if $x\in S$ and $\zeta I$ otherwise.}\label{fig:tech}
\end{figure}

\paragraph{Schemes for gain graphs.} In the scheme of Theorem~\ref{thm:introgain}, illustrated in Figure~\ref{fig:tech}(a), the parties can walk around a cycle $C$ and compute from their shares the vector $\rho_v(g_C-I)$ for a vertex $v$ of $C$, where $g_C$ is the product of the gains along $C$. If $C$ is balanced, it behaves as in the scheme of Benaloh and Rudich~\cite{BR89}, in which a set of edges is authorized if and only if it contains a path between the ends of $d$. If $C$ is fixed-point-free, its shares reveal $\rho_v$, and hence the labels of all the vertices of $C$. So, in a perfect gain graph, a set $A$ of parties is authorized if and only if $A$ contains a path that closes a balanced cycle with $d$, or each end of $d$ is joined by $A$ to an unbalanced cycle, and otherwise $A$ learns nothing about the secret. For $k=1$, every gain graph is perfect. For $k\ge2$, the scheme of a gain graph that is not perfect can leak partial information (Example~\ref{ex:leak}). So our task is to construct perfect gain graphs with matrix gains whose balanced cycles are prescribed. Note that the access structure depends on the gains: it is not determined by the underlying directed graph, and it is not the directed connectivity access structure of this graph.

\paragraph{The fat cycle and a code.} We take a cycle of length $t$ and replace every edge by two parallel edges, with the letters $0$ and $1$ (Figures~\ref{fig:tech}(b) and~\ref{fig:fat}). A \emph{long cycle} uses one edge between each pair of consecutive vertices, so the long cycles correspond to the binary words of length $t$. For a set $B$ of words, any two of which differ in at least two positions, we declare the long cycles of the words of $B$ balanced and all the other cycles unbalanced. This defines a biased graph, whose frame matroid $M_B$ has a port $\Gamma_B$, and different sets $B$ define different access structures (Lemma~\ref{lem:distinct}). We use the code $\cC$ of the words $x^{(4)}$ in which a word $x\in\Z_2^m$ is written four times, so $t=4m$, and the sets $\cC_S=\{x^{(4)}:x\in S\}$ for all $S\subseteq\Z_2^m$. This gives $2^{2^m}$ access structures $\Gamma_S$ on $8m-1$ parties. The question is whether every set $\cC_S$ is the set of balanced long cycles of a perfect gain graph on the fat cycle. Commuting gains, and in particular nonzero field elements, cannot do this: they satisfy a ``rectangle rule'' that forces many relations among the sets of balanced codewords (Remark~\ref{rem:rectangle}).

\paragraph{The commutator trick.} With non-commuting matrices, the order of the factors matters. We construct matrices for which the product of the gains along the long cycle of $x^{(4)}$ is a commutator
\[
(T_x\X)(T_x\Zop)(T_x\X^{-1})(T_x\Zop^{-1})=\big[\,T_x\X T_x,\ \Zop\,\big],
\]
as in Figure~\ref{fig:tech}(b). The matrices act on a vector space with one basis vector for each configuration of a toy machine, which consists of an array of $2^m$ cells, indexed by $\Z_2^m$, and a pointer to one of them (Figure~\ref{fig:machine}). The matrix $T_x$ moves the pointer by $x$, so that $T_x^2=I$, the matrix $\X$ increments the cell under the pointer, and $\Zop$ multiplies by a power of a root of unity $\zeta$ whose exponent is the total content of the cells at the offsets $x\notin S$ from the pointer. The commutator increments the cell at offset $x$, applies the phase, decrements the cell and removes the phase. So it is the identity if $x\in S$, and $\zeta$ times the identity otherwise (Lemma~\ref{lem:key}). The permutations of the configurations given by $T_x$ and $\X$ generate the lamplighter group (Remark~\ref{rem:lamplighter}), and using commutators to test a condition is an old trick in computational complexity, which goes back to Barrington~\cite{Bar89}. All our matrices are generalized permutation matrices, and for every product $\Mop$ of them, $\Mop^{2c^2}=I$, where $c$ is the order of $\zeta$ (Lemma~\ref{lem:exponent}).

\paragraph{The lock.} Finally, we multiply every gain by a power $\theta^w$ of a field element $\theta$ of large multiplicative order. The integer exponents $w$, which are built from distinct powers of $2$, are chosen so that they add up to $0$ exactly along the long cycles of the codewords. Since $\Mop^{2c^2}=I$, this makes every other cycle fixed-point-free, so the gain graph is perfect (Theorem~\ref{thm:realize}). Over a finite field $\F_q$, we take $\zeta=-1$ if $q$ is odd and a cube root of unity if $q$ is even, and an element $\theta$ of large order in an extension field $\F_{q^a}$, with $a=O(m)$. A scheme over $\F_{q^a}$ can be read as a scheme over $\F_q$, with $a$ times longer secrets and shares (Lemma~\ref{lem:restrict}). This proves Theorem~\ref{thm:main}. Over $\Q$ we take $\zeta=-1$ and $\theta=2$, which gives Corollary~\ref{cor:matroids}.

\paragraph{Prescribed fields.} To prove Theorem~\ref{thm:char}, we glue to the fat cycle, by a parallel connection, a small matroid of rank $3$ that is multilinear exactly over the desired fields. In terms of schemes, the share of one party is shared again, with a scheme for a small access structure. We show that, for the small matroids that we use, $k$-linear representations are no more flexible than linear ones (Lemma~\ref{lem:rigid}).

\paragraph{Two kinds of proofs.} We present short proofs based on Zaslavsky's theorem on the frame matroids of biased graphs (Theorem~\ref{thm:zaslavsky}). For readers who are not familiar with biased graphs, Appendix~\ref{app:elementary} contains self-contained proofs of the results that we need, which only use linear algebra.

\subsection{Related Work}\label{sec:related}

\paragraph{Frame matroids and gain graphs.} Zaslavsky developed the theory of gain graphs, of biased graphs and of their frame matroids~\cite{Zas82,Zas89,Zas91,Zas94,Zas03}; see Section~\ref{sec:graphs} for the definitions. Frame matroids generalize graphic matroids, and they include the bicircular matroids, the frame matroids of signed graphs~\cite{Zas82}, and the Dowling geometries~\cite{Dow73}, which, together with the projective geometries, are universal in the sense of Kahn and Kung~\cite{KK82}. If the gains belong to the multiplicative group of a field $\F$, then the frame matroid is linear over $\F$~\cite{Dow73,Zas03}, and its ports admit ideal linear schemes (Section~\ref{sec:known}). For $k\ge2$, the group $\GL_k(\F)$ of our gains is not commutative, so it is not a subgroup of the multiplicative group of a field, and not every gain graph over it is perfect. For perfect gain graphs over $\GL_k(\F)$, we obtain $k$-linear representations of their frame matroids (Theorem~\ref{thm:gainscheme}). This extends the representations of frame matroids over division rings~\cite{Zas03}, and the multilinear representations of the Dowling geometries of Frobenius complements~\cite{MB20} (Remark~\ref{rem:frame}). Not every biased graph comes from a gain graph; see DeVos, Funk and Pivotto~\cite{DFP14} for this question. Our biased graphs come from gain graphs with matrix gains which, in addition, are perfect.

\paragraph{Ideal schemes and matroids.} The matroids defined by the ideal schemes in which the secret and every share take $k$ values are called \emph{$k$-entropic}~\cite{Mat99,MP10}; they were also called secret-sharing matroids~\cite{Sey92} and partition representable matroids~\cite{Mat99}, and their representations correspond to the almost affine codes of~\cite{SA98}. The access structures of these schemes, called $k$-ideal, are the ports of the matroids representable over $\F_2$ for $k=2$~\cite{BC94,Mat93,GJ98}, and over $\F_3$ for $k=3$~\cite{BC94,Mat93}. In particular, the family of the access structures that admit ideal linear schemes over every finite field is very restrictive: it is the family of the ports of regular matroids, which coincides with the family of the access structures that are $2$-ideal and $3$-ideal, and, by~\cite{BBFMtech}, with the family of $6$-ideal access structures. It has at most $2^{O(N^2)}$ members on $N$ parties, because the matroids on $n$ elements that are linear over $\F_2$ are given by binary matrices with at most $n$ rows and $n$ columns. Our access structures admit ideal multilinear schemes over every finite field, but, by the same counting over $\F_2$ and $\F_3$, most of them are neither $2$-ideal nor $3$-ideal if $N$ is large. For $k=9$~\cite{SA98} and $k=25$~\cite{BBFP21}, there are access structures that admit $k$-ideal multilinear schemes but no $k$-ideal linear scheme.

\paragraph{Representations of matroids.} Several kinds of representations of matroids are relevant to secret sharing; see~\cite{BBFP21,BFP25} for a detailed discussion. Multilinear matroids are also called folded linear~\cite{BBFP21,BFP25}. Every linear matroid is multilinear, and every matroid that is multilinear over a finite field is entropic. A matroid is \emph{algebraic} if it is represented by a family of elements of a field extension, with the transcendence degree as rank function; linear matroids are algebraic, algebraic matroids are almost entropic~\cite{Mat24}, and multilinear matroids need not be algebraic~\cite{Ben16}. Necessary conditions for these representations are given by rank inequalities, such as the Ingleton inequality~\cite{Ing71rep}, and by extension properties, such as the common information property~\cite{DFZ09,BBFP21}, the Ingleton--Main property~\cite{IM75} and the Ahlswede--K\"orner property~\cite{BFP25}. With these tools, the matroids on eight elements have been almost completely classified~\cite{MR08,Boll18,BBFP21}, and many matroids on nine elements have been studied in~\cite{BFP25}. In general, deciding whether a matroid is multilinear is undecidable~\cite{KY22}, and so is deciding whether it is entropic~\cite{KY26}. For linear matroids over a fixed finite field, one looks for the list of excluded minors, which Rota~\cite{Rota70} conjectured to be finite; a proof was announced in~\cite{GGW14}. The complete lists are known for $\F_2$~\cite{Tut58}, $\F_3$~\cite{Bix79,Sey79} and $\F_4$~\cite{GGK00}, and the characterizations of $k$-ideal access structures cited above are based on them. Mat\'u\v{s}~\cite{Mat18} conjectured that, for every $k$, the class of $k$-entropic matroids also has finitely many excluded minors.

\paragraph{Ports of matroids.} Farr\`as~\cite{Far20} estimated the number of matroid ports, and deduced by a counting argument that some of them require large information ratio in multilinear schemes with short secrets~\cite[Theorem~5.4]{Far20}. Theorem~\ref{thm:main} shows that the length of the secret must play a role in it. For the ports of matroids of rank~$3$, he constructed linear schemes with information ratio at most the number of parties. Our matroids have rank about half the number of elements, and rank~$3$ is too small for a counting separation like ours, since there are at most $2^{\binom n3}$ matroids of rank~$3$ on $n$ elements. We discuss the case of rank~$3$ in Remark~\ref{rem:rank3}.

\paragraph{The power of amortization.} The phenomenon behind our results is the power of amortization: some access structures admit schemes with much smaller information ratio when the secret is long. This was already shown for conditional disclosure of secrets (CDS)~\cite{GIKM00,AARV21}: Applebaum and Arkis~\cite{AA18} constructed CDS protocols for every predicate in which every message has at most four bits per bit of the secret. Consequently~\cite{AA18,ABFNP19,BF20}, all the $N/2$-partite access structures, in which the $N$ parties are split into $N/2$ pairs, every set of more than $N/2$ parties is authorized, and the other authorized sets contain exactly one party of each pair~\cite[Section~4.6]{Bei25}, admit multilinear schemes with information ratio at most $5$, for doubly exponentially long secrets. There are $2^{2^{N/2}}$ such access structures, and almost all of them require information ratio $2^{\Omega(N)}$ in every linear scheme~\cite{BF20}. That family is larger than ours, but our access structures admit schemes with information ratio $1$. Both constructions use secrets of doubly exponential length.

\paragraph{Bounds on the size of the shares.} Liu and Vaikuntanathan~\cite{LV18} constructed the first schemes with share size $2^{cn}$, with $c<1$, for all access structures on $n$ parties. After a sequence of improvements~\cite{ABFNP19,ABNP20,AN21,ABL24}, the best upper bounds are $2^{0.496n+o(n)}$ in general and $2^{0.5n+o(n)}$ for linear schemes~\cite{Nir26}. The latter is optimal for almost all access structures~\cite{BGW99,BFMP17}, and there are explicit access structures that require information ratio $2^{\Omega(n)}$ in linear schemes~\cite{PR18}. The lower bounds for general schemes are obtained from information inequalities by linear programming~\cite{Csi94,PVY13,FKMP20}, and with inequalities on a bounded number of variables this method can only give polynomial lower bounds~\cite{Csi94,BO11,MPY16}. Rank inequalities and extension properties have also been used to prove that some matroid ports are not ideal, or are far from being ideal~\cite{BLP08,BBFP21,BFP25,GuRo2019}. These methods do not show that our access structures admit no ideal linear scheme: the matroids that we construct are multilinear, so they satisfy every linear rank inequality and the common information property~\cite{BFP25}. This is why we prove it by counting.

\subsection{Open Problems}\label{sec:open}

Let $\mat(n)$ be the number of matroids on $n$ labelled elements, and recall that $\ML(n)$ is the number of multilinear ones. We do not know an upper bound substantially better than the trivial one, $\ML(n)\le\mat(n)=2^{2^{(1+o(1))n}}$. Hence, by Corollary~\ref{cor:matroids},
\[
\frac18\ \le\ \liminf_{n\to\infty}\frac{\log_2\log_2\ML(n)}{n}\ \le\ \limsup_{n\to\infty}\frac{\log_2\log_2\ML(n)}{n}\ \le\ 1 ,
\]
and the ternary variant of Remark~\ref{rem:ternary} improves the lower bound to $\frac{\log_23}{12}$. Multilinear matroids form a class that is closed under minors, and none of them has the V\'amos matroid as a minor, because multilinear matroids satisfy the Ingleton inequality while the V\'amos matroid does not. Mayhew, Newman, Welsh and Whittle~\cite{MNWW11} conjectured that, for every sparse paving matroid $N_0$, asymptotically almost all matroids have an $N_0$-minor. Since the V\'amos matroid is sparse paving, this conjecture would imply that almost all matroid ports are not ideal~\cite{Far20}, and in particular that $\ML(n)=o(\mat(n))$. Pendavingh and van der Pol~\cite{PvdP15} proved the conjecture for several matroids $N_0$, but all of those matroids are linear, so these cases do not bound $\ML(n)$.

\begin{openproblem}\label{op:count}
Is $\log_2\log_2\ML(n)=(1-o(1))\,n$? Is $\ML(n)=o(\mat(n))$? In secret sharing terms: do almost all matroid ports fail to admit ideal multilinear schemes?
\end{openproblem}

In our construction each coordinate of $x$ is read four times. A coordinate with an alphabet of size $s$ costs $4s$ edges and contributes $\log_2s$ bits, and $\frac{\log_2s}{4s}$ is maximal for $s=3$. Reading each coordinate only twice does not work with gains of the same kind (Remark~\ref{rem:fourblocks}).

\begin{openproblem}\label{op:constant}
Can the constant $\frac{\log_23}{12}$ be improved, with other gadgets or with graphs other than fat cycles?
\end{openproblem}

Our schemes have secrets of $2^{2^{\Theta(N)}}$ bits, while the bound $2^{O(k^2N^2\log q)}$ of Section~\ref{sec:results} only implies that, over a fixed field $\F_q$, most of them need secrets of $k=2^{\Omega(N)}$ field elements. The secrets are long because our gains act on a vector space with one coordinate for every configuration of a machine with $2^m$ cells (Section~\ref{sec:gadget}).

\begin{openproblem}\label{op:length}
Does every access structure $\Gamma_S$ with $S\subseteq\Z_2^m$ admit an ideal multilinear scheme with secrets of $2^{O(N)}$ field elements?
\end{openproblem}

By Lemma~\ref{lem:klinear}, whether a matroid is multilinear over a finite field only depends on the characteristic of the field. We realized the sets $\{p\}$, all odd primes, and all primes, each one by doubly exponentially many access structures, and, by Lemma~\ref{lem:parallel}, the sets that can be realized are closed under intersection. For linear representability over arbitrary fields, Kahn~\cite{Kah82} showed that every finite set of primes, and every cofinite set of primes together with $0$, is the set of characteristics of the fields over which some matroid is representable.

\begin{openproblem}\label{op:fields}
Which sets of primes are of the form
\[
\{p:\ \Gamma\text{ admits an ideal multilinear scheme over }\F_p\}
\]
for some access structure $\Gamma$?
\end{openproblem}

\subsection{Organization}

In Section~\ref{sec:prelim}, we present the preliminaries on secret sharing schemes, matroids, graphs, gain graphs and biased graphs, including Zaslavsky's theorem on frame matroids, and we recall the known ideal schemes for graphs and for gain graphs with gains in a field. Our contributions start in Section~\ref{sec:gains}, where we present ideal multilinear schemes for perfect gain graphs with matrix gains (Theorem~\ref{thm:gainscheme}). In Section~\ref{sec:fat}, we study the fat cycle, its biased graphs and the access structures $\Gamma_B$, and we define the code that we use. In Section~\ref{sec:gadget}, we construct the gains, and in Section~\ref{sec:proofs} we prove Theorem~\ref{thm:main} and Corollary~\ref{cor:matroids}. In Section~\ref{sec:char}, we prove Theorem~\ref{thm:char}. Appendix~\ref{app:elementary} contains self-contained proofs, without Zaslavsky's theorem, of the results of Sections~\ref{sec:gains} and~\ref{sec:fat} that we need, and Appendix~\ref{app:algebra} contains the facts about finite fields that we use. Remarks titled ``More algebra'' point out connections with more advanced algebraic tools, and shorter proofs that use them. With Appendix~\ref{app:elementary} instead of Zaslavsky's theorem, the paper only uses basic linear algebra, elementary facts about finite fields, and the results on matroids and ideal schemes recalled in Section~\ref{sec:matroids}.

\section{Preliminaries}\label{sec:prelim}

We present the preliminaries in five subsections. First, we fix the notation and recall three facts from linear algebra. Then we define secret sharing schemes, following~\cite{Bei25,BBFMtech}, and multilinear schemes. Thereafter, we recall the definitions and results on matroids that we need, including the connection between ideal multilinear schemes and multilinear matroids. Then we introduce the notation on graphs, gain graphs and biased graphs, and we recall Zaslavsky's theorem on frame matroids. Finally, we recall the known ideal schemes for graphs and for gain graphs with gains in a field. All the results in this section are known; our contributions start in Section~\ref{sec:gains}.

\subsection{Notation and Linear Algebra}

Throughout, $\F$ and $\K$ denote fields and $\F_q$ is a finite field with $q$ elements, where $q$ is a prime power. We write $[s]=\{1,\dots,s\}$ and $\Z_s$ for the integers modulo $s$. Vectors are row vectors, $\F^D=\F^{1\times D}$, and matrices act on them from the right, $u\mapsto uA$. For a matrix $A\in\F^{D\times k}$ we write $\colsp(A)\subseteq\F^{D\times1}$ for its column space and $\rank(A)=\dim\colsp(A)$, which is also the dimension of its row space. For matrices $A_1,\dots,A_s$ with the same number of rows, $[A_1|\cdots|A_s]$ is the matrix obtained by placing them side by side. We write $I$ for an identity matrix and $\GL_k(\F)$ for the group of invertible $k\times k$ matrices over $\F$. All the facts about finite fields that we need are collected in Appendix~\ref{app:algebra}.

We use three facts from linear algebra. Let $A\in\F^{D\times k}$ and $A'\in\F^{D\times k'}$.
\begin{enumerate}[label=(L\arabic*)]
\item\label{L:nullity} (Rank and nullity.) $\dim\{u\in\F^D:\ uA=0\}=D-\rank(A)$.
\item\label{L:grassmann} (Grassmann's formula.) For subspaces $U,U'$ of a vector space, $\dim(U+U')+\dim(U\cap U')=\dim U+\dim U'$. In particular $\rank[A|A']=\rank(A)+\rank(A')-\dim\big(\colsp(A)\cap\colsp(A')\big)$.
\item\label{L:dual} $\colsp(A)\subseteq\colsp(A')$ if and only if every $u\in\F^D$ with $uA'=0$ satisfies $uA=0$.
\end{enumerate}
To see~\ref{L:dual}, note that $\{u: u[A'|A]=0\}\subseteq\{u:uA'=0\}$, and by~\ref{L:nullity} these spaces are equal if and only if $\rank[A'|A]=\rank(A')$, that is, if and only if $\colsp(A)\subseteq\colsp(A')$.

\begin{definition}[Fixed-point-free matrices]\label{def:fpf}
A matrix $g\in\GL_k(\F)$ is \emph{fixed-point-free} if $vg\neq v$ for every nonzero $v\in\F^k$, that is, if $g-I$ is invertible.
\end{definition}

For $k=1$, a nonzero field element $g$ is fixed-point-free if and only if $g\neq1$. For larger $k$, a matrix can be different from $I$ without being fixed-point-free. For instance, a scalar matrix $\lambda I$ is fixed-point-free if and only if $\lambda\neq1$, while a permutation matrix is never fixed-point-free, because it fixes the vector $(1,\dots,1)$.

\subsection{Secret Sharing Schemes}

In this subsection, we present the definition of secret sharing schemes from~\cite{Bei25}, as in~\cite{BBFMtech}, and the multilinear schemes, which are the focus of this work.

\begin{definition}[Access structures]\label{def:access}
Let $P$ be a finite set of parties. A collection $\Gamma\subseteq2^P$ is \emph{monotone} if $B\in\Gamma$ and $B\subseteq C\subseteq P$ imply that $C\in\Gamma$. An \emph{access structure} is a monotone collection $\Gamma\subseteq2^P$ of non-empty subsets of $P$. Sets in $\Gamma$ are called \emph{authorized}, and sets not in $\Gamma$ are called \emph{unauthorized}. A party is \emph{redundant} if it belongs to no minimal authorized set, and $\Gamma$ is \emph{connected} if it has no redundant parties.
\end{definition}

\begin{definition}[Secret sharing schemes]\label{def:sss}
Let $K$ be a finite set of secrets, $|K|\ge2$. A \emph{secret sharing scheme} with set of parties $P$ is a pair $\Sigma=\langle\Pi,\mu\rangle$, where $\mu$ is a probability distribution on a finite set $R$, and $\Pi$ is a mapping from $K\times R$ to $\prod_{i\in P}K_i$, where $K_i$ is called the \emph{share domain} of party $i$. A dealer distributes a secret $s\in K$ by first choosing $r\in R$ according to $\mu$, then computing the vector of shares $\Pi(s,r)=(sh_i)_{i\in P}$, and giving $sh_i$ to party $i$. For $A\subseteq P$, let $\Pi_A(s,r)$ denote the restriction of $\Pi(s,r)$ to its $A$-entries. We say that $\Sigma$ \emph{realizes} an access structure $\Gamma$ on $P$ if the following two requirements hold.
\begin{description}
\item[Correctness:] For every authorized set $A\in\Gamma$, there exists a reconstruction function $\mathrm{Recon}_A$ such that $\Pr[\mathrm{Recon}_A(\Pi_A(s,r))=s]=1$ for every secret $s\in K$.
\item[Perfect privacy:] For every unauthorized set $B\notin\Gamma$, for every two secrets $s,s'\in K$, and for every possible vector of shares $sh_B=(sh_i)_{i\in B}$,
\[
\Pr[\Pi_B(s,r)=sh_B]=\Pr[\Pi_B(s',r)=sh_B].
\]
\end{description}
\end{definition}

\begin{definition}[Ideal schemes and ideal access structures]\label{def:ideal}
The \emph{information ratio} of $\Sigma$ is $\max_{i\in P}\log|K_i|/\log|K|$. We say that $\Sigma$ is \emph{$k$-ideal} if $|K|=k$ and $|K_i|=k$ for every party $i$, and \emph{ideal} if it is $k$-ideal for some $k$. An access structure is \emph{$k$-ideal} (respectively, \emph{ideal}) if some $k$-ideal (respectively, ideal) scheme realizes it.
\end{definition}

In every scheme that realizes $\Gamma$, the share domain of a non-redundant party has at least $|K|$ elements~\cite{KGH}, so ideal schemes have the smallest possible shares. In a \emph{linear} scheme~\cite{Bri89,KW93}, the secret is an element of a finite field $\F_q$, the randomness is a vector of uniformly random field elements, and every share is a vector over $\F_q$ obtained by applying a linear map to the secret and the randomness. \emph{Multilinear} schemes~\cite{BK94,Dij94,BBPT14} are defined in the same way, except that the secret is a vector of $k$ field elements~\cite[Section~4.6]{Bei25}. We use the following description of these schemes, in which the dealer chooses a uniformly random vector subject to a linear constraint that encodes the secret. The symbol $d\notin P$ represents the dealer.

\begin{definition}[Multilinear schemes]\label{def:lss}
Let $P$ be a finite set of parties, $\F_q$ a finite field, and $k\ge1$. A \emph{multilinear secret sharing scheme} $\Sigma$ over $\F_q$ with \emph{secret length} $k$ is given by matrices $\Phi_d\in\F_q^{D\times k}$ with $\rank(\Phi_d)=k$, and $\Phi_i\in\F_q^{D\times k_i}$ for $i\in P$. To share a secret $s\in\F_q^k$, the dealer chooses $u$ uniformly at random in the set $U_s=\{u\in\F_q^D:\ u\Phi_d=s\}$, which is nonempty because $\rank(\Phi_d)=k$, and gives the share $\sigma_i=u\Phi_i\in\F_q^{k_i}$ to every party $i\in P$. For $A\subseteq P$, we write $\sigma_A=(\sigma_i)_{i\in A}$ and $\Phi_A=[\Phi_i]_{i\in A}$, so that $\sigma_A=u\Phi_A$. The scheme is \emph{linear} if $k=1$, and \emph{ideal} if $k_i=k$ for every $i\in P$.
\end{definition}

This is a secret sharing scheme in the sense of Definition~\ref{def:sss}. Indeed, fix a matrix $\Phi_d^+\in\F_q^{k\times D}$ with $\Phi_d^+\Phi_d=I$, which exists because $\rank(\Phi_d)=k$, let $R=\{r\in\F_q^D:\ r\Phi_d=0\}$ with the uniform distribution, and let $\Pi(s,r)=\big((s\Phi_d^++r)\Phi_i\big)_{i\in P}$. Then $u=s\Phi_d^++r$ is uniformly distributed in $U_s$. The information ratio of $\Sigma$ is $\max_ik_i/k$, and an ideal multilinear scheme over $\F_q$ with secret length $k$ is $q^k$-ideal. If $\Phi_d$ is formed by the first $k$ columns of the $D\times D$ identity matrix, then $u=(s,\varrho)$, where $\varrho$ is a uniformly random vector, and every share is a linear function of the secret and of $\varrho$; this is the usual description of multilinear schemes~\cite[Section~4.6]{Bei25}, and every scheme of Definition~\ref{def:lss} can be put in this form by a change of coordinates. As in~\cite{Bei25,BBFMtech}, we use the term multilinear both for schemes and for matroids; in~\cite{BBPT14} these schemes are called multi-linear.

The access structure of a multilinear scheme is determined by the column spaces of its matrices.

\begin{lemma}\label{lem:criterion}
Let $\Sigma$ be as in Definition~\ref{def:lss} and $A\subseteq P$.
\begin{enumerate}[label=(\alph*)]
\item If $\colsp(\Phi_d)\subseteq\colsp(\Phi_A)$, then $A$ can compute the secret: if $\Phi_d=\Phi_AR$ then $s=\sigma_AR$. If $\colsp(\Phi_d)\not\subseteq\colsp(\Phi_A)$, then no function of $\sigma_A$ computes $s$ for all secrets.
\item If $\colsp(\Phi_d)\cap\colsp(\Phi_A)=\{0\}$, then the distribution of $\sigma_A$ is the same for all secrets.
\item If $\colsp(\Phi_d)\cap\colsp(\Phi_A)\neq\{0\}$, then the distribution of $\sigma_A$ depends on the secret.
\end{enumerate}
Consequently, if $\Sigma$ realizes some access structure $\Gamma$, then $\Gamma=\{A\subseteq P:\ \colsp(\Phi_d)\subseteq\colsp(\Phi_A)\}$, and $\colsp(\Phi_d)\cap\colsp(\Phi_A)=\{0\}$ for every $A\notin\Gamma$.
\end{lemma}

\begin{proof}
(a) If $\Phi_d=\Phi_AR$, then $s=u\Phi_d=u\Phi_AR=\sigma_AR$. Suppose now that $\colsp(\Phi_d)\not\subseteq\colsp(\Phi_A)$. By~\ref{L:dual} there is $u\in\F_q^D$ with $u\Phi_A=0$ and $u\Phi_d\neq0$. The vector $0\in U_0$ and the vector $u\in U_{u\Phi_d}$ give the same shares to $A$ but correspond to different secrets, and both are chosen with positive probability.

(b) Let $s,s'\in\F_q^k$. We first find $\delta\in\F_q^D$ with $\delta\Phi_A=0$ and $\delta\Phi_d=s'-s$. Let $L=\{\delta:\delta\Phi_A=0\}$ and consider the linear map $L\to\F_q^k$, $\delta\mapsto\delta\Phi_d$. By~\ref{L:nullity}, $\dim L=D-\rank(\Phi_A)$, and the kernel of this map has dimension $D-\rank[\Phi_A|\Phi_d]$. By~\ref{L:grassmann} and the hypothesis, $\rank[\Phi_A|\Phi_d]=\rank(\Phi_A)+k$. Hence the image of the map has dimension $k$, so the map is onto and $\delta$ exists. The map $u\mapsto u+\delta$ is a bijection from $U_s$ to $U_{s'}$, and $(u+\delta)\Phi_A=u\Phi_A$. So the uniform distributions on $U_s$ and on $U_{s'}$ give the same distribution of $\sigma_A$.

(c) Let $\Phi_dv=\Phi_Av'$ be a nonzero vector of the intersection. Then $v\neq0$, and $s\,v=u\Phi_dv=\sigma_Av'$ for every secret $s$. Choose secrets $s,s'$ with $s\,v\neq s'v$. Under the secret $s$, the value $\sigma_Av'$ is always $s\,v$, and under $s'$ it is always $s'v$. So the distribution of $\sigma_A$ depends on the secret.

For the last statement, every $A\in\Gamma$ satisfies $\colsp(\Phi_d)\subseteq\colsp(\Phi_A)$ by (a). If $A\notin\Gamma$, then privacy and (c) give $\colsp(\Phi_d)\cap\colsp(\Phi_A)=\{0\}$, so $\colsp(\Phi_d)\not\subseteq\colsp(\Phi_A)$ because $\colsp(\Phi_d)\neq\{0\}$.
\end{proof}

A scheme over an extension field can be read as a scheme over the smaller field, with longer secrets and shares. By Fact~\ref{fact:ext} in Appendix~\ref{app:algebra}, the field $\F_{q^a}$ contains $\F_q$ and is a vector space of dimension $a$ over it.

\begin{lemma}[Restriction of scalars]\label{lem:restrict}
Let $\Sigma$ be a multilinear scheme over $\F_{q^a}$ with secret length $k$ and share lengths $k_i$ that realizes $\Gamma$. Then there is a multilinear scheme over $\F_q$ with secret length $ak$ and share lengths $ak_i$ that realizes $\Gamma$. In particular, ideal schemes give ideal schemes.
\end{lemma}

\begin{proof}
Fix a basis $\omega_1,\dots,\omega_a$ of $\F_{q^a}$ over $\F_q$, and let $\kappa:\F_{q^a}^n\to\F_q^{an}$ map a vector to the list of the coordinates of its entries in this basis. It is an $\F_q$-linear bijection. For each $i$, the map $u\mapsto u\Phi_i$ is $\F_{q^a}$-linear, hence $\F_q$-linear, so there is a matrix $\widetilde\Phi_i$ over $\F_q$ with $\kappa(u\Phi_i)=\kappa(u)\widetilde\Phi_i$ for all $u$; we define $\widetilde\Phi_d$ in the same way. Since $u\mapsto u\Phi_d$ is onto $\F_{q^a}^k$, the map $\kappa(u)\mapsto\kappa(u)\widetilde\Phi_d$ is onto $\F_q^{ak}$, so $\rank(\widetilde\Phi_d)=ak$. The bijection $\kappa$ maps $U_s$ onto $\{\tilde u:\ \tilde u\widetilde\Phi_d=\kappa(s)\}$ and maps the shares of $\Sigma$ to the shares of the new scheme. So the joint distribution of the secret and the shares is the same in both schemes, up to the renaming $\kappa$ of their values, and the new scheme realizes $\Gamma$.
\end{proof}

\subsection{Matroids}\label{sec:matroids}

We refer the reader to~\cite{Oxl11} for an introduction to matroids. As in~\cite{BBFMtech}, we define matroids by their rank function.

\begin{definition}[Matroid]\label{def:matroid}
A \emph{matroid} is a pair $M=(E,r)$, where the \emph{ground set} $E$ is a finite set and the \emph{rank function} $r:2^E\to\Z$ satisfies the following properties for all $X,Y\subseteq E$.
\begin{enumerate}
\item $0\le r(X)\le|X|$.
\item $r(X)\le r(Y)$ if $X\subseteq Y$.
\item $r(X\cap Y)+r(X\cup Y)\le r(X)+r(Y)$.
\end{enumerate}
\end{definition}

We write $r_M$ for the rank function of $M$ when necessary. A set $X\subseteq E$ is \emph{independent} if $r(X)=|X|$, and \emph{dependent} otherwise. The maximal independent sets are the \emph{bases}, and all of them have $r(E)$ elements, the \emph{rank} of $M$. A \emph{circuit} is a minimal dependent set. The \emph{closure} of $X$ is $\cl(X)=\{e\in E:\ r(X\cup\{e\})=r(X)\}$. An element $e$ is a \emph{loop} if $r(\{e\})=0$, and a \emph{coloop} if it belongs to every basis. Two elements are \emph{parallel} if they form a circuit. For $E'\subseteq E$, the \emph{restriction} $M|E'$ is the matroid on $E'$ whose rank function is the restriction of $r$ to the subsets of $E'$; it is also called the \emph{deletion} of $E\setminus E'$ from $M$. The \emph{contraction} of $X\subseteq E$ is the matroid $M/X$ on $E\setminus X$ with rank function $r_{M/X}(A)=r(A\cup X)-r(X)$, and the matroids obtained from $M$ by deletions and contractions are its \emph{minors}. The \emph{dual} of $M$ is the matroid $M^*$ on $E$ whose bases are the complements of the bases of $M$. A matroid is \emph{connected} if every two of its elements lie in a common circuit; a connected matroid with at least two elements has no loops and no coloops. We use the following standard fact.

\begin{fact}[{\cite[Proposition~4.1.2]{Oxl11}}]\label{fact:conn}
For a matroid $M$ on $E$, the relation ``$e=f$, or some circuit contains both $e$ and $f$'' is an equivalence relation on $E$. In particular, if some $d\in E$ lies in a common circuit with every other element, then $M$ is connected.
\end{fact}

\begin{definition}[Ports of matroids]\label{def:port}
Let $M=(E,r)$ be a matroid and $d\in E$. The \emph{port} of $M$ at the point $d$ is the collection of subsets of $P=E\setminus\{d\}$ defined as
\[
\Gamma_d(M)=\{A\subseteq P:\ r(A\cup\{d\})=r(A)\},
\]
i.e., $A\in\Gamma_d(M)$ if and only if $d\in\cl(A)$.
\end{definition}

The port is monotone because the closure is monotone. If $d$ is not a loop, then $d\in\cl(A)$ if and only if $C\setminus\{d\}\subseteq A$ for some circuit $C$ that contains $d$~\cite[Section~1.4]{Oxl11}, so the minimal authorized sets of $\Gamma_d(M)$ are the sets $C\setminus\{d\}$, where $C$ is a circuit of $M$ that contains $d$. In particular, if $M$ is connected then so is $\Gamma_d(M)$. Conversely, if $\Gamma_d(M)$ is connected, then every party lies in a circuit with $d$, so $M$ is connected by Fact~\ref{fact:conn}.

For instance, the \emph{uniform matroid} $U_{t,n}$ is the matroid on $n$ elements with rank function $r(X)=\min\{|X|,t\}$. Its circuits are the sets of size $t+1$, and its ports are the $(t,n-1)$-threshold access structures. The \emph{graphic matroid} $M(H)$ of a graph $H=(V,E)$ is the matroid on $E$ in which the rank of a set $X$ of edges is $|V|$ minus the number of connected components of $(V,X)$; its circuits are the cycles of $H$~\cite[Section~1.3]{Oxl11}. The port of $M(H)$ at an edge $d$ is the access structure of the sets of edges that contain a path between the ends of $d$~\cite[Example~8.8]{Bei25}. The scheme of Shamir~\cite{Sha79} for threshold access structures and the scheme of Benaloh and Rudich~\cite{BR89} for undirected connectivity (Section~\ref{sec:known}) are ideal linear schemes for these ports. A connected matroid is determined by any of its ports.

\begin{theorem}[Lehman~\cite{Leh64}; see {\cite[Theorem~4.3.2]{Oxl11}}]\label{thm:lehman}
Let $M$ and $M'$ be connected matroids on the same set $E$ and let $d\in E$. If $M$ and $M'$ have the same circuits containing $d$, then $M=M'$. In particular, if $\Gamma_d(M)=\Gamma_d(M')$ then $M=M'$.
\end{theorem}

\begin{theorem}[\cite{BD91}]\label{thm:BD}
Ideal access structures are matroid ports: if a connected access structure $\Gamma$ on $P$ is ideal, then there is a connected matroid $M$ on $P\cup\{d\}$ such that $\Gamma=\Gamma_d(M)$.
\end{theorem}

The matroid $M$ of Theorem~\ref{thm:BD} can be obtained from the entropies of the secret and the shares of an ideal scheme~\cite{MP10}; see also~\cite[Section~8.3]{Bei25} and~\cite[Theorem~2.7]{BBFMtech}. We now define the representations of matroids that correspond to ideal multilinear schemes.

\begin{definition}[Multilinear representations]\label{def:klinear}
Let $M$ be a matroid on $E$ and $k\ge1$. A \emph{$k$-linear representation} of $M$ over $\F$ is a family of matrices $\Phi_e\in\F^{D\times k}$ ($e\in E$) such that
\[
\rank(\Phi_X)=k\,r_M(X)\qquad\text{for every }X\subseteq E,
\]
where $\Phi_X=[\Phi_e]_{e\in X}$. Equivalently, the subspaces $V_e=\colsp(\Phi_e)$ satisfy $\dim\sum_{e\in X}V_e=k\,r_M(X)$. The matroid $M$ is \emph{$k$-linear} over $\F$ if it has such a representation, \emph{linear} (or \emph{representable}) over $\F$ if it is $1$-linear over $\F$, and \emph{multilinear} if it is $k$-linear over some field for some $k\ge1$.
\end{definition}

A $k$-linear representation of $M$ is a linear representation of the polymatroid $(E,k\,r_M)$, and multilinear matroids are also called \emph{folded linear}~\cite{BBFP21,BFP25}.

\begin{lemma}\label{lem:klinear}
\begin{enumerate}[label=(\alph*)]
\item Let $(\Phi_e)_{e\in E}$ be matrices in $\F^{D\times k}$ such that $\rank(\Phi_X)$ is a multiple of $k$ for every $X\subseteq E$. Then $r(X)=\rank(\Phi_X)/k$ is the rank function of a matroid on $E$, and $(\Phi_e)$ is a $k$-linear representation of it.
\item If $(\Phi_e)_{e\in E}$ is a $k$-linear representation of $M$ and $E'\subseteq E$, then $(\Phi_e)_{e\in E'}$ is a $k$-linear representation of $M|E'$.
\item If $M$ is $k$-linear over $\F$, then $M$ is $kl$-linear over $\F$ for every $l\ge1$.
\item If $M$ is $k$-linear over $\F$ and $\K$ is a field that contains $\F$, then $M$ is $k$-linear over $\K$.
\item If $M$ is $k$-linear over $\F_{q^a}$, then $M$ is $ak$-linear over $\F_q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $V_X=\colsp(\Phi_X)$. Then $r(\emptyset)=0$, and $r$ is monotone. Since $\dim V_X\le\sum_{e\in X}\rank(\Phi_e)\le k|X|$, we have $r(X)\le|X|$. Finally $V_{X\cup Y}=V_X+V_Y$ and $V_{X\cap Y}\subseteq V_X\cap V_Y$, so~\ref{L:grassmann} gives $\dim V_{X\cup Y}+\dim V_{X\cap Y}\le\dim V_X+\dim V_Y$, which is submodularity. (b) is clear. (c) Replace each $\Phi_e$ by the block diagonal matrix with $l$ diagonal blocks equal to $\Phi_e$. After a permutation of the columns, the matrix obtained from $\Phi_X$ in this way is block diagonal with $l$ blocks equal to $\Phi_X$, so its rank is $l\rank(\Phi_X)$. (d) The same matrices work, because the rank of a matrix with entries in $\F$ does not change when it is computed over $\K$ (Lemma~\ref{lem:rankext}). (e) This follows from Lemma~\ref{lem:rofs}.
\end{proof}

The connection between multilinear representations and ideal multilinear schemes is well known~\cite{BD91,MP10,BBPT14}; see also~\cite[Theorem~8.12]{Bei25}. Part (a) of the next theorem is easy, and part (b) relies on the theorem of Brickell and Davenport.

\begin{theorem}\label{thm:ports}
Let $M$ be a matroid on $P\cup\{d\}$, where $d\notin P$, and let $\F_q$ be a finite field.
\begin{enumerate}[label=(\alph*)]
\item Let $(\Phi_e)_{e\in P\cup\{d\}}$ be a $k$-linear representation of $M$ over $\F_q$. If $d$ is not a loop of $M$, then the matrices $\Phi_d$ and $\Phi_i$ ($i\in P$) define an ideal multilinear scheme over $\F_q$ with secret length $k$ that realizes $\Gamma_d(M)$. In particular, if $M$ is connected, $|P|\ge1$, and $M$ is $k$-linear over $\F_q$, then $\Gamma_d(M)$ admits an ideal multilinear scheme over $\F_q$ with secret length $k$.
\item If $M$ is connected, $|P|\ge1$, and $\Gamma_d(M)$ admits an ideal multilinear scheme over $\F_q$ with secret length $k$, then $M$ is $k$-linear over $\F_q$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Since $d$ is not a loop, $\rank(\Phi_d)=k\,r(\{d\})=k$, so the matrices $\Phi_d$ and $\Phi_i$ ($i\in P$) define a scheme as in Definition~\ref{def:lss}; it is ideal because every $\Phi_i$ has $k$ columns. Let $A\subseteq P$. By~\ref{L:grassmann},
\[
\dim\big(\colsp(\Phi_d)\cap\colsp(\Phi_A)\big)=k\big(r(\{d\})+r(A)-r(A\cup\{d\})\big),
\]
which equals $k$ if $d\in\cl(A)$ and $0$ otherwise. In the first case $\colsp(\Phi_d)\subseteq\colsp(\Phi_A)$, because $\colsp(\Phi_d)$ has dimension $k$. By Lemma~\ref{lem:criterion}, the scheme realizes $\Gamma_d(M)$. Finally, a connected matroid with at least two elements has no loops.

(b) Let the scheme be given by matrices $\Phi_d,\Phi_i\in\F_q^{D\times k}$. We first check that $\rank(\Phi_i)=k$ for every $i\in P$. Since $\Gamma=\Gamma_d(M)$ is connected, $i$ lies in a minimal authorized set $A$. By Lemma~\ref{lem:criterion}, $\colsp(\Phi_d)\subseteq\colsp(\Phi_A)$ and $\colsp(\Phi_d)\cap\colsp(\Phi_{A\setminus\{i\}})=\{0\}$. Hence, by~\ref{L:grassmann}, $k+\rank(\Phi_{A\setminus\{i\}})\le\rank(\Phi_A)\le\rank(\Phi_{A\setminus\{i\}})+\rank(\Phi_i)$, so $\rank(\Phi_i)\ge k$, and therefore $\rank(\Phi_i)=k$.

Now let the secret be uniformly distributed. Then $u$ is uniform in $\F_q^D$, so for every $X\subseteq P\cup\{d\}$ the vector $u\Phi_X$ is uniform on the row space of $\Phi_X$, and its Shannon entropy is $\rank(\Phi_X)\log_2q$. In particular every share has the same entropy $k\log_2q$ as the secret. The theorem of Brickell and Davenport~\cite{BD91}, in the formulation in terms of entropies given in~\cite{MP10} (see also~\cite[Theorem~8.13]{Bei25}), states that for such a scheme realizing a connected access structure, the function $X\mapsto\rank(\Phi_X)/k$ is the rank function of a matroid $M'$ on $P\cup\{d\}$ with $\Gamma_d(M')=\Gamma$. As $\Gamma$ is connected, $M'$ is connected. By Lehman's theorem, $M'=M$. Hence $\rank(\Phi_X)=k\,r_M(X)$ for all $X$, and $(\Phi_e)$ is a $k$-linear representation of $M$.
\end{proof}

Part (b) is used only in the proof of Theorem~\ref{thm:char}, to show that certain access structures admit no ideal multilinear scheme over some fields.

\subsection{Graphs, Gain Graphs and Biased Graphs}\label{sec:graphs}

In this work, graphs are finite and may have parallel edges, but no loops. A graph is a pair $H=(V,E)$ in which every edge $e\in E$ has two distinct \emph{ends} in $V$; two edges are \emph{parallel} if they have the same ends. Every edge $e$ is \emph{oriented} from its \emph{tail} $e^-$ to its \emph{head} $e^+$. The orientations are used only to define gains below; walks, paths and cycles may traverse an edge in either direction.

\begin{description}
\item[Walks.] A \emph{walk} from $v_0$ to $v_\ell$ is a sequence $W=(v_0,e_1,v_1,\dots,e_\ell,v_\ell)$ of vertices and edges such that the ends of $e_i$ are $v_{i-1}$ and $v_i$ for every $i\in[\ell]$; its \emph{length} is $\ell$. The $i$-th step is \emph{forward} if $v_{i-1}=e_i^-$ and $v_i=e_i^+$, and \emph{backward} otherwise. The \emph{reverse} of $W$ is the walk $W^{-1}=(v_\ell,e_\ell,\dots,e_1,v_0)$. If $W'$ is a walk that starts at $v_\ell$, then $WW'$ is the walk that follows $W$ and then $W'$.
\item[Closed walks.] A walk is \emph{closed} if $v_\ell=v_0$.
\item[Paths.] A \emph{path} from $x$ to $y$ is a walk from $x$ to $y$ whose vertices are pairwise distinct. A path is determined by its first vertex and its set of edges, and we often identify a path with its set of edges. The vertices of a path other than its two ends are its \emph{inner} vertices.
\item[Cycles.] A \emph{cycle} is a set $C$ of $\ell\ge2$ edges that can be ordered as $e_1,\dots,e_\ell$ so that there is a closed walk $(v_0,e_1,v_1,\dots,e_\ell,v_0)$ with $v_0,\dots,v_{\ell-1}$ pairwise distinct. Such a closed walk is a \emph{closed walk around $C$}; there are $2\ell$ of them, one for each starting vertex and each direction.
\item[Digons.] A \emph{digon} is a cycle with two edges. Its two edges are parallel, and a closed walk around it goes from one end to the other along one of the edges and comes back along the other one.
\item[Components and trees.] For $X\subseteq E$, the \emph{components} of $X$ are the connected components of the graph $(V,X)$; isolated vertices are components too. A set of edges that contains no cycle is a \emph{forest}, and a forest $X$ has $|V|-|X|$ components. A \emph{spanning tree} of a component $K$ is a forest of edges of $K$ that connects all the vertices of $K$; every component has one.
\item[Theta graphs and handcuffs.] A \emph{theta graph} is the union of three distinct paths that have the same two ends and no common inner vertices. It contains exactly three cycles, each of which is the union of two of the three paths. A \emph{tight handcuff} is the union of two cycles that have exactly one common vertex. A \emph{loose handcuff} is the union of two vertex-disjoint cycles and a path that joins them and has only its ends in common with them. A handcuff contains exactly two cycles. Digons count as cycles here: for instance, three parallel edges form a theta graph, and two digons with exactly one common vertex form a tight handcuff.
\end{description}

\paragraph{Gain graphs.} A gain graph is a graph whose edges are oriented and labelled by the elements of a group, in such a way that traversing an edge against its orientation corresponds to the inverse element. Gain graphs with labels in the group $\{1,-1\}$ are the signed graphs of Harary~\cite{Har53}, and gain graphs are also called voltage graphs in topological graph theory~\cite{GT87}. Dowling~\cite{Dow73} used gain graphs over finite groups to define the Dowling geometries, and Zaslavsky developed a general theory of gain graphs, of the more general biased graphs, and of the matroids that they define~\cite{Zas82,Zas89,Zas91,Zas03}. In this work, the group is $\GL_k(\F)$.

A \emph{gain function} on $H$ assigns to each edge $e$ an invertible matrix $g_e\in\GL_k(\F)$, the \emph{gain} of $e$, and the pair $(H,g)$ is a \emph{gain graph}. The \emph{gain} of a walk $W=(v_0,e_1,v_1,\dots,e_\ell,v_\ell)$ is the ordered product
\[
g(W)=\gamma_1\gamma_2\cdots\gamma_\ell,\qquad\text{where }\gamma_i=g_{e_i}\text{ if the $i$-th step is forward and }\gamma_i=g_{e_i}^{-1}\text{ otherwise,}
\]
and $g(W)=I$ if $\ell=0$. Clearly $g(WW')=g(W)g(W')$ and $g(W^{-1})=g(W)^{-1}$. The gain of a cycle depends on the closed walk around it that we choose: starting at another vertex replaces the gain $g$ by a conjugate $h^{-1}gh$, and reversing the direction replaces $g$ by $g^{-1}$. Since
\[
h^{-1}gh-I=h^{-1}(g-I)h\qquad\text{and}\qquad g^{-1}-I=-g^{-1}(g-I),
\]
the following two properties do not depend on this choice.

\begin{definition}[Balanced and fixed-point-free cycles]\label{def:balanced}
Let $(H,g)$ be a gain graph. A cycle $C$ is \emph{balanced} if the gain of a closed walk around $C$ is $I$, and \emph{unbalanced} otherwise. It is \emph{fixed-point-free}, or has a \emph{fixed-point-free gain}, if the gain of a closed walk around $C$ is a fixed-point-free matrix. A component of a set $X\subseteq E$ is \emph{balanced} if all the cycles contained in it are balanced, and \emph{unbalanced} otherwise. We write $\beta(X)$ for the number of balanced components of $X$.
\end{definition}

So the components of $X$ that contain no cycle, such as isolated vertices and trees, are balanced. Every fixed-point-free cycle is unbalanced, and for $k=1$ the converse holds: a cycle with gain in $\F^*$ is fixed-point-free if and only if it is unbalanced.

\paragraph{Biased graphs and frame matroids.} Zaslavsky~\cite{Zas89} introduced biased graphs as an abstraction of the sets of balanced cycles of gain graphs.

\begin{definition}[Biased graphs~\cite{Zas89}]\label{def:biased}
A \emph{biased graph} is a pair $(H,\cB)$, where $H$ is a graph and $\cB$ is a set of cycles of $H$, called \emph{balanced}, such that no theta graph in $H$ contains exactly two cycles of $\cB$. A component of a set $X$ of edges is \emph{balanced} if all the cycles contained in it belong to $\cB$, and \emph{unbalanced} otherwise, and $\beta(X)$ denotes the number of balanced components of $X$. A set of edges is \emph{contrabalanced} if it contains no cycle of $\cB$.
\end{definition}

Let $(H,g)$ be a gain graph, and let $\cB_g$ be the set of its balanced cycles. Then $(H,\cB_g)$ is a biased graph~\cite[Section~5]{Zas89}. Indeed, consider a theta graph formed by three paths $W_1,W_2,W_3$ from $u$ to $v$. The closed walk that goes from $u$ to $v$ along $W_i$ and returns along $W_j$ goes around the cycle $W_i\cup W_j$, and its gain is $g(W_i)g(W_j)^{-1}$. So $W_i\cup W_j$ is balanced if and only if $g(W_i)=g(W_j)$, and if two of the three cycles are balanced, so is the third. The balanced components of a set $X$ and the number $\beta(X)$ are the same for $(H,g)$ and for $(H,\cB_g)$.

The following theorem of Zaslavsky defines the frame matroids of biased graphs. Our results on gain graphs are based on it.

\begin{theorem}[Zaslavsky~{\cite[Theorem~2.1]{Zas91}}]\label{thm:zaslavsky}
Let $(H,\cB)$ be a biased graph, with $H=(V,E)$. There is a matroid $M(H,\cB)$ on $E$, the \emph{frame matroid} of $(H,\cB)$, with the following properties.
\begin{enumerate}[label=(\alph*)]
\item The rank of a set $X\subseteq E$ is $|V|-\beta(X)$.
\item The circuits are the balanced cycles and the contrabalanced theta graphs, tight handcuffs and loose handcuffs.
\item Let $X\subseteq E$ and $e\in E\setminus X$. Then $e\in\cl(X)$ if and only if $X$ satisfies one of the following two conditions.
\begin{enumerate}[label=(R\arabic*)]
\item\label{R1} $X$ contains a path $W$ between the ends of $e$ such that the cycle $W\cup\{e\}$ is balanced.
\item\label{R2} Both ends of $e$ lie in unbalanced components of $X$.
\end{enumerate}
\end{enumerate}
\end{theorem}

Parts (a) and (b) are parts (j) and (e) of~\cite[Theorem~2.1]{Zas91}, and part (c) is a restatement of part (a) of~\cite[Theorem~2.1]{Zas91}, which says that the closure of $X$ is the union of the balance-closure of $X$, formed by $X$ and the edges $e$ such that $X\cup\{e\}$ contains a balanced cycle through $e$, and of the set of the edges whose two ends lie in unbalanced components of $X$. Zaslavsky called $M(H,\cB)$ the bias matroid in~\cite{Zas91}. The name frame matroid refers to the following property: $M(H,\cB)$ is a restriction of a matroid that has a basis, the \emph{frame}, such that every element is spanned by at most two elements of the frame. Zaslavsky showed that the matroids with this property are exactly the frame matroids of biased graphs, in his more general setting, which also allows loops, half edges and loose edges~\cite{Zas94}. If $\cB$ is the set of all cycles of $H$, then $M(H,\cB)$ is the graphic matroid $M(H)$, and if $\cB=\emptyset$, it is the bicircular matroid of $H$. The frame matroids of signed graphs~\cite{Zas82} and the Dowling geometries~\cite{Dow73} are other classical examples. For a gain graph $(H,g)$, we write $M(H,g)=M(H,\cB_g)$, and we call it the \emph{frame matroid} of $(H,g)$. If the gains belong to the multiplicative group $\F^*$ of a field $\F$, then $M(H,g)$ is linear over $\F$~\cite{Dow73,Zas03}: it is represented by the column vectors $u_e\in\F^{V\times1}$ ($e\in E$) whose entry in the row of $e^-$ is $g_e$, whose entry in the row of $e^+$ is $-1$, and whose other entries are $0$.

\subsection{Known Ideal Schemes for Graphs and Gain Graphs}\label{sec:known}

In this subsection, we recall two known families of ideal linear schemes whose access structures are ports of frame matroids: the scheme of Benaloh and Rudich for undirected graphs~\cite{BR89}, as presented in~\cite[Section~4.1]{Bei25}, and the linear schemes given by the representations of the frame matroids of gain graphs with gains in a field. Our schemes for gain graphs with matrix gains, in Section~\ref{sec:gains}, generalize them.

\paragraph{The scheme of Benaloh and Rudich.} Let $H=(V,E)$ be a graph and let $d\in E$ be an edge, which represents the dealer. The parties are the other edges, $P=E\setminus\{d\}$, and the authorized sets are the sets $A\subseteq P$ that contain a path between the two ends of $d$. When $H$ is obtained from a complete graph on the vertices $v_1,\dots,v_\ell$ by adding an edge $d$ parallel to the edge between $v_1$ and $v_\ell$, this is the undirected $s$-$t$ connectivity access structure $\Gamma_{\mathrm{ustcon}}$ of~\cite[Section~4.1]{Bei25}. The following scheme is due to Benaloh and Rudich~\cite{BR89}; see~\cite[Figure~4.1 and Footnote~9]{Bei25}. As in Section~\ref{sec:graphs}, every edge $e$ is oriented from $e^-$ to $e^+$; for the moment the orientations are arbitrary.

\begin{construction}[The scheme of Benaloh and Rudich]\label{cons:BR}
Let $H=(V,E)$ be a graph, $d\in E$, and $\F_q$ a finite field.
\begin{description}
\item[Secret:] $s\in\F_q$.
\item[Sharing:] The dealer chooses labels $\rho_v\in\F_q$ for the vertices $v\in V$, uniformly at random subject to $\rho_{d^-}-\rho_{d^+}=s$. For instance, the dealer chooses $\rho_v$ for $v\neq d^+$ independently and uniformly at random, and sets $\rho_{d^+}=\rho_{d^-}-s$.
\item[Shares:] The share of the party $e\in P$ is $\sigma_e=\rho_{e^-}-\rho_{e^+}$.
\end{description}
\end{construction}

In~\cite[Figure~4.1]{Bei25}, the labels are denoted by $r_i$, and the labels of the ends of $d$ are fixed as $r_1=s$ and $r_\ell=0$. Construction~\ref{cons:BR} gives the same distribution of shares: its labels are distributed as those of~\cite{Bei25} plus a common uniformly random constant, and such a constant does not change any share.

\begin{lemma}[{\cite{BR89}, \cite[Lemma~4.3]{Bei25}}]\label{lem:BR}
Construction~\ref{cons:BR} is an ideal linear scheme over $\F_q$ that realizes the access structure
\[
\Gamma=\{A\subseteq P:\ A\text{ contains a path between the ends of }d\}.
\]
\end{lemma}

\begin{proof}
\emph{Correctness.} Let $A$ contain a path $W=(v_0,e_1,v_1,\dots,e_\ell,v_\ell)$ from $v_0=d^-$ to $v_\ell=d^+$. For every step, $\rho_{v_{i-1}}-\rho_{v_i}$ is $\sigma_{e_i}$ if the step is forward and $-\sigma_{e_i}$ if it is backward. Adding up these differences, the parties of $A$ compute $\rho_{d^-}-\rho_{d^+}=s$.

\emph{Privacy.} Let $A\subseteq P$ contain no path between the ends of $d$, and let $V'$ be the set of vertices of the component of $A$ that contains $d^+$, so that $d^-\notin V'$. For $c\in\F_q$, consider the map that adds $c$ to the labels of the vertices of $V'$ and leaves the other labels unchanged. Every edge of $A$ has both ends in $V'$ or both ends outside $V'$, so this map does not change the shares of $A$, while it changes $\rho_{d^-}-\rho_{d^+}$ by $-c$. So it is a bijection between the labelings for the secret $s$ and those for the secret $s-c$, and it preserves the shares of $A$. Hence the distribution of the shares of $A$ is the same for all secrets.
\end{proof}

This is the linear scheme defined by the graphic matroid $M(H)$, which is represented over every field by the columns of the incidence matrix of $H$: the column of $e$ has $1$ in the row of $e^-$, $-1$ in the row of $e^+$, and $0$ elsewhere. The access structure of Lemma~\ref{lem:BR} is the port $\Gamma_d(M(H))$~\cite[Example~8.8]{Bei25}. Figure~\ref{fig:BR}(a) shows an example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
\node[vtx,label=left:{$\rho_x$}] (x) at (0,0) {};
\node[vtx,label=above:{$\rho_u$}] (u) at (1.4,1.0) {};
\node[vtx,label=above:{$\rho_w$}] (w) at (2.8,1.0) {};
\node[vtx,label=right:{$\rho_y$}] (y) at (4.2,0) {};
\node[vtx,label={[label distance=1pt]below:{$\rho_v$}}] (v) at (2.1,-0.6) {};
\draw[sel] (x) -- (u); \draw[sel] (u) -- (w); \draw[sel] (w) -- (y);
\draw[thick] (x) -- (v); \draw[thick] (v) -- (y); \draw[thick] (u) -- (v);
\draw[dealer] (x) to[out=-70,in=-110,looseness=1.25] node[below] {$d$} (y);
\node at (2.1,-2.25) {(a)};
\end{tikzpicture}
\hspace{2cm}
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
\node[vtx,label=left:{$\rho_x$}] (x) at (0,0) {};
\node[vtx,label=right:{$\rho_y$}] (y) at (3,0) {};
\draw[thick,dir] (x) to[bend left=40] node[above] {$e$,\ gain $1$} (y);
\draw[thick,dir] (x) to[bend right=40] node[below] {$f$,\ gain $\lambda$} (y);
\node at (1.5,-2.25) {(b)};
\end{tikzpicture}
\caption{(a) The scheme of Benaloh and Rudich. The dealer chooses random labels $\rho_v$ with $\rho_x-\rho_y=s$, where $d$ is the dashed edge, oriented from $x$ to $y$. The blue path from $x$ to $y$ is authorized: if it is traversed from $x$ to $y$, the signed shares of its edges add up to $\rho_x-\rho_y=s$. (b) Two parallel edges from $x$ to $y$ with gains $1$ and $\lambda\neq1$ form an unbalanced digon. Their shares $\sigma_e=\rho_x-\rho_y$ and $\sigma_f=\lambda\rho_x-\rho_y$ reveal both labels: $\rho_x=(\sigma_f-\sigma_e)/(\lambda-1)$ and $\rho_y=\rho_x-\sigma_e$.}\label{fig:BR}
\end{figure}

\paragraph{Gains in a field.} In Construction~\ref{cons:BR} the orientations play no role: reversing an edge only changes the sign of its share. Gains in a field make them meaningful: we attach to every edge $e$ a nonzero field element $g_e$, and we multiply the label of the tail of $e$ by $g_e$. The resulting scheme is the linear scheme given by the representation of the frame matroid $M(H,g)$ recalled in Section~\ref{sec:graphs}.

\begin{construction}[Linear schemes for gain graphs over a field]\label{cons:linear}
Let $(H,g)$ be a gain graph with gains in $\F_q^*$, where $H=(V,E)$, and let $d\in E$.
\begin{description}
\item[Secret:] $s\in\F_q$.
\item[Sharing:] The dealer chooses labels $\rho_v\in\F_q$ for the vertices $v\in V$, uniformly at random subject to $\rho_{d^-}g_d-\rho_{d^+}=s$.
\item[Shares:] The share of the party $e\in P=E\setminus\{d\}$ is $\sigma_e=\rho_{e^-}g_e-\rho_{e^+}$.
\end{description}
\end{construction}

If $g_e=1$ for every edge, this is Construction~\ref{cons:BR}. Reversing the orientation of an edge $e$ and replacing $g_e$ by $g_e^{-1}$ gives an equivalent scheme, because it multiplies the share of $e$ by $-g_e^{-1}$, which is invertible. So the orientations can be chosen at will, as long as the gains are inverted accordingly; this is the usual convention for gain graphs.

The gains change the access structure. Consider two parallel edges $e$ and $f$ from $x$ to $y$ with gains $g_e=1$ and $g_f=\lambda\neq1$, as in Figure~\ref{fig:BR}(b). The digon $\{e,f\}$ has gain $\lambda^{-1}\neq1$, so it is unbalanced, and the shares of $e$ and $f$ determine the labels $\rho_x$ and $\rho_y$. In the scheme of Benaloh and Rudich no set of edges can learn a single label, because adding a constant to all the labels changes no share. With gains, the labels of the vertices of an unbalanced cycle are revealed by the shares of its edges, and so are the labels of all the vertices connected to it. This gives a second way of recovering the secret: if both ends of $d$ are connected to unbalanced cycles, the parties learn $\rho_{d^-}$ and $\rho_{d^+}$, and hence $s$. Zaslavsky's theorem shows that these are the only two ways. The following theorem is a direct consequence of the representation of $M(H,g)$~\cite{Dow73,Zas03}, of the construction of ideal linear schemes from linear representations~\cite{Bri89,BD91}, and of Theorem~\ref{thm:zaslavsky}.

\begin{theorem}\label{thm:linear}
Let $(H,g)$ be a gain graph with gains in $\F_q^*$ and let $d\in E$. Then Construction~\ref{cons:linear} is an ideal linear scheme over $\F_q$ that realizes the port $\Gamma_d(M(H,g))$. A set $A\subseteq P$ is authorized if and only if it satisfies~\ref{R1} or~\ref{R2} for the edge $e=d$.
\end{theorem}

\begin{proof}
In the notation of Definition~\ref{def:lss}, the random vector is $u=(\rho_v)_{v\in V}\in\F_q^V$, and the share of a party $e$ is $\sigma_e=u\,u_e$, where $u_e$ is the vector of the representation of $M(H,g)$ recalled in Section~\ref{sec:graphs}; similarly $s=u\,u_d$. Since $u_d\neq0$, the element $d$ is not a loop. Theorem~\ref{thm:ports}(a) shows that the scheme realizes $\Gamma_d(M(H,g))$, and Theorem~\ref{thm:zaslavsky}(c) describes the authorized sets.
\end{proof}

Theorem~\ref{thm:linear} is also the case $k=1$ of Theorem~\ref{thm:gainscheme} below, whose proof does not use~\cite{Dow73,Zas03}. For gains $g_e=1$, every cycle is balanced and condition~\ref{R2} never holds, so Theorem~\ref{thm:linear} gives Lemma~\ref{lem:BR}. For gains in $\{1,-1\}$ and odd $q$, the matroids $M(H,g)$ are the frame matroids of signed graphs~\cite{Zas82}, and for a complete graph with parallel edges carrying all the elements of a subgroup of $\F_q^*$ as gains one obtains restrictions of the Dowling geometries~\cite{Dow73}.

We emphasize that the access structure of Theorem~\ref{thm:linear} is determined by the gain graph, and not by the underlying directed graph: the orientations of the edges only serve to define the gains, and changing the gains changes the access structure, as in Figure~\ref{fig:BR}(b). In particular, these access structures are not the directed connectivity access structures of~\cite[Section~10.3.4]{Bei25}, whose authorized sets are the sets of edges that contain a directed path between two fixed vertices. Beimel and Paskin~\cite{BP08} proved that linear schemes for directed connectivity require shares of superpolynomial size (see also~\cite[Section~10.3.4]{Bei25}), while the access structures of Theorem~\ref{thm:linear} are ideal.

\section{Ideal Multilinear Schemes for Gain Graphs}\label{sec:gains}

In this section, we present our schemes for gain graphs with matrix gains. They generalize the schemes of Section~\ref{sec:known}: the labels of the vertices become vectors, and the gain of an edge, an invertible matrix, acts on the label of its tail by multiplication from the right. For $k\ge2$, the scheme of a gain graph does not always realize an access structure (Example~\ref{ex:leak}). We show that it does when the gain graph is perfect, that is, when every cycle is balanced or fixed-point-free, and that in this case the scheme gives a $k$-linear representation of the frame matroid of the gain graph (Theorem~\ref{thm:gainscheme}).

\begin{construction}[Multilinear schemes for gain graphs]\label{cons:gainscheme}
Let $H=(V,E)$ be a graph with oriented edges, $d\in E$, $\F_q$ a finite field, $k\ge1$, and $g:E\to\GL_k(\F_q)$ a gain function. The scheme $\Sigma(H,g,d)$ is defined as follows.
\begin{description}
\item[Secret:] $s\in\F_q^k$.
\item[Sharing:] The dealer chooses labels $\rho_v\in\F_q^k$ for the vertices $v\in V$, uniformly at random subject to $\rho_{d^-}g_d-\rho_{d^+}=s$. For instance, the dealer chooses $\rho_v$ for $v\neq d^+$ independently and uniformly at random, and sets $\rho_{d^+}=\rho_{d^-}g_d-s$.
\item[Shares:] The share of the party $e\in P=E\setminus\{d\}$ is $\sigma_e=\rho_{e^-}g_e-\rho_{e^+}\in\F_q^k$.
\end{description}
\end{construction}

In the notation of Definition~\ref{def:lss}, the random vector is $u=(\rho_v)_{v\in V}\in\F_q^{k|V|}$, and $\Phi_e\in\F_q^{k|V|\times k}$ is the matrix whose block of $k$ rows indexed by $e^-$ is $g_e$, whose block indexed by $e^+$ is $-I$, and whose other entries are $0$. Then $\sigma_e=u\Phi_e$ and $s=u\Phi_d$. Since $\Phi_d$ contains the block $-I$, it has rank $k$. So $\Sigma(H,g,d)$ is a multilinear scheme with secret length $k$ in which every share has length $k$. We use the same matrices $\Phi_e$ for gains in $\GL_k(\F)$ over any field $\F$. As for $k=1$, reversing an edge and inverting its gain gives an equivalent scheme, and for $k=1$ the scheme $\Sigma(H,g,d)$ is the scheme of Construction~\ref{cons:linear}.

For $k\ge2$, the scheme does not always realize an access structure. The following example is the triangle of Figure~\ref{fig:tech}(a), whose caption describes the two situations that we want: the parties $e_1,e_2$ recover the secret if the triangle is balanced, and they learn nothing if its gain is fixed-point-free. The example shows what can happen otherwise.

\begin{example}[Partial leakage]\label{ex:leak}
Consider the triangle of Figure~\ref{fig:tech}(a), with $k=2$, gains $g_1=g_2=I$, and
\[
g_d=U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad (a,b)\,U=(a,a+b).
\]
The closed walk around the triangle that starts at $x$ and follows the orientations of the edges has gain $g_dg_1g_2=U$. So the triangle is unbalanced, but its gain is not fixed-point-free, since $(0,1)U=(0,1)$. The shares of the parties are $\sigma_1=\rho_y-\rho_w$ and $\sigma_2=\rho_w-\rho_x$, and $\rho_y=\rho_xU-s$. Hence
\[
\sigma_1+\sigma_2=\rho_y-\rho_x=\rho_x(U-I)-s=(0,\rho_{x,1})-s,
\]
where $\rho_{x,1}$ is the first coordinate of $\rho_x$. So the parties $e_1$ and $e_2$ together learn the first coordinate $s_1$ of the secret. They learn nothing about the second one: for every secret, $\rho_x$ and $\rho_w$ are independent and uniformly distributed, so $\sigma_2$ is uniformly distributed and independent of $\rho_x$, and the second coordinate $\rho_{x,1}-s_2$ of $\sigma_1+\sigma_2$ is uniformly distributed and independent of $\sigma_2$. Thus the distribution of $(\sigma_1,\sigma_2)$ depends on $s_1$, but not on $s_2$, and the scheme realizes no access structure. If $U$ is replaced by a matrix $g_d$ such that $g_dg_1g_2$ is $I$ or fixed-point-free, the parties $e_1,e_2$ recover the secret or learn nothing about it, respectively.
\end{example}

The problem in Example~\ref{ex:leak} is a cycle that is neither balanced nor fixed-point-free. This motivates the following definition.

\begin{definition}[Perfect gain graphs]\label{def:perfect}
A gain graph is \emph{perfect} if each of its cycles is balanced or fixed-point-free.
\end{definition}

The name refers to the schemes that these gain graphs define: by Theorem~\ref{thm:gainscheme} below, if $(H,g)$ is perfect, then in the scheme $\Sigma(H,g,d)$ every set of parties either recovers the secret or learns nothing about it, so the scheme is a perfect ideal scheme. Every gain graph with gains in $\F^*$ is perfect, and so is every gain graph in which all cycles are balanced. For $k\ge2$, the difficulty is to construct perfect gain graphs whose balanced cycles are prescribed; this is the subject of Sections~\ref{sec:fat} and~\ref{sec:gadget}. We first explain how the authorized sets recover the secret.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
\node[vtx,label=below:{$d^-$}] (a) at (0,0) {};
\node[vtx,label=below:{$d^+$}] (b) at (2.6,0) {};
\node[vtx] (p1) at (3.2,1.3) {};
\node[vtx] (p2) at (1.3,2.15) {};
\node[vtx] (p3) at (-0.6,1.3) {};
\draw[bal] (b) -- (p1) -- (p2) -- (p3) -- (a);
\draw[dealer,dir] (a) -- node[below] {$d$} (b);
\node[green!45!black] at (1.3,1.2) {$W$};
\node[align=center] at (1.3,-1.35) {(a) \ref{R1}: $W\cup\{d\}$ is balanced,\\ and $s=\xi_Wg_d$};
\end{tikzpicture}
\hspace{1.3cm}
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
\node[vtx,label=below:{$d^-$}] (a) at (0,0) {};
\node[vtx,label=below:{$d^+$}] (b) at (2.0,0) {};
\node[vtx] (x1) at (-0.9,0.75) {};
\node[vtx] (x2) at (-2.15,1.55) {};
\node[vtx] (x3) at (-2.15,-0.05) {};
\node[vtx] (y1) at (3.3,0.75) {};
\draw[sel] (a) -- (x1);
\draw[unb] (x1) -- (x2) -- (x3) -- (x1);
\draw[unb] (b) to[bend left=35] (y1);
\draw[unb] (b) to[bend right=35] (y1);
\draw[dealer,dir] (a) -- node[below] {$d$} (b);
\node[red!75!black] at (-1.72,0.75) {$C^-$};
\node[red!75!black] at (2.3,0.98) {$C^+$};
\node[align=center] at (0.7,-1.35) {(b) \ref{R2}: $\rho_{d^-}$ and $\rho_{d^+}$ are revealed,\\ and $s=\rho_{d^-}g_d-\rho_{d^+}$};
\end{tikzpicture}
\caption{The two ways of recovering the secret in a perfect gain graph (Remark~\ref{rem:recover}). The dealer's edge $d$ is dashed. (a) The parties of a path $W$ (green) between the ends of $d$, such that the cycle $W\cup\{d\}$ is balanced, compute $s=\xi_Wg_d$. (b) The ends of $d$ are joined by parties to the fixed-point-free cycles $C^-$ and $C^+$ (red). The shares of $C^-$ reveal the labels of its vertices, and the share of the blue edge then reveals $\rho_{d^-}$; the shares of the digon $C^+$ reveal $\rho_{d^+}$. The ends of $d$ may also lie in the same unbalanced component.}\label{fig:recover}
\end{figure}

\begin{remark}[How authorized sets recover the secret]\label{rem:recover}
Let $W=(v_0,e_1,\dots,e_\ell,v_\ell)$ be a walk whose edges are parties. A forward step from $x$ to $y$ along $e$ satisfies $\rho_y=\rho_xg_e-\sigma_e$, and a backward step satisfies $\rho_y=(\rho_x+\sigma_e)g_e^{-1}$. Composing these relations, the shares of the edges of $W$ determine a vector $\xi_W$ such that
\[
\rho_{v_\ell}=\rho_{v_0}\,g(W)+\xi_W\qquad\text{for every choice of the labels.}
\]
This gives two ways of recovering the secret, which correspond to the conditions~\ref{R1} and~\ref{R2} of Theorem~\ref{thm:zaslavsky} for the edge $d$; see Figure~\ref{fig:recover}.
\begin{enumerate}[label=(\alph*)]
\item Let $W$ be a path from $d^+$ to $d^-$ such that the cycle $W\cup\{d\}$ is balanced. Its closed walk that starts at $d^+$, follows $W$ and returns along $d$ has gain $g(W)g_d=I$. Since $\rho_{d^-}=\rho_{d^+}g(W)+\xi_W$,
\[
s=\rho_{d^-}g_d-\rho_{d^+}=\rho_{d^+}\big(g(W)g_d-I\big)+\xi_Wg_d=\xi_Wg_d .
\]
\item Let $W$ be a closed walk around a fixed-point-free cycle, starting at $x$. Then $\rho_x(I-g(W))=\xi_W$, so $\rho_x=\xi_W(I-g(W))^{-1}$ is determined by the shares. Using walks from $x$, the labels of all the vertices that the parties connect to $x$ are determined as well. If both ends of $d$ are connected in this way to fixed-point-free cycles, the parties know $\rho_{d^-}$ and $\rho_{d^+}$, and hence $s=\rho_{d^-}g_d-\rho_{d^+}$. For instance, four parties that form two fixed-point-free digons, one at each end of $d$, recover the secret in this way.
\end{enumerate}
Theorem~\ref{thm:gainscheme} shows that, if the gain graph is perfect, these are the only ways to learn anything about the secret.
\end{remark}

The key step is to compute, for a set $X$ of edges, the dimension of the space of labelings that give the share $0$ to every edge of $X$.

\begin{lemma}\label{lem:zero}
Let $(H,g)$ be a gain graph with gains in $\GL_k(\F)$. For $X\subseteq E$ let
\[
\cZ_X=\big\{\rho=(\rho_v)_{v\in V}\in(\F^k)^V:\ \rho_{e^+}=\rho_{e^-}g_e\text{ for every }e\in X\big\}.
\]
\begin{enumerate}[label=(\alph*)]
\item If $\rho\in\cZ_X$ and $W$ is a walk with edges in $X$ from $x$ to $y$, then $\rho_y=\rho_xg(W)$.
\item Let $K$ be a balanced component of $X$. Then every closed walk in $K$ has gain $I$, and the restrictions to the vertices of $K$ of the elements of $\cZ_X$ form a space of dimension $k$.
\item Let $K$ be a component of $X$ that contains a fixed-point-free cycle. Then $\rho_v=0$ for every $\rho\in\cZ_X$ and every vertex $v$ of $K$.
\item If $(H,g)$ is perfect, then $\dim\cZ_X=k\,\beta(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By induction on the length of $W$, it suffices to consider one step, along an edge $e\in X$ from $x$ to $y$. If the step is forward, then $\rho_y=\rho_xg_e$. Otherwise $x=e^+$ and $y=e^-$, and $\rho_x=\rho_yg_e$ gives $\rho_y=\rho_xg_e^{-1}$.

(b) Fix a vertex $v_0$ of $K$ and a spanning tree $T$ of $K$, and for every vertex $v$ of $K$ let $W_v$ be the path in $T$ from $v_0$ to $v$. By (a), every $\rho\in\cZ_X$ satisfies $\rho_v=\rho_{v_0}g(W_v)$, so its restriction to $K$ is determined by $\rho_{v_0}$. Conversely, let $\xi\in\F^k$. Define $\rho_v=\xi\,g(W_v)$ for the vertices $v$ of $K$, and $\rho_v=0$ for all other vertices. We check that $\rho\in\cZ_X$. Edges of $X$ outside $K$ join vertices with label $0$. Let $e$ be an edge of $K$, with $e^-=x$ and $e^+=y$; we need $\xi g(W_x)g_e=\xi g(W_y)$, that is, $g(W_x)\,g_e\,g(W_y)^{-1}=I$. This is the gain of the closed walk that goes from $v_0$ to $x$ in $T$, crosses $e$, and returns from $y$ to $v_0$ in $T$. If $e\in T$, then $W_y$ is $W_x$ followed by the step along $e$, or $W_x$ is $W_y$ followed by the step back along $e$, and the gain is clearly $I$. If $e\notin T$, let $w$ be the last common vertex of $W_x$ and $W_y$, and write $W_x=W_wW'_x$ and $W_y=W_wW'_y$. Then $W'_x$, the step along $e$, and the reverse of $W'_y$ form a closed walk around a cycle of $K$, starting at $w$, and
\[
g(W_x)\,g_e\,g(W_y)^{-1}=g(W_w)\;g\big(W'_x\,e\,W_y'^{-1}\big)\;g(W_w)^{-1}=g(W_w)\,I\,g(W_w)^{-1}=I,
\]
because $K$ is balanced. So the restrictions form a space isomorphic to $\F^k$ via $\rho\mapsto\rho_{v_0}$. Finally, let $W$ be a closed walk in $K$ starting at $x$. By (a), $\rho_x=\rho_xg(W)$ for every $\rho\in\cZ_X$. Since $\rho_x=\rho_{v_0}g(W_x)$ with $\rho_{v_0}$ arbitrary and $g(W_x)$ invertible, $\rho_x$ takes every value in $\F^k$. Hence $g(W)=I$.

(c) Let $C\subseteq K$ be a fixed-point-free cycle, $x$ a vertex of $C$ and $W$ a closed walk around $C$ starting at $x$. By (a), $\rho_x=\rho_xg(W)$, that is, $\rho_x(g(W)-I)=0$, so $\rho_x=0$. For any vertex $v$ of $K$ there is a walk $W'$ in $K$ from $x$ to $v$, and $\rho_v=\rho_xg(W')=0$.

(d) The conditions that define $\cZ_X$ only relate labels of vertices in the same component of $X$. So $\dim\cZ_X$ is the sum, over the components $K$ of $X$, of the dimensions of the spaces of restrictions to $K$. Since $(H,g)$ is perfect, every unbalanced component contains a fixed-point-free cycle. By (b) and (c), balanced components contribute $k$ and unbalanced components contribute $0$.
\end{proof}

Together with Zaslavsky's theorem, Lemma~\ref{lem:zero} gives our main result on gain graphs. Recall that $M(H,g)$ denotes the frame matroid of the gain graph $(H,g)$, the matroid of Theorem~\ref{thm:zaslavsky} for the biased graph formed by $H$ and the balanced cycles of $(H,g)$.

\begin{theorem}\label{thm:gainscheme}
Let $(H,g)$ be a perfect gain graph with gains in $\GL_k(\F)$, and let $\Phi_e$ $(e\in E)$ be the matrices defined above.
\begin{enumerate}[label=(\alph*)]
\item The matrices $(\Phi_e)_{e\in E}$ form a $k$-linear representation of $M(H,g)$ over $\F$. That is, $\rank(\Phi_X)=k\big(|V|-\beta(X)\big)$ for every $X\subseteq E$.
\item Let $\F=\F_q$ and $d\in E$. Then $\Sigma(H,g,d)$ is an ideal multilinear scheme over $\F_q$ with secret length $k$ that realizes the port $\Gamma_d(M(H,g))$. A set $A\subseteq P$ is authorized if and only if it satisfies~\ref{R1} or~\ref{R2} for the edge $e=d$, that is, if and only if
\begin{itemize}
\item $A$ contains a path $W$ from $d^+$ to $d^-$ such that the cycle $W\cup\{d\}$ is balanced, or
\item $d^-$ and $d^+$ both lie in unbalanced components of $A$.
\end{itemize}
The shares of every other set of parties are independent of the secret.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) For $X\subseteq E$, the space $\cZ_X$ is exactly the set of vectors $u=\rho$ with $u\Phi_X=0$. By~\ref{L:nullity} and Lemma~\ref{lem:zero}(d),
\begin{equation}\label{eq:rankframe}
\rank(\Phi_X)=k|V|-\dim\cZ_X=k\big(|V|-\beta(X)\big),
\end{equation}
and $|V|-\beta(X)$ is the rank of $X$ in $M(H,g)$ by Theorem~\ref{thm:zaslavsky}(a).

(b) The matrix $\Phi_d$ has rank $k$, so $d$ is not a loop of $M(H,g)$. By (a) and Theorem~\ref{thm:ports}(a), the scheme $\Sigma(H,g,d)$, which is defined by the matrices $\Phi_d$ and $\Phi_e$ ($e\in P$), realizes $\Gamma_d(M(H,g))$. A set $A\subseteq P$ belongs to $\Gamma_d(M(H,g))$ if and only if $d\in\cl(A)$, which is characterized by Theorem~\ref{thm:zaslavsky}(c).
\end{proof}

For $k=1$, every gain graph is perfect, and Theorem~\ref{thm:gainscheme} gives Theorem~\ref{thm:linear}. The matroid $M(H,g)$, and hence the access structure, depend only on the set of balanced cycles of $(H,g)$. In Appendix~\ref{app:elementary} (Proposition~\ref{prop:elemgain}), we give a self-contained proof of Theorem~\ref{thm:gainscheme}, which does not use Zaslavsky's theorem: it shows directly that $X\mapsto|V|-\beta(X)$ is the rank function of a matroid, and that the authorized sets are those described in Theorem~\ref{thm:gainscheme}(b). That proof only uses linear algebra.

\begin{remark}[Frames, Dowling geometries and division rings]\label{rem:frame}
If we add to the family $(\Phi_e)_{e\in E}$ one matrix for each vertex $v$, namely the matrix whose block indexed by $v$ is $I$ and whose other blocks are $0$, then the argument of Lemma~\ref{lem:zero} shows that we obtain a $k$-linear representation of a larger matroid, in which the new elements form a basis, the frame, and every edge is spanned by the two frame elements of its ends. There are two classical situations in which every gain graph is perfect. First, the gains may belong to a finite group $G\subseteq\GL_k(\F)$ in which every element other than $I$ is fixed-point-free. If $\F$ is finite, such a group is a Frobenius complement, because $\F^k\rtimes G$ is then a Frobenius group with complement $G$. For the complete graph on $r$ vertices with one edge for each element of $G$ between every two vertices, the extended matroid is the Dowling geometry of rank $r$ of $G$~\cite{Dow73}, so we obtain $k$-linear representations of these Dowling geometries, in agreement with the result of Mat\'u\v{s} and Ben-Efraim~\cite{MB20} that the Dowling geometries of Frobenius complements are multilinear. Second, the gains may belong to a subring $D$ of the ring of $k\times k$ matrices over $\F$ that contains $I$ and is a division ring, such as the quaternions inside the $4\times4$ real matrices. Then $g-I\in D$ is $0$ or invertible for the gain $g$ of every cycle, and Theorem~\ref{thm:gainscheme}(a) gives $k$-linear representations over $\F$ of the frame matroids of gain graphs over $D$, which are representable over $D$~\cite{Zas03}. Our gains are of neither kind: for instance, the permutation matrices $T_x$ of Section~\ref{sec:gadget} are neither $I$ nor fixed-point-free. In our construction, perfectness is a property of the specific gain graph, and not of the group generated by its gains. Finally, readers familiar with skew partial fields may view Theorem~\ref{thm:gainscheme}(a) in the framework of Pendavingh and van Zwam~\cite{Pen13}, in which $k$-linear representations over $\F$ correspond to representations over the skew partial field formed by the ring of $k\times k$ matrices over $\F$ and the group $\GL_k(\F)$. In these terms, a gain graph is perfect if and only if $I-g$ is either $0$ or invertible for the gain $g$ of every cycle.
\end{remark}

\section{The Fat Cycle and the Access Structures \texorpdfstring{$\Gamma_B$}{Gamma\_B}}\label{sec:fat}

In this section, we define the graph on which all our constructions take place, the fat cycle, and a family of biased graphs on it, one for every set $B$ of binary words in which any two words differ in at least two positions. The balanced cycles of the biased graph of $B$ are the long cycles of the words of $B$, and the ports of their frame matroids are the access structures $\Gamma_B$. We show that different sets $B$ give different access structures, and that $\Gamma_B$ is the access structure of the scheme of Construction~\ref{cons:gainscheme} whenever some perfect gain graph on the fat cycle has exactly the long cycles of the words of $B$ as balanced cycles. Finally, we fix the code that provides the sets $B$. The construction of the gains is the subject of Section~\ref{sec:gadget}.

\subsection{The Fat Cycle}

\begin{definition}[Fat cycle]\label{def:fat}
Let $t\ge3$. The \emph{fat cycle} $H_t$ is the graph with vertex set $\Z_t$ that has, for every \emph{position} $i\in\Z_t$ and every \emph{letter} $\ell\in\{0,1\}$, an edge $e_{i,\ell}$ with tail $i$ and head $i+1$. A \emph{word} is a sequence $z=(z_0,\dots,z_{t-1})\in\{0,1\}^t$, which we also write as a string $z_0z_1\cdots z_{t-1}$. The \emph{long cycle} of $z$ is $C_z=\{e_{0,z_0},e_{1,z_1},\dots,e_{t-1,z_{t-1}}\}$.
\end{definition}

So $H_t$ is obtained from a cycle of length $t$ by replacing every edge by two parallel edges, and it has $2t$ edges. The long cycle $C_z$ goes once around $H_t$, and at every position $i$ it uses the edge with letter $z_i$. The two edges at a position $i$ are parallel, and they form a \emph{digon}: a closed walk around the digon $\{e_{i,0},e_{i,1}\}$ goes from $i$ to $i+1$ along one of its edges and comes back to $i$ along the other one. There are no other cycles.

\begin{lemma}\label{lem:cycles}
The cycles of $H_t$ are the $t$ digons $\{e_{i,0},e_{i,1}\}$ and the $2^t$ long cycles. Given gains $g_{i,\ell}=g_{e_{i,\ell}}$, the gain of the long cycle $C_z$, read from the vertex $0$ along the orientation of the edges, is $g_{0,z_0}g_{1,z_1}\cdots g_{t-1,z_{t-1}}$, and the gain of the digon $\{e_{i,0},e_{i,1}\}$, read from $i$ along $e_{i,0}$, is $g_{i,0}\,g_{i,1}^{-1}$.
\end{lemma}

\begin{proof}
In a cycle, every vertex of the cycle is incident with exactly two of its edges. So if a cycle contains two parallel edges, joining $i$ and $i+1$, then these two edges are all its edges at $i$ and at $i+1$, and the cycle is this digon. A cycle with at least three edges therefore contains at most one edge at each position, so it corresponds to a cycle of the simple cycle graph on $\Z_t$, and the only such cycle uses all $t$ positions. The formulas for the gains follow from the definition of the gain of a walk.
\end{proof}

Figure~\ref{fig:cycles} shows examples of balanced and unbalanced cycles of $H_4$, for a perfect gain graph whose only balanced cycle is the long cycle $C_{0000}$. This gain graph is given by Theorem~\ref{thm:realize} with $m=1$ and $S=\{0\}$, and its gains are given in the caption. Recall that a cycle is balanced if and only if the product of the gains along a closed walk around it is the identity matrix $I$ (Definition~\ref{def:balanced}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\scriptsize}]
\fatsquare
\draw[bal] (v0) to[bend left=32] (v1);
\draw[bal] (v1) to[bend left=32] (v2);
\draw[bal] (v2) to[bend left=32] (v3);
\draw[bal] (v3) to[bend left=32] (v0);
\fatsquaredots
\node[align=center,text width=3.3cm] at (0.95,-1.15) {(a) $C_{0000}$: balanced};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[scale=0.95,every node/.style={font=\scriptsize}]
\fatsquare
\draw[unb] (v0) to[bend right=32] (v1);
\draw[unb] (v1) to[bend right=32] (v2);
\draw[unb] (v2) to[bend right=32] (v3);
\draw[unb] (v3) to[bend right=32] (v0);
\fatsquaredots
\node[align=center,text width=3.3cm] at (0.95,-1.15) {(b) $C_{1111}$: unbalanced};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[scale=0.95,every node/.style={font=\scriptsize}]
\fatsquare
\draw[unb] (v0) to[bend left=32] (v1);
\draw[unb] (v1) to[bend right=32] (v2);
\draw[unb] (v2) to[bend right=32] (v3);
\draw[unb] (v3) to[bend left=32] (v0);
\fatsquaredots
\node[align=center,text width=3.3cm] at (0.95,-1.15) {(c) $C_{0110}$: unbalanced};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[scale=0.95,every node/.style={font=\scriptsize}]
\fatsquare
\draw[unb] (v2) to[bend left=32] (v3);
\draw[unb] (v2) to[bend right=32] (v3);
\fatsquaredots
\node[align=center,text width=3.3cm] at (0.95,-1.15) {(d) a digon: unbalanced};
\end{tikzpicture}
\caption{Balanced and unbalanced cycles of the fat cycle $H_4$, for the perfect gain graph of Theorem~\ref{thm:realize} with $m=1$ and $S=\{0\}$. All edges are oriented clockwise, from the vertex $i$ to the vertex $i+1$. At every position, the outer edge has the letter $0$ and the inner edge has the letter $1$, and $d=e_{0,0}$ is the outer edge at the position $0$. The gains are $g_{i,0}=\Delta_{i+1}$ and $g_{i,1}=\theta^{w_i}\,T_1\Delta_{i+1}$, where $(\Delta_1,\Delta_2,\Delta_3,\Delta_4)=(\X,\Zop,\X^{-1},\Zop^{-1})$ and $(w_0,w_1,w_2,w_3)=(1,1,2,-4)$ (Section~\ref{sec:gadget}). A cycle is balanced if and only if the product of the gains along a closed walk around it is $I$; in this gain graph, all the other cycles are fixed-point-free. (a) The long cycle of $0000$ has gain $\X\Zop\X^{-1}\Zop^{-1}=[\X,\Zop]=I$, because $0\in S$: it is balanced. (b) The long cycle of $1111$ has gain $\theta^{1+1+2-4}\,[T_1\X T_1,\Zop]=\zeta I$, because $1\notin S$. (c) The long cycle of $0110$ has gain $\theta^3\,\X T_1\Zop T_1\X^{-1}\Zop^{-1}$, a non-trivial power of $\theta$ times a matrix whose eighth power is $I$. (d) The digon at the position $2$ has gain $g_{2,0}\,g_{2,1}^{-1}=\theta^{-2}\,T_1$, and similarly for the other digons.}\label{fig:cycles}
\end{figure}

\subsection{Biased Graphs on the Fat Cycle}

The \emph{distance} between two words is the number of positions in which they differ. The following lemma determines the sets of long cycles that are the balanced cycles of a biased graph on $H_t$.

\begin{lemma}\label{lem:biased}
The theta graphs of $H_t$ are the sets formed by the two edges at one position and one edge at every other position. Consequently, for $B\subseteq\{0,1\}^t$, the pair $(H_t,\cB_B)$ with $\cB_B=\{C_z:\ z\in B\}$ is a biased graph if and only if any two words of $B$ are at distance at least $2$.
\end{lemma}

\begin{proof}
Let a theta graph be formed by three paths $W_1,W_2,W_3$ with the same ends $u\neq v$ and no common inner vertices. By Lemma~\ref{lem:cycles}, its three cycles $W_i\cup W_j$ are digons or long cycles. Suppose that two of them are long cycles, say $W_1\cup W_2$ and $W_1\cup W_3$. The long cycle $W_1\cup W_2$ goes through all the vertices of $H_t$, while the inner vertices of $W_3$ do not lie on $W_1\cup W_2$. Hence $W_3$ has no inner vertices, and similarly $W_2$ has none. Then $W_2$ and $W_3$ are single edges with the ends $u$ and $v$, and $W_2\cup W_3$ is a digon. So every theta graph contains a digon, say $W_1\cup W_2=\{e_{i,0},e_{i,1}\}$, with ends $i$ and $i+1$. The path $W_3$ joins $i$ and $i+1$ and avoids $e_{i,0}$ and $e_{i,1}$, so it is a path with one edge at every position other than $i$. This proves the first claim.

A theta graph with the edges $e_{i,0}$ and $e_{i,1}$ at the position $i$ contains the digon $\{e_{i,0},e_{i,1}\}\notin\cB_B$ and two long cycles $C_z$ and $C_{z'}$, where $z$ and $z'$ have the letters $0$ and $1$ at the position $i$ and agree at all the other positions. Every two words at distance $1$ arise in this way. So some theta graph contains exactly two cycles of $\cB_B$ if and only if $B$ contains two words at distance $1$.
\end{proof}

\begin{definition}[The matroids $M_B$ and the access structures $\Gamma_B$]\label{def:GammaB}
Let $B\subseteq\{0,1\}^t$ be a set of words any two of which are at distance at least $2$. We write $M_B$ for the frame matroid of the biased graph $(H_t,\cB_B)$ of Lemma~\ref{lem:biased}, and $\beta_B(X)$ for the number of balanced components of a set $X$ of edges in this biased graph, that is, of components of $X$ that contain no digon and no long cycle $C_z$ with $z\notin B$. From now on, the dealer is the edge $d=e_{0,0}$, from $d^-=0$ to $d^+=1$, and the access structure $\Gamma_B$ is the port $\Gamma_d(M_B)$, on the set $P=E(H_t)\setminus\{d\}$ of the other $2t-1$ edges.
\end{definition}

By Theorem~\ref{thm:zaslavsky}(a), the rank function of $M_B$ is $r_B(X)=t-\beta_B(X)$, and a set $A\subseteq P$ is authorized in $\Gamma_B$ if and only if $\beta_B(A\cup\{d\})=\beta_B(A)$. Figure~\ref{fig:beta} and Example~\ref{ex:beta} illustrate these numbers.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,every node/.style={font=\scriptsize}]
\fatsquare
\draw[sel] (v1) to[bend right=32] (v2);
\draw[sel] (v2) to[bend left=32] (v3);
\fatsquaredots
\node[align=center,text width=3.3cm] at (0.95,-1.15) {(a) $\beta_B=2$, $r_B=2$};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[scale=0.95,every node/.style={font=\scriptsize}]
\fatsquare
\draw[sel] (v1) to[bend left=32] (v2);
\draw[sel] (v1) to[bend right=32] (v2);
\draw[sel] (v3) to[bend right=32] (v0);
\fatsquaredots
\node[align=center,text width=3.3cm] at (0.95,-1.15) {(b) $\beta_B=1$, $r_B=3$};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[scale=0.95,every node/.style={font=\scriptsize}]
\fatsquare
\draw[sel] (v0) to[bend left=32] (v1);
\draw[sel] (v1) to[bend left=32] (v2);
\draw[sel] (v2) to[bend left=32] (v3);
\draw[sel] (v3) to[bend left=32] (v0);
\fatsquaredots
\node[align=center,text width=3.3cm] at (0.95,-1.15) {(c) $\beta_B=1$, $r_B=3$};
\end{tikzpicture}
\hfill
\begin{tikzpicture}[scale=0.95,every node/.style={font=\scriptsize}]
\fatsquare
\draw[sel] (v0) to[bend left=32] (v1);
\draw[sel] (v1) to[bend right=32] (v2);
\draw[sel] (v2) to[bend right=32] (v3);
\draw[sel] (v3) to[bend right=32] (v0);
\fatsquaredots
\node[align=center,text width=3.3cm] at (0.95,-1.15) {(d) $\beta_B=0$, $r_B=4$};
\end{tikzpicture}
\caption{The number $\beta_B(X)$ of balanced components of $X$, and the rank $r_B(X)=4-\beta_B(X)$, for $B=\{0000\}$ and four sets $X$ of edges of $H_4$, shown thick (see Example~\ref{ex:beta}). The outer and inner edges have the letters $0$ and $1$. The isolated vertex $0$ in (a) is a component too.}\label{fig:beta}
\end{figure}

\begin{example}[Computing $\beta_B$]\label{ex:beta}
Let $t=4$ and $B=\{0000\}$, which corresponds to the gain graph of Figure~\ref{fig:cycles}; the dealer is the outer edge $d=e_{0,0}$ at the top of the pictures. Figure~\ref{fig:beta} shows four sets $X$.
\begin{enumerate}[label=(\alph*)]
\item $X=\{e_{1,1},e_{2,0}\}$ has the components $\{0\}$ and $\{1,2,3\}$, which contain no cycles. So $\beta_B(X)=2$.
\item $X=\{e_{1,0},e_{1,1},e_{3,1}\}$ has the components $\{1,2\}$, which contains the digon $\{e_{1,0},e_{1,1}\}$ and is unbalanced, and $\{3,0\}$, which is a single edge. So $\beta_B(X)=1$.
\item $X=C_{0000}$ is connected and its only cycle is $C_{0000}$, with $0000\in B$. So $\beta_B(X)=1$.
\item $X=C_{0111}$ is connected and its only cycle is $C_{0111}$, with $0111\notin B$. So $\beta_B(X)=0$.
\end{enumerate}
Panels (c) and (d) show how the rule $A\in\Gamma_B\Leftrightarrow\beta_B(A\cup\{d\})=\beta_B(A)$ works. The set $A=C_{0000}\setminus\{d\}=\{e_{1,0},e_{2,0},e_{3,0}\}$ is a path through all the vertices, so $\beta_B(A)=1$, and adding $d$ closes the balanced cycle of (c), so $\beta_B(A\cup\{d\})=1$. Hence $A$ is authorized, in agreement with condition~\ref{GB1} of Proposition~\ref{prop:GB} below. The set $A'=C_{0111}\setminus\{d\}=\{e_{1,1},e_{2,1},e_{3,1}\}$ also satisfies $\beta_B(A')=1$, but $\beta_B(A'\cup\{d\})=0$ by (d), so $A'$ is unauthorized. Finally, $A'\cup\{e_{0,1}\}=C_{1111}$ is authorized by condition~\ref{GB2}, because it is connected and contains the unbalanced long cycle $C_{1111}$.
\end{example}

\begin{proposition}\label{prop:GB}
Let $B$ be as in Definition~\ref{def:GammaB}. A set $A\subseteq P$ belongs to $\Gamma_B$ if and only if
\begin{enumerate}[label=(\roman*)]
\item\label{GB1} $\{e_{i,z_i}:\ 1\le i\le t-1\}\subseteq A$ for some $z\in B$ with $z_0=0$, or
\item\label{GB2} the vertices $0$ and $1$ lie in unbalanced components of $A$, that is, in components that contain a digon or a long cycle $C_z$ with $z\notin B$.
\end{enumerate}
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:zaslavsky}(c), $A\in\Gamma_B$ if and only if $A$ satisfies~\ref{R1} or~\ref{R2} for the edge $d$, whose ends are $0$ and $1$. Condition~\ref{R2} is~\ref{GB2}. A path in $P$ between $1$ and $0$ is either the single edge $e_{0,1}$, which forms the digon $\{d,e_{0,1}\}$ with $d$, or a path $\{e_{i,z_i}:1\le i\le t-1\}$, which forms the long cycle $C_z$ with $d$, where $z_0=0$. Digons are not balanced, and $C_z$ is balanced if and only if $z\in B$. So condition~\ref{R1} is~\ref{GB1}.
\end{proof}

Adding edges to $A$ clearly preserves conditions~\ref{GB1} and~\ref{GB2}, as it must. The next proposition is the reason for considering the access structures $\Gamma_B$. It uses the following notion, which is defined for every set of words.

\begin{definition}[Realizing a set of words]\label{def:realize}
Let $B\subseteq\{0,1\}^t$. A gain function $g$ on $H_t$ \emph{realizes} $B$ if $(H_t,g)$ is perfect and its balanced cycles are exactly the long cycles $C_z$ with $z\in B$.
\end{definition}

\begin{proposition}\label{prop:GammaB}
Let $B$ be as in Definition~\ref{def:GammaB}, and let $g$ be a gain function on $H_t$, with gains in $\GL_k(\K)$, that realizes $B$. Then the matrices $\Phi_e$ of $(H_t,g)$ form a $k$-linear representation of $M_B$ over $\K$. If $\K=\F_q$, then $\Sigma(H_t,g,d)$ is an ideal multilinear scheme over $\F_q$ with secret length $k$ that realizes $\Gamma_B$.
\end{proposition}

\begin{proof}
The balanced cycles of $(H_t,g)$ are the cycles of $\cB_B$, so $M(H_t,g)=M_B$, and Theorem~\ref{thm:gainscheme} applies.
\end{proof}

The hypothesis on $B$ is necessary: if a gain function realizes a set $B$, then any two words of $B$ are at distance at least $2$, because the balanced cycles of a gain graph form a biased graph (Section~\ref{sec:graphs}), and Lemma~\ref{lem:biased} applies. Directly, if $z,z'\in B$ differed only in the position $i$, then, read from the vertex $i+1$, the gains of $C_z$ and $C_{z'}$ would be $hg_{i,z_i}=I$ and $hg_{i,z'_i}=I$, where $h$ is the product of the gains at the positions $i+1,\dots,i-1$; so $g_{i,0}=g_{i,1}$, and the digon at the position $i$ would be balanced.

We now show that the matroids $M_B$ are connected and pairwise different. In Appendix~\ref{app:elementary}, Lemmas~\ref{lem:elemconnected} and~\ref{lem:elemdistinct} give proofs of these facts that only use the description of $\Gamma_B$ in Proposition~\ref{prop:GB}, for the sets $B$ that are realized by some gain function.

\begin{lemma}\label{lem:connected}
Let $B$ be as in Definition~\ref{def:GammaB}. For every party $e$, the following set $A_e$ contains $e$, and $A_e\cup\{d\}$ is a circuit of $M_B$:
\begin{itemize}
\item $A_e=\{e_{0,1},e_{1,0},e_{1,1}\}$ if $e=e_{0,1}$;
\item $A_e=\{e_{0,1}\}\cup\{e_{j,0}:1\le j<i\}\cup\{e_{i,0},e_{i,1}\}$ if $e=e_{i,\ell}$ with $1\le i\le t-2$;
\item $A_e=\{e_{0,1},e_{t-1,0},e_{t-1,1}\}$ if $e=e_{t-1,\ell}$.
\end{itemize}
Consequently, $A_e$ is a minimal authorized set of $\Gamma_B$, and $M_B$ and $\Gamma_B$ are connected.
\end{lemma}

\begin{proof}
In the first case, $A_e\cup\{d\}$ consists of the digons $\{d,e_{0,1}\}$ and $\{e_{1,0},e_{1,1}\}$, which have exactly the common vertex $1$. In the third case, it consists of the digons $\{d,e_{0,1}\}$ and $\{e_{t-1,0},e_{t-1,1}\}$, which have exactly the common vertex $0$. In the second case, it consists of the digon $\{d,e_{0,1}\}$, with the ends $0$ and $1$, the digon $\{e_{i,0},e_{i,1}\}$, with the ends $i$ and $i+1\le t-1$, and the path $\{e_{j,0}:1\le j<i\}$ from $1$ to $i$, which is empty if $i=1$ and otherwise meets the two digons only at its ends. So $A_e\cup\{d\}$ is a tight or a loose handcuff. Its only cycles are its two digons, which are not balanced, so it is contrabalanced, and it is a circuit of $M_B$ by Theorem~\ref{thm:zaslavsky}(b). Since it contains $d$, the set $A_e$ is a minimal authorized set of $\Gamma_d(M_B)=\Gamma_B$ (Section~\ref{sec:matroids}). So $d$ lies in a common circuit with every other element, $M_B$ is connected by Fact~\ref{fact:conn}, and $\Gamma_B$ is connected.
\end{proof}

\begin{lemma}\label{lem:distinct}
Let $B_1\neq B_2$ be two sets of words as in Definition~\ref{def:GammaB}. Then $M_{B_1}\neq M_{B_2}$ and $\Gamma_{B_1}\neq\Gamma_{B_2}$.
\end{lemma}

\begin{proof}
A long cycle is neither a theta graph nor a handcuff, so, by Theorem~\ref{thm:zaslavsky}(b), the long cycles that are circuits of $M_B$ are the cycles $C_z$ with $z\in B$. Hence $M_{B_1}\neq M_{B_2}$. These matroids are connected by Lemma~\ref{lem:connected}, so their ports at $d$ are different by Lehman's theorem (Theorem~\ref{thm:lehman}).
\end{proof}

Lemma~\ref{lem:elemdistinct} gives explicit sets of parties that distinguish $\Gamma_{B_1}$ from $\Gamma_{B_2}$.

\subsection{The Code}\label{sec:code}

We now fix the sets $B$ that we use. We start with an example.

\begin{example}[The code for $t=4$ and $t=8$]\label{ex:code}
For $t=4$, the code is $\cC=\{0000,1111\}$: the long cycle of each of its words uses the same letter at the four positions. For $t=8$, each word of $\cC$ is a pair $x=(x_1,x_2)\in\Z_2^2$ written four times: for instance, $(0,1)$ gives the word $01010101$, whose long cycle is shown in Figure~\ref{fig:fat}, and $(1,1)$ gives $11111111$. So the code has $4$ words, and two different words differ in at least four positions.
\end{example}

In general, let $t=4m$ with $m\ge1$. We write the positions as pairs $(b,j)$ with $b\in[4]$ (the \emph{block}) and $j\in[m]$, where $(b,j)$ stands for the position $(b-1)m+j-1\in\Z_t$, and we write $e_{(b,j),\ell}$ for the edge with letter $\ell$ at position $(b,j)$; in particular $d=e_{(1,1),0}$. For a word $z$, we write $z_{(b,j)}$ for its letter at the position $(b,j)$. We identify the elements of $\Z_2$ with the letters $0$ and $1$. For $x=(x_1,\dots,x_m)\in\Z_2^m$, let $x^{(4)}\in\{0,1\}^t$ be the word with letter $x_j$ at every position $(b,j)$, so that each of the four blocks reads $x$. Let
\[
\cC=\{x^{(4)}:\ x\in\Z_2^m\},\qquad |\cC|=2^m,
\]
and for $S\subseteq\Z_2^m$ let
\[
\cC_S=\{x^{(4)}:\ x\in S\}\subseteq\cC,\qquad \Gamma_S=\Gamma_{\cC_S},\qquad M_S=M_{\cC_S}.
\]
Two different words of $\cC$ differ in at least four positions, so $M_S$ and $\Gamma_S$ are defined for every $S$. (In the self-contained route of Appendix~\ref{app:elementary}, $M_S$ is defined by its rank function $t-\beta_{\cC_S}$, which is a matroid rank function by Proposition~\ref{prop:elemgain} once Theorem~\ref{thm:realize} provides a gain function that realizes $\cC_S$.) Lemma~\ref{lem:distinct} applies to these sets: the $2^{2^m}$ sets $S\subseteq\Z_2^m$ give $2^{2^m}$ different access structures $\Gamma_S$, on $8m-1$ parties. In Section~\ref{sec:gadget} we show that every set $\cC_S$ can be realized by gains over suitable extensions of every finite field, which gives ideal multilinear schemes over every finite field. Commuting gains, and in particular the gains of linear schemes, cannot do this.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
\fatoctagon
\fatoctagoncodeword
\fatoctagondots
\node at ({90-45*0-22.5}:2.62) {\small $(1,1)$};
\node at ({90-45*1-22.5}:2.62) {\small $(1,2)$};
\node at ({90-45*2-22.5}:2.62) {\small $(2,1)$};
\node at ({90-45*3-22.5}:2.62) {\small $(2,2)$};
\node at ({90-45*4-22.5}:2.62) {\small $(3,1)$};
\node at ({90-45*5-22.5}:2.62) {\small $(3,2)$};
\node at ({90-45*6-22.5}:2.62) {\small $(4,1)$};
\node at ({90-45*7-22.5}:2.62) {\small $(4,2)$};
\node[above] at (v0) {\small $0$};
\end{tikzpicture}
\caption{The fat cycle $H_8$, which is the case $m=2$. All edges are oriented clockwise, from the vertex $i$ to the vertex $i+1$, where the vertex $0$ is at the top, and the outer and the inner edge at every position have the letters $0$ and $1$. Position $(b,j)$ is the $j$-th position of block $b$. The thick cycle is the long cycle of the codeword $(0,1)^{(4)}=01010101$; it contains the dealer's edge $d=e_{(1,1),0}$.}\label{fig:fat}
\end{figure}

\begin{remark}[The rectangle rule]\label{rem:rectangle}
Suppose that all the gains commute with each other, as is the case for $k=1$, when the gains are nonzero field elements. Then the gain of $C_{x^{(4)}}$ is the product of the gains of its edges in any order. Let $m=2$ and $x_1,x'_1,x_2,x'_2\in\Z_2$. Each edge appears the same number of times on both sides of
\[
g\big(C_{(x_1,x_2)^{(4)}}\big)\;g\big(C_{(x'_1,x'_2)^{(4)}}\big)=g\big(C_{(x_1,x'_2)^{(4)}}\big)\;g\big(C_{(x'_1,x_2)^{(4)}}\big),
\]
so this identity holds. Hence, if three of these four long cycles are balanced, so is the fourth. The sets $\cC_S$ that can be realized by commuting gains are therefore very special. In fact, by Nelson's theorem~\cite{Nel18}, ideal linear schemes realize at most $2^{O(N^3)}$ of the access structures $\Gamma_S$, where $N=8m-1$.
\end{remark}

\begin{example}[Non-commuting gains break the rule]\label{ex:pauli}
Let $q$ be odd and consider the matrices
\[
R=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad D=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad RD=-DR ,
\]
known as Pauli matrices: $R$ swaps the two coordinates and $D$ changes the sign of the second one. Consider the fat cycle $H_4$ with the gains $g_{0,0}=g_{1,0}=I$, $g_{0,1}=R$, $g_{1,1}=D$, $g_{2,\ell}=g_{0,\ell}^{-1}$ and $g_{3,\ell}=g_{1,\ell}^{-1}$. The long cycle of the word $(x_1,x_2,x_1,x_2)$ has gain
\[
g_{0,x_1}\,g_{1,x_2}\,g_{0,x_1}^{-1}\,g_{1,x_2}^{-1}=[g_{0,x_1},g_{1,x_2}],
\]
where $[g_1,g_2]=g_1g_2g_1^{-1}g_2^{-1}$ denotes the commutator. It is $I$ for $(x_1,x_2)\in\{(0,0),(0,1),(1,0)\}$, and $RDR^{-1}D^{-1}=-I$ for $(x_1,x_2)=(1,1)$; the matrix $-I$ is fixed-point-free because $q$ is odd. So three of these cycles are balanced and the fourth is not, which is impossible with commuting gains, for which all four commutators are $I$. (Some other cycles of this small example, such as the digons, are neither balanced nor fixed-point-free, so this gain graph is not perfect; the construction of Section~\ref{sec:gadget} also takes care of them.)
\end{example}

The construction in the next section extends this example in two ways. A \emph{pointer} lets one commutator handle every $x\in\Z_2^m$ at the same time, so that an arbitrary set $S\subseteq\Z_2^m$ can be prescribed. A \emph{lock} makes all the other cycles fixed-point-free.

\section{Gains for Every Set of Codewords}\label{sec:gadget}

In this section, we show that for every set $S\subseteq\Z_2^m$ there are gains on the fat cycle $H_{4m}$ that realize $\cC_S$, over every field that contains suitable elements $\zeta$ and $\theta$. Throughout the section, we fix $m\ge1$, a set $S\subseteq\Z_2^m$ with complement $\Sbar=\Z_2^m\setminus S$, a field $\K$, and an element $\zeta\in\K$ of multiplicative order $c\in\{2,3\}$, that is, $\zeta^c=1\neq\zeta$. Exponents of $\zeta$ can then be taken in $\Z_c$. Later, $\K$ will be a finite field, with $\zeta=-1$ and $c=2$ in odd characteristic, and $\zeta$ a cube root of unity and $c=3$ in characteristic $2$; or the field $\Q$ of rational numbers, with $\zeta=-1$ and $c=2$.

\subsection{A Toy Machine}

Our gains are $k\times k$ matrices whose rows and columns are indexed by the configurations of a toy machine. The machine has an array of $2^m$ \emph{cells}, indexed by the elements of $\Z_2^m$, each of which contains an element of $\Z_c$, and a \emph{pointer} that points to one of the cells. Formally, the contents of the cells are given by a function $y:\Z_2^m\to\Z_c$, where $y(u)$ is the content of the cell $u$; we call $y$ an \emph{array}, and we write $\Z_c^{\Z_2^m}$ for the set of arrays. For a cell $u$, let $\one_u$ be the array with $1$ in the cell $u$ and $0$ in the other cells, and for a set $J\subseteq\Z_2^m$ of cells, let $y(J)=\sum_{u\in J}y(u)\in\Z_c$ be the total content of the cells of $J$. A \emph{configuration} is a pair $(p,y)$ formed by the cell $p\in\Z_2^m$ under the pointer and an array $y$. Let
\[
\Omega=\Z_2^m\times\Z_c^{\Z_2^m},\qquad k=|\Omega|=2^m\,c^{2^m}.
\]
For instance, for $m=1$ and $c=2$ there are $2$ cells and $4$ arrays, and $k=8$.

We work in the space $\K^\Omega$ of row vectors indexed by $\Omega$, with standard basis vectors $\be_{p,y}$ (in boldface, not to be confused with the edges of the fat cycle). A $k\times k$ matrix $\Mop$ with rows and columns indexed by $\Omega$ is determined by the vectors $\be_{p,y}\Mop$, which are its rows. Since $\be(\Mop\Mop')=(\be\Mop)\Mop'$, a product of matrices acts on the basis vectors from left to right; this is the order in which the gains of the edges of a walk are multiplied. We use three kinds of matrices. For $x\in\Z_2^m$,
\begin{align*}
\be_{p,y}\,T_x&=\be_{p+x,\,y} &&\text{(move the pointer by $x$),}\\
\be_{p,y}\,\X&=\be_{p,\,y+\one_p} &&\text{(increment the cell under the pointer),}\\
\be_{p,y}\,\Zop&=\zeta^{\,y(J_p)}\,\be_{p,y} &&\text{(multiply by a phase),}
\end{align*}
where
\[
J_p=p+\Sbar=\{p+x:\ x\in\Sbar\}.
\]
The set $J_p$ consists of the cells whose position relative to the pointer is an element of $\Sbar$: the cell $p+x$ belongs to $J_p$ if and only if $x\notin S$. So the phase matrix $\Zop$ reads the total content of the cells that lie at the offsets $x\notin S$ from the pointer, and it is the only one of the three matrices that depends on $S$. The matrices $T_x$ and $\X$ are permutation matrices, and $\Zop$ is diagonal with powers of $\zeta$ on the diagonal. They are invertible: $T_x^{-1}=T_x$, because $x+x=0$ in $\Z_2^m$, $\be_{p,y}\X^{-1}=\be_{p,y-\one_p}$ and $\be_{p,y}\Zop^{-1}=\zeta^{-y(J_p)}\be_{p,y}$. Also $T_xT_{x'}=T_{x+x'}$.

\begin{example}\label{ex:machine}
Let $m=1$, $c=2$, $\zeta=-1$ and $S=\{0\}$, so that $\Sbar=\{1\}$ and $J_p=\{p+1\}$: the phase matrix reads the cell that is not under the pointer. We write an array $y$ as the pair $(y(0),y(1))$. Let $y=(1,0)$, as in Figure~\ref{fig:machine}. Then $\be_{0,y}T_1=\be_{1,y}$, which moves the pointer from the cell $0$ to the cell $1$, and $\be_{0,y}\X=\be_{0,(0,0)}$, which increments the content of the cell $0$ modulo $2$. The phase matrix gives $\be_{0,y}\Zop=\zeta^{y(1)}\be_{0,y}=\be_{0,y}$ and $\be_{1,y}\Zop=\zeta^{y(0)}\be_{1,y}=-\be_{1,y}$.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small}]
\fill[black!15] (1,0) rectangle ++(1,0.8);
\foreach \u/\y in {0/1,1/0}{
  \draw[thick] (\u,0) rectangle ++(1,0.8);
  \node at (\u+0.5,0.4) {$\y$};
  \node[above] at (\u+0.5,0.8) {\scriptsize cell $\u$};}
\draw[thick,-{Stealth[length=2.2mm]}] (0.5,-0.75) -- (0.5,-0.08);
\node[below] at (0.5,-0.75) {$p=0$};
\node[below] at (1,-1.45) {(a) $J_0=\{1\}$, factor $\zeta^{y(1)}=1$};
\end{tikzpicture}
\hspace{1.8cm}
\begin{tikzpicture}[every node/.style={font=\small}]
\fill[black!15] (0,0) rectangle ++(1,0.8);
\foreach \u/\y in {0/1,1/0}{
  \draw[thick] (\u,0) rectangle ++(1,0.8);
  \node at (\u+0.5,0.4) {$\y$};
  \node[above] at (\u+0.5,0.8) {\scriptsize cell $\u$};}
\draw[thick,-{Stealth[length=2.2mm]}] (1.5,-0.75) -- (1.5,-0.08);
\node[below] at (1.5,-0.75) {$p=1$};
\node[below] at (1,-1.45) {(b) $J_1=\{0\}$, factor $\zeta^{y(0)}=\zeta$};
\end{tikzpicture}
\caption{Two configurations $(p,y)$ of the toy machine of Example~\ref{ex:machine}, with $m=1$, $c=2$, $S=\{0\}$ and the same array $y=(1,0)$. The shaded cell is the set $J_p=\{p+1\}$ read by the phase matrix $\Zop$, which multiplies $\be_{p,y}$ by $\zeta^{y(J_p)}$.}\label{fig:machine}
\end{figure}

\subsection{The Key Identity}

For invertible matrices $g_1,g_2$ we write $[g_1,g_2]=g_1g_2g_1^{-1}g_2^{-1}$ for their commutator.

\begin{lemma}[Key identity]\label{lem:key}
For every $x\in\Z_2^m$,
\[
\big[\,T_x\X T_x,\ \Zop\,\big]=\begin{cases}I&\text{if }x\in S,\\ \zeta\,I&\text{if }x\notin S.\end{cases}
\]
\end{lemma}

\begin{proof}
Let $\X_x=T_x\X T_x$. Then $\be_{p,y}\X_x=\be_{p+x,y}\X T_x=\be_{p+x,\,y+\one_{p+x}}T_x=\be_{p,\,y+\one_{p+x}}$. So $\X_x$ increments the cell $p+x$, at offset $x$ from the pointer, without moving the pointer, and $\be_{p,y}\X_x^{-1}=\be_{p,\,y-\one_{p+x}}$. Now apply the four factors of $[\X_x,\Zop]=\X_x\Zop\X_x^{-1}\Zop^{-1}$ to $\be_{p,y}$, in order, from left to right:
\begin{align*}
\be_{p,y}\ &\xmapsto{\ \X_x\ }\ \be_{p,\,y+\one_{p+x}}\ \xmapsto{\ \Zop\ }\ \zeta^{(y+\one_{p+x})(J_p)}\,\be_{p,\,y+\one_{p+x}}\\
&\xmapsto{\ \X_x^{-1}\ }\ \zeta^{(y+\one_{p+x})(J_p)}\,\be_{p,y}\ \xmapsto{\ \Zop^{-1}\ }\ \zeta^{(y+\one_{p+x})(J_p)-y(J_p)}\,\be_{p,y}\\
&=\ \zeta^{\,\one_{p+x}(J_p)}\,\be_{p,y}.
\end{align*}
The exponent $\one_{p+x}(J_p)$ is $1$ if $p+x\in J_p$ and $0$ otherwise. By the definition of $J_p$, we have $p+x\in J_p$ if and only if $x\notin S$. This does not depend on the configuration $(p,y)$, which proves the lemma.
\end{proof}

In words: applied to a basis vector, the commutator increments one cell, applies the phase, decrements the cell, and removes the phase. The net effect is a factor $\zeta$ exactly when the modified cell is one of the cells read by the phase, and whether this happens depends only on $x$. In Example~\ref{ex:machine}, the commutator is $I$ for $x=0$ and $\zeta I=-I$ for $x=1$.

\begin{remark}[More algebra: clock and shift matrices]\label{rem:weyl}
Readers familiar with tensor products may view $\K^\Omega$ as $\K^{\Z_2^m}\otimes\bigotimes_{u\in\Z_2^m}\K^{\Z_c}$, with one tensor factor for the pointer and one for each cell. For a fixed cell $p$ under the pointer, $\X_x$ acts on the factor of the cell $p+x$ as the cyclic shift matrix, and $\Zop$ acts on the factor of every cell of $J_p$ as the diagonal clock matrix $\mathrm{diag}(1,\zeta,\dots,\zeta^{c-1})$. Lemma~\ref{lem:key} then follows from the commutation relation between the shift and clock matrices, which goes back to Sylvester~\cite{Syl1882} and Weyl~\cite{Wey50}; these matrices are also known as the generalized Pauli matrices, and for $c=2$ they are the matrices $R$ and $D$ of Example~\ref{ex:pauli}. The direct computation above avoids tensor products.
\end{remark}

\begin{remark}[Commutators as tests]\label{rem:barrington}
Using commutators to test a condition is a classical trick in computational complexity. Barrington~\cite{Bar89} used commutators of permutations of five elements to compute the conjunction of two bits with branching programs of bounded width. In the same spirit, the long cycle of a codeword $x^{(4)}$ is a program that reads $x$ four times and evaluates the commutator of Lemma~\ref{lem:key}, which tests whether $x\in S$.
\end{remark}

\subsection{The Gains Along the Fat Cycle}

We now distribute these matrices along the fat cycle, so that the long cycle of a codeword $x^{(4)}$ computes the commutator of Lemma~\ref{lem:key}. For $j\in[m]$, let $\epsilon_j\in\Z_2^m$ be the vector with $1$ in the coordinate $j$ and $0$ elsewhere, so that $x=\sum_jx_j\epsilon_j$. Let $(\Delta_1,\Delta_2,\Delta_3,\Delta_4)=(\X,\Zop,\X^{-1},\Zop^{-1})$. For a position $(b,j)$ and a letter $\ell\in\{0,1\}=\Z_2$ we define
\begin{equation}\label{eq:Lambda}
\Lambda_{(b,j)}(\ell)=\begin{cases}T_{\ell\epsilon_j}&\text{if }j<m,\\ T_{\ell\epsilon_m}\,\Delta_b&\text{if }j=m.\end{cases}
\end{equation}
So an edge with letter $1$ at a position $(b,j)$ moves the pointer by $\epsilon_j$, an edge with letter $0$ does not move it, and the edges at the last position of each block apply, in addition, one of the four matrices $\X$, $\Zop$, $\X^{-1}$, $\Zop^{-1}$. For a word $z$, let $\Lambda(z)$ be the product of the matrices $\Lambda_{(b,j)}(z_{(b,j)})$ in the order of the positions $(1,1)$, $(1,2)$, \dots, $(1,m)$, $(2,1)$, \dots, $(4,m)$.

\begin{lemma}[Codewords compute commutators]\label{lem:codeword}
For every $x\in\Z_2^m$ we have $\Lambda(x^{(4)})=[T_x\X T_x,\Zop]$. Hence $\Lambda(x^{(4)})=I$ if $x\in S$, and $\Lambda(x^{(4)})=\zeta I$ if $x\notin S$.
\end{lemma}

\begin{proof}
Since $T_{x'}T_{x''}=T_{x'+x''}$, the product over the positions of block $b$ is $T_{x_1\epsilon_1}\cdots T_{x_m\epsilon_m}\Delta_b=T_x\Delta_b$. Therefore, using $T_x^{-1}=T_x$,
\[
\Lambda(x^{(4)})=(T_x\X)(T_x\Zop)(T_x\X^{-1})(T_x\Zop^{-1})=(T_x\X T_x)\,\Zop\,(T_x\X T_x)^{-1}\,\Zop^{-1},
\]
and Lemma~\ref{lem:key} applies.
\end{proof}

Following the long cycle of $x^{(4)}$ from the vertex $0$, the machine moves the pointer by $x$ and increments the cell, moves the pointer back and applies the phase, moves the pointer by $x$ again and decrements the cell, and finally moves the pointer back and removes the phase; see Figure~\ref{fig:tech}(b).

\begin{remark}[Why four blocks]\label{rem:fourblocks}
Reading each coordinate of $x$ only twice does not work with gains of the same kind. Suppose that the long cycle of the word $(x,x)$ has gain $T_xD_1T_xD_2$ for some invertible matrices $D_1,D_2$. If this gain is $I$ for all $x\in S$, then $T_xD_1T_x=D_2^{-1}=T_{x'}D_1T_{x'}$ for all $x,x'\in S$, so $D_1$ commutes with every $T_{x+x'}$. If these sums generate $\Z_2^m$, as they do for most sets $S$, then $D_1$ commutes with every $T_x$, and the gain is $T_xD_1T_xD_2=D_1D_2=I$ for every $x\in\Z_2^m$.
\end{remark}

\subsection{The Exponent of the Gains}

A \emph{generalized permutation matrix} is a matrix with exactly one nonzero entry in each row and in each column. The gains of the digons and of the long cycles of non-codewords are products of the matrices $\Lambda_{(b,j)}(\ell)$ and their inverses. We need one property of these products: a fixed power of each of them is the identity.

\begin{lemma}[Exponent]\label{lem:exponent}
Let $\Mop$ be a product of matrices from $\{T_x:x\in\Z_2^m\}\cup\{\X,\Zop,\X^{-1},\Zop^{-1}\}$. Then $\Mop$ is a generalized permutation matrix whose nonzero entries are powers of $\zeta$, and $\Mop^{2c^2}=I$.
\end{lemma}

\begin{proof}
We say that a matrix $\Mop$ is \emph{affine} if there are $x\in\Z_2^m$, a function $\alpha:\Z_2^m\to\Z_c^{\Z_2^m}$ and a function $\phi:\Omega\to\Z_c$ such that
\begin{equation}\label{eq:affine}
\be_{p,y}\Mop=\zeta^{\,\phi(p,y)}\,\be_{p+x,\,y+\alpha(p)}\qquad\text{for all }(p,y)\in\Omega .
\end{equation}
So $\Mop$ moves the pointer by $x$, adds to the array an array $\alpha(p)$ that only depends on the cell under the pointer, and multiplies by a power of $\zeta$. The matrix $T_x$ is affine, with $\alpha=0$ and $\phi=0$; the matrices $\X$ and $\X^{-1}$ are affine, with translation $0$, $\alpha(p)=\pm\one_p$ and $\phi=0$; and $\Zop$ and $\Zop^{-1}$ are affine, with translation $0$, $\alpha=0$ and $\phi(p,y)=\pm y(J_p)$. If $\Mop$ and $\Mop'$ are affine, with data $(x,\alpha,\phi)$ and $(x',\alpha',\phi')$, then
\[
\be_{p,y}\Mop\Mop'=\zeta^{\,\phi(p,y)+\phi'(p+x,\,y+\alpha(p))}\;\be_{p+x+x',\ y+\alpha(p)+\alpha'(p+x)},
\]
so $\Mop\Mop'$ is affine, with $x+x'$ and $p\mapsto\alpha(p)+\alpha'(p+x)$. Hence every product $\Mop$ as in the lemma is affine, and in particular it is a generalized permutation matrix whose nonzero entries are powers of $\zeta$. Let $(x,\alpha,\phi)$ be its data. Since $x+x=0$, the data of $\Mop^2$ have translation $0$ and $\beta(p)=\alpha(p)+\alpha(p+x)$, so $\Mop^2$ does not move the pointer and adds to the array an array $\beta(p)$ that only depends on the cell $p$ under the pointer. Hence $\Mop^{2c}$ adds $c\,\beta(p)=0$, that is, $\be_{p,y}\Mop^{2c}$ is a power of $\zeta$ times $\be_{p,y}$. So $\Mop^{2c}$ is a diagonal matrix whose diagonal entries are powers of $\zeta$, and $\Mop^{2c^2}=(\Mop^{2c})^c=I$.
\end{proof}

\begin{remark}[More algebra: the lamplighter group]\label{rem:lamplighter}
The \emph{lamplighter group} $L=\Z_c\wr\Z_2^m$ is the set $\Z_c^{\Z_2^m}\times\Z_2^m$ with the product $(y,p)(y',p')=(y+y'(\,\cdot+p),\,p+p')$, in which every cell of the array $y'$ is moved by $p$. Identify the configuration $(p,y)$ with the element $(y,p)$ of $L$. Then $(y,p)(0,x)=(y,p+x)$ and $(y,p)(\one_0,0)=(y+\one_p,p)$, so $T_x$ and $\X$ are the permutation matrices of the right multiplications by the elements $(0,x)$ and $(\one_0,0)$, which generate $L$. The proof of Lemma~\ref{lem:exponent} shows that the exponent of $L$ divides $2c$. Even without this computation, Lagrange's theorem gives $\Mop^{c\cdot k!}=I$ for every generalized permutation matrix $\Mop$ of size $k$ whose nonzero entries are powers of $\zeta$, because the order of a permutation of $k$ elements divides $k!$; the lock below would also work with this exponent, but it would require larger fields.
\end{remark}

\subsection{The Lock}

The products $\Lambda(z)$ for non-codewords $z$ need not be fixed-point-free. For instance, for $m=1$, $c=2$ and $S=\{0\}$, none of them is fixed-point-free, and for $m=2$ and $S=\{(0,0),(1,1)\}$ the word $z=00111100$ gives $\Lambda(z)=I$. Moreover, the gains of the digons are the matrices $\Lambda_{(b,j)}(0)\Lambda_{(b,j)}(1)^{-1}=T_{\epsilon_j}$, and permutation matrices are never fixed-point-free. To make all these cycles fixed-point-free, we multiply the gains by scalars. For $b\in\{1,2,3\}$ and $j\in[m]$, let
\[
\nu_{b,j}=2^{\,3(j-1)+b-1},\qquad\text{and let}\qquad \nu_{0,j}=\nu_{4,j}=0 ,
\]
so that the $3m$ numbers $\nu_{b,j}$ with $b\in\{1,2,3\}$ are the powers $2^0,2^1,\dots,2^{3m-1}$, each one used once. Define the integer \emph{weights}
\[
w_{(b,j)}(\ell)=\ell\,\big(\nu_{b,j}-\nu_{b-1,j}\big)\qquad\text{for }b\in[4],\ j\in[m],\ \ell\in\{0,1\},
\]
and for a word $z$ let $w(z)=\sum_{(b,j)}w_{(b,j)}(z_{(b,j)})$. One can think of $\nu_{b,j}$ as a token: the edge with letter $1$ at the position $(b,j)$ receives the token $\nu_{b,j}$ and gives back the token $\nu_{b-1,j}$ received in the previous block, and the edges with letter $0$ have weight $0$. Along the long cycle of a word, all the tokens are given back if and only if the four blocks agree. For example, for $m=1$, the edges with letter $1$ have the weights $1$, $1$, $2$ and $-4$ at the positions $(1,1)$, $(2,1)$, $(3,1)$ and $(4,1)$. So $w(1111)=1+1+2-4=0$, while $w(0110)=1+2=3$.

\begin{lemma}[Weights]\label{lem:weights}
\begin{enumerate}[label=(\alph*)]
\item $w(z)=0$ if and only if $z\in\cC$.
\item $w_{(b,j)}(1)\neq0$ for every position $(b,j)$.
\item Every $w(z)$, and every $w_{(b,j)}(1)$, has absolute value less than $2^{3m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the following fact: if $\delta_0,\dots,\delta_{h-1}\in\{-1,0,1\}$ are not all $0$, then $\sum_i\delta_i2^i\neq0$. Indeed, if $i_0$ is the smallest index with $\delta_{i_0}\neq0$, then the sum is $2^{i_0}$ times an odd integer.

(a) Regrouping the terms,
\[
w(z)=\sum_{j=1}^m\sum_{b=1}^3\nu_{b,j}\big(z_{(b,j)}-z_{(b+1,j)}\big).
\]
The coefficients $z_{(b,j)}-z_{(b+1,j)}$ belong to $\{-1,0,1\}$, and the numbers $\nu_{b,j}$ are distinct powers of $2$. By the fact above, $w(z)=0$ if and only if $z_{(1,j)}=z_{(2,j)}=z_{(3,j)}=z_{(4,j)}$ for all $j$, that is, if and only if the four blocks of $z$ are equal, which means that $z=x^{(4)}$ for some $x\in\Z_2^m$.

(b) The weight $w_{(b,j)}(1)=\nu_{b,j}-\nu_{b-1,j}$ is $\nu_{1,j}$ for $b=1$, it is $-\nu_{3,j}$ for $b=4$, and it is a difference of two distinct powers of $2$ for $b\in\{2,3\}$. In all cases it is nonzero.

(c) All these numbers have the form $\sum_{i<3m}\delta_i2^i$ with $\delta_i\in\{-1,0,1\}$, so their absolute value is at most $\sum_{i<3m}2^i<2^{3m}$.
\end{proof}

\subsection{The Realization Theorem}

\begin{theorem}\label{thm:realize}
Let $\theta\in\K$ be nonzero, of multiplicative order at least $c^2\cdot2^{3m+1}$ (or of infinite order). Define the gains
\[
g_{(b,j),\ell}=\theta^{\,w_{(b,j)}(\ell)}\,\Lambda_{(b,j)}(\ell)\ \in\GL_k(\K)
\]
on the edges $e_{(b,j),\ell}$ of $H_{4m}$. Then $g$ realizes $\cC_S$.
\end{theorem}

\begin{proof}
Let $o=2c^2$. By Lemma~\ref{lem:cycles} and since scalars commute with all matrices, the long cycle $C_z$, read from the vertex $0$, has gain $\theta^{w(z)}\Lambda(z)$, and the digon at the position $(b,j)$ has gain
\[
\theta^{\,w_{(b,j)}(0)-w_{(b,j)}(1)}\,\Lambda_{(b,j)}(0)\,\Lambda_{(b,j)}(1)^{-1}=\theta^{-w_{(b,j)}(1)}\,T_{\epsilon_j}.
\]
In both cases the gain is $\theta^{w}\Mop$, where $\Mop^o=I$ by Lemma~\ref{lem:exponent}, and $w$ is an integer with $|w|<2^{3m}$ by Lemma~\ref{lem:weights}(c).

Suppose first that $w\neq0$. This is the case for all digons, by Lemma~\ref{lem:weights}(b), and for all $C_z$ with $z\notin\cC$, by Lemma~\ref{lem:weights}(a). We claim that $\theta^w\Mop$ is fixed-point-free. Suppose that $v\in\K^\Omega$ satisfies $v\,\theta^w\Mop=v$. Applying $\theta^w\Mop$ repeatedly, and using $\Mop^o=I$, we get
\[
v=v\,(\theta^w\Mop)^o=\theta^{wo}\,v\,\Mop^o=\theta^{wo}v .
\]
Since $0<|wo|<o\,2^{3m}=c^2\cdot2^{3m+1}$, the order of $\theta$ does not divide $wo$, so $\theta^{wo}\neq1$ and $v=0$. Thus $\theta^w\Mop-I$ has trivial kernel, and it is invertible.

Suppose now that $w=0$. Then the cycle is $C_z$ with $z=x^{(4)}\in\cC$, and its gain is $\Lambda(x^{(4)})$. By Lemma~\ref{lem:codeword}, it is $I$ if $x\in S$, and $\zeta I$ if $x\notin S$; the latter is fixed-point-free because $\zeta\neq1$. Hence every cycle is balanced or fixed-point-free, so $(H_{4m},g)$ is perfect, and the balanced cycles are exactly the $C_{x^{(4)}}$ with $x\in S$.
\end{proof}

\subsection{Schemes over Every Finite Field}

We now choose the field $\K$ and the elements $\zeta$ and $\theta$, using the facts about finite fields of Appendix~\ref{app:algebra}. The element $\theta$ must have a large multiplicative order, which is in general larger than $q-1$; this is why we work over an extension field $\F_{q^a}$, and then use Lemma~\ref{lem:restrict} to go back to $\F_q$.

\begin{corollary}\label{cor:schemes}
Let $q$ be a prime power, $m\ge1$ and $S\subseteq\Z_2^m$. Let $c=2$ if $q$ is odd and $c=3$ if $q$ is even. Let $a\ge1$ be an integer with $q^a>c^2\cdot2^{3m+1}$, with $a$ even if $q$ is even; for instance $a=4m+6$. Then $\Gamma_S$ admits an ideal multilinear scheme over $\F_{q^a}$ with secret length $k=2^mc^{2^m}$, and an ideal multilinear scheme over $\F_q$ with secret length $a\,2^mc^{2^m}$. Moreover, the matroid $M_S$ is $k$-linear over $\F_{q^a}$ and $ak$-linear over $\F_q$.
\end{corollary}

\begin{proof}
Let $\K=\F_{q^a}$ (Fact~\ref{fact:ext}). By Fact~\ref{fact:cyclic}, $\K^*$ has an element $\theta$ of order $q^a-1\ge c^2\cdot2^{3m+1}$. If $q$ is odd, let $\zeta=-1$, which has order $2$ since $1\neq-1$ in odd characteristic. If $q$ is even, then $a$ is even, $3$ divides $q^a-1$ by Lemma~\ref{lem:roots}, and $\zeta=\theta^{(q^a-1)/3}$ has order $3$. By Theorem~\ref{thm:realize}, the gains $g$ realize $\cC_S$, and by Proposition~\ref{prop:GammaB}, $\Sigma(H_{4m},g,d)$ is an ideal multilinear scheme over $\F_{q^a}$ with secret length $k$ for $\Gamma_S$. Lemma~\ref{lem:restrict} turns it into an ideal multilinear scheme over $\F_q$ with secret length $ak$. The statements about $M_S$ follow from Proposition~\ref{prop:GammaB} and Lemma~\ref{lem:klinear}(e). Finally, $a=4m+6$ is even, and $q^{4m+6}\ge2^{4m+6}=64\cdot16^m>18\cdot8^m\ge c^2\cdot2^{3m+1}$.
\end{proof}

\begin{corollary}\label{cor:rational}
For every $S\subseteq\Z_2^m$, the matroid $M_S$ is $2^m2^{2^m}$-linear over the field $\Q$ of rational numbers.
\end{corollary}

\begin{proof}
Take $\K=\Q$, $\zeta=-1$ (so $c=2$) and $\theta=2$, which has infinite multiplicative order. By Theorem~\ref{thm:realize}, the gains $g$ realize $\cC_S$, and Proposition~\ref{prop:GammaB} gives a $2^m2^{2^m}$-linear representation of $M_S$ over $\Q$.
\end{proof}

\begin{remark}[The schemes are explicit]\label{rem:explicit}
Every gain is a scalar $\theta^w$ times a generalized permutation matrix whose nonzero entries are powers of $\zeta$. So every coordinate of every share is a linear combination of two coordinates of the labels, with coefficients of the form $-1$ and $\theta^w\zeta^i$. Over $\Q$, as in Corollary~\ref{cor:rational}, all nonzero entries of the matrices $\Phi_e$ are of the form $\pm1$ or $\pm2^w$.
\end{remark}

\begin{remark}[Three letters]\label{rem:ternary}
The construction also works with three letters at each position, which gives slightly larger families. Let $H_t$ have the edges $e_{i,\ell}$ with $\ell\in\Z_3$, let $t=4m$ and $\cC=\{x^{(4)}:x\in\Z_3^m\}$, and let $S\subseteq\Z_3^m$. The machine has $3^m$ cells, indexed by $\Z_3^m$, and $J_p=p+\Sbar$ as before. Since $T_x$ is no longer an involution, the edge with letter $\ell$ at the position $(b,j)$ moves the pointer by $\eta_b\ell\epsilon_j$, where $(\eta_1,\eta_2,\eta_3,\eta_4)=(1,-1,1,-1)$, so that the long cycle of $x^{(4)}$ computes $(T_x\X)(T_{-x}\Zop)(T_x\X^{-1})(T_{-x}\Zop^{-1})=[T_x\X T_x^{-1},\Zop]$, and Lemma~\ref{lem:key} holds for $[T_x\X T_x^{-1},\Zop]$ with the same proof. The weights use one token for each letter, $\nu_{b,j,\ell}=2^{9(j-1)+3(b-1)+\ell}$ for $b\in\{1,2,3\}$, and $w_{(b,j)}(\ell)=\nu_{b,j,\ell}-\nu_{b-1,j,\ell}$ with $\nu_{0,j,\ell}=\nu_{4,j,\ell}=0$; Lemma~\ref{lem:weights} holds with part (b) in the form $w_{(b,j)}(\ell)\neq w_{(b,j)}(\ell')$ for $\ell\neq\ell'$, which covers the three digons at each position, and with the bound $2^{9m}$ in part (c). In the proof of Lemma~\ref{lem:exponent}, three applications of $\Mop$ bring the pointer back, which gives $\Mop^{3c^2}=I$, and Theorem~\ref{thm:realize} holds for every $\theta$ of multiplicative order at least $3c^2\cdot2^{9m}$. Finally, the theta graphs of $H_t$ also include the triples of parallel edges, whose cycles are digons, so the second statement of Lemma~\ref{lem:biased} still holds, and the other results of Section~\ref{sec:fat} need only notational changes, as in the sets $A_e$ of Lemma~\ref{lem:connected}, where the digon at the position $i$ is replaced by a digon through $e$. With these changes, the proofs of this section and of Section~\ref{sec:proofs} give $2^{3^m}$ access structures on $12m-1$ parties, and Theorem~\ref{thm:main} with $2^{3^{\lfloor(N+1)/12\rfloor}}$ access structures for $N\ge11$, so the constant $\frac18$ becomes $\frac{\log_23}{12}\approx0.132$. We present the binary version because it is simpler: $T_x$ is an involution, no signs are needed, and every position has a single digon.
\end{remark}

\begin{remark}[A non-explicit route]\label{rem:nonexplicit}
Our first approach to the multilinearity of the matroids $M_S$ was not explicit. It realized $\cC_S$ with gains in an abstract group given by generators and relations that satisfy a small cancellation condition, and it used deep results from geometric group theory~\cite{Wis04,HW08,Ago13} to look for finite-dimensional representations of that group in which the images of the gains of all unbalanced cycles are fixed-point-free. In the terminology of DeVos, Funk and Pivotto~\cite{DFP14}, who studied which biased graphs come from group labellings, the first step shows that the biased graphs $(H_{4m},\cB_{\cC_S})$ come from group labellings. The construction of this section avoids all of this and gives explicit labellings by matrices that, in addition, make the gain graph perfect.
\end{remark}

\section{Proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:matroids}}\label{sec:proofs}

The fat cycle $H_{4m}$ has $8m$ edges, so the access structures $\Gamma_S$ have $8m-1$ parties. To obtain access structures on any number $N\ge7$ of parties, we add parties that receive the same share as an existing party. In matroid terms, we add elements parallel to an existing element.

\begin{lemma}[Adding parallel elements]\label{lem:pad}
Let $M$ be a matroid on $E$ with a $k$-linear representation $(\Phi_e)_{e\in E}$ over a field $\F$, let $\tilde e\in E$ be an element that is not a loop, and let $\tilde e_1,\dots,\tilde e_{n_0}$ be new elements. Let $E'=E\cup\{\tilde e_1,\dots,\tilde e_{n_0}\}$, and put $\Phi_{\tilde e_j}=\Phi_{\tilde e}$ for $j\in[n_0]$. For $X\subseteq E'$, let $\hat X=(X\cap E)\cup\{\tilde e\}$ if $X$ contains some $\tilde e_j$, and $\hat X=X$ otherwise.
\begin{enumerate}[label=(\alph*)]
\item The matrices $(\Phi_e)_{e\in E'}$ form a $k$-linear representation over $\F$ of a matroid $M'$ on $E'$ with rank function $r_{M'}(X)=r_M(\hat X)$, and $M'|E=M$.
\item If $M$ is connected, then $M'$ is connected.
\item For every $d\in E$, a set $A\subseteq E\setminus\{d\}$ belongs to $\Gamma_d(M')$ if and only if it belongs to $\Gamma_d(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\Phi_{\tilde e_j}=\Phi_{\tilde e}$, the matrices $\Phi_X$ and $\Phi_{\hat X}$ have the same column space, so $\rank(\Phi_X)=\rank(\Phi_{\hat X})=k\,r_M(\hat X)$, which is a multiple of $k$. Lemma~\ref{lem:klinear}(a) gives the matroid $M'$, and $M'|E=M$ because $\hat X=X$ for $X\subseteq E$. (b) The set $\{\tilde e,\tilde e_j\}$ has rank $r_M(\{\tilde e\})=1$, and its two elements are not loops, so it is a circuit of $M'$. Every two elements of $E$ lie in a common circuit of $M$, which is also a circuit of $M'$ by (a). By Fact~\ref{fact:conn}, $M'$ is connected. (c) follows from $M'|E=M$.
\end{proof}

In terms of schemes, the scheme of Theorem~\ref{thm:ports}(a) for $\Gamma_d(M')$ gives to every new party $\tilde e_j$ the same share as $\tilde e$. In terms of gain graphs, if $M$ is the frame matroid of a perfect gain graph and $\tilde e$ is an edge, then $M'$ is the frame matroid of the perfect gain graph obtained by adding $n_0$ edges parallel to $\tilde e$, with the same orientation and the same gain as $\tilde e$: the digons that they form with $\tilde e$ and with each other are balanced, and every other cycle through a new edge has the same gain as a cycle through $\tilde e$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $N\ge7$, $n=N+1$, $m=\lfloor n/8\rfloor\ge1$ and $n_0=n-8m\in\{0,\dots,7\}$. Consider the fat cycle $H_{4m}$, with $8m$ edges and the dealer's edge $d=e_{(1,1),0}$, and let $\tilde e=e_{(2,1),0}$. For $S\subseteq\Z_2^m$, let $M'_S$ be the matroid on $n$ elements obtained from $M_S$ by adding $n_0$ elements parallel to $\tilde e$, as in Lemma~\ref{lem:pad}, and let $\Gamma'_S=\Gamma_d(M'_S)$, an access structure on $N$ parties. We identify these $N$ parties with the given set of $N$ parties.

Let $\F_q$ be a finite field. By Corollary~\ref{cor:schemes}, $M_S$ is $k'$-linear over $\F_q$ for some $k'\ge1$, and it is connected by Lemma~\ref{lem:connected}. By Lemma~\ref{lem:pad}, $M'_S$ is connected and $k'$-linear over $\F_q$, so $\Gamma'_S$ admits an ideal multilinear scheme over $\F_q$ by Theorem~\ref{thm:ports}(a). The $2^{2^m}$ access structures $\Gamma'_S$ are pairwise different: by Lemma~\ref{lem:pad}(c), the authorized sets of $\Gamma'_S$ that consist of edges of $H_{4m}$ are those of $\Gamma_d(M_S)=\Gamma_S$, and the access structures $\Gamma_S$ are pairwise different by Lemma~\ref{lem:distinct}, because two different codewords differ in at least four positions. This proves the theorem. Finally, $\log_2\log_22^{2^m}=m\ge\frac{N+1}8-1$.
\end{proof}

For a fixed field, the secret length of our schemes can be read off from Corollary~\ref{cor:schemes}. For instance, for odd $q$ it is $a\,2^m2^{2^m}$, where $a$ is the least integer with $q^a>2^{3m+3}$. So the secrets have $2^{2^{\Theta(N)}}$ bits. For the smallest case, $N=7$ and $q=3$, we have $m=1$, $c=2$ and $k=2\cdot2^2=8$, and the least $a$ with $3^a>64$ is $a=4$; so the scheme works over $\F_{81}$ with secrets of $8$ field elements, or over $\F_3$ with secrets of $32$ field elements.

\begin{proof}[Proof of Corollary~\ref{cor:matroids}]
Let $n\ge8$, and let $m$, $n_0$, $\tilde e$ and the matroids $M'_S$ on $n$ elements be as in the previous proof. By Corollary~\ref{cor:schemes} and Lemma~\ref{lem:pad}, $M'_S$ is multilinear over every finite field, and in particular over every prime field $\F_p$. By Corollary~\ref{cor:rational} and Lemma~\ref{lem:pad}, $M'_S$ is multilinear over $\Q$. Every field contains a copy of $\Q$ or of some $\F_p$ (Fact~\ref{fact:prime}), so $M'_S$ is multilinear over every field by Lemma~\ref{lem:klinear}(d). It is connected by Lemmas~\ref{lem:connected} and~\ref{lem:pad}(b). Finally, the matroids $M'_S$ for different sets $S$ are different, since their restrictions $M'_S|E(H_{4m})=M_S$ are different (Lemma~\ref{lem:distinct}).
\end{proof}

\section{Prescribing the Field: Proof of Theorem~\ref{thm:char}}\label{sec:char}

To restrict the fields over which our access structures admit ideal multilinear schemes, we glue to the fat cycle a small matroid that is multilinear only in the desired characteristics. In secret sharing terms, the gluing is a composition: the share of one party is shared again, with a scheme for a small access structure that admits ideal multilinear schemes only over the desired fields.

\subsection{Rigid Matroids of Rank Three}

\begin{definition}\label{def:constructible}
Let $M$ be a matroid of rank $3$ on $E$. A \emph{construction sequence} for $M$ is an ordering $f_1,\dots,f_{|E|}$ of $E$ such that
\begin{enumerate}
\item every $3$-subset of $\{f_1,f_2,f_3,f_4\}$ is a basis, and
\item for every $j\ge5$ there are elements $a,b,a',b'$ among $f_1,\dots,f_{j-1}$ such that $\rk(\{a,b\})=2$, $\rk(\{a',b'\})=2$, $\rk(\{a,b,a',b'\})=3$, and $f_j\in\cl(\{a,b\})\cap\cl(\{a',b'\})$.
\end{enumerate}
$M$ is \emph{constructible} if it has a construction sequence. When we use a construction sequence, we fix such a choice of $a,b,a',b'$ for every $j\ge5$.
\end{definition}

Over a field $\F$, a construction sequence determines vectors $u_e\in\F^{3\times1}$, up to nonzero scalars, as follows. Put $u_{f_1}=(1,0,0)^{\mathsf T}$, $u_{f_2}=(0,1,0)^{\mathsf T}$, $u_{f_3}=(0,0,1)^{\mathsf T}$ and $u_{f_4}=(1,1,1)^{\mathsf T}$. For $j\ge5$, with $a,b,a',b'$ as in the definition, let $u_{f_j}$ be a nonzero vector of $\langle u_a,u_b\rangle\cap\langle u_{a'},u_{b'}\rangle$, provided that this intersection has dimension $1$. Here $\langle\cdot\rangle$ denotes the linear span, and in the rest of this section we write column vectors as tuples when no confusion is possible. The next lemma says that a $k$-linear representation of $M$ has no more freedom than these vectors. To state it without tensor products we use $3\times k$ matrices. For a subspace $L\subseteq\F^{3\times1}$ let
\[
\widehat L=\{Y\in\F^{3\times k}:\ \text{every column of $Y$ belongs to }L\}.
\]

\begin{lemma}\label{lem:hat}
For all subspaces $L,L'\subseteq\F^{3\times1}$:
\begin{enumerate}[label=(\alph*)]
\item $\dim\widehat L=k\dim L$;
\item $\widehat{L\cap L'}=\widehat L\cap\widehat{L'}$ and $\widehat{L+L'}=\widehat L+\widehat{L'}$;
\item if $u\neq0$, then $\widehat{\langle u\rangle}=\{uy:\ y\in\F^{1\times k}\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let the columns of $\Xi\in\F^{3\times\dim L}$ form a basis of $L$. Then $Y\in\widehat L$ if and only if $Y=\Xi R$ for some $R\in\F^{\dim L\times k}$, and $R$ is unique because $\Xi$ has independent columns. (b) The first identity is clear. For the second, $\widehat L+\widehat{L'}\subseteq\widehat{L+L'}$ is clear; conversely, if every column of $Y$ lies in $L+L'$, write each column as a sum of a vector of $L$ and a vector of $L'$, which gives $Y=Y_1+Y_2$ with $Y_1\in\widehat L$ and $Y_2\in\widehat{L'}$. (c) is the case $\Xi=u$ of the proof of (a).
\end{proof}

\begin{lemma}[Rigidity]\label{lem:rigid}
Let $M$ be a constructible matroid of rank $3$ without loops, and suppose that $M$ is $k$-linear over $\F$. Then all the intersections in the construction have dimension $1$, so the vectors $u_e$ are defined, and $(u_e)_{e\in E}$ is a linear representation of $M$ over $\F$.
\end{lemma}

\begin{proof}
Let $(V_e)_{e\in E}$ be the subspaces of a $k$-linear representation, write $V_X=\sum_{e\in X}V_e$, and assume, as we may, that the ambient space is $V_E$, of dimension $3k$. Write $V_i=V_{f_i}$. Since $\{f_1,f_2,f_3\}$ is a basis, $\dim(V_1+V_2+V_3)=3k=\dim V_1+\dim V_2+\dim V_3$, so every $v\in V_E$ can be written in a unique way as $v=v_1+v_2+v_3$ with $v_i\in V_i$. For $i\le3$ let $\chi_i:V_4\to V_i$ map $w$ to $w_i$. Each $\chi_i$ is injective: if $w_i=0$, then $w$ belongs to the sum of the other two spaces $V_{i'}$, and this sum meets $V_4$ only in $0$, because $\{f_4\}\cup\{f_{i'}:i'\le3,\ i'\neq i\}$ is a basis. Since $\dim V_4=\dim V_i=k$, each $\chi_i$ is a bijection. Fix a bijective linear map $\psi:V_4\to\F^{1\times k}$ and define a linear bijection $\tau:V_E\to\F^{3\times k}$ by letting row $i$ of $\tau(v_1+v_2+v_3)$ be $\psi\big(\chi_i^{-1}(v_i)\big)$, for $i=1,2,3$.

We show by induction on $j$ that $\tau(V_{f_j})=\widehat{\langle u_{f_j}\rangle}$. For $i\le3$, $\tau(V_i)$ consists of the matrices whose only nonzero row is row $i$, which is $\widehat{\langle u_{f_i}\rangle}$. For $w\in V_4$ we have $w=\chi_1(w)+\chi_2(w)+\chi_3(w)$, so all three rows of $\tau(w)$ are equal to $\psi(w)$; hence $\tau(V_4)=\{(1,1,1)^{\mathsf T}y:\ y\in\F^{1\times k}\}=\widehat{\langle u_{f_4}\rangle}$. Let $j\ge5$, with $a,b,a',b'$ as in the definition. Since $f_j\in\cl(\{a,b\})$, we have $\dim(V_a+V_b+V_{f_j})=\dim(V_a+V_b)$, so $V_{f_j}\subseteq V_a+V_b$; similarly $V_{f_j}\subseteq V_{a'}+V_{b'}$. By~\ref{L:grassmann},
\[
\dim\big((V_a+V_b)\cap(V_{a'}+V_{b'})\big)=2k+2k-3k=k=\dim V_{f_j},
\]
where $\dim V_{f_j}=k$ because $f_j$ is not a loop. Hence $V_{f_j}=(V_a+V_b)\cap(V_{a'}+V_{b'})$. By induction and Lemma~\ref{lem:hat}(b),
\[
\tau(V_{f_j})=\big(\widehat{\langle u_a\rangle}+\widehat{\langle u_b\rangle}\big)\cap\big(\widehat{\langle u_{a'}\rangle}+\widehat{\langle u_{b'}\rangle}\big)=\widehat{L},\qquad L=\langle u_a,u_b\rangle\cap\langle u_{a'},u_{b'}\rangle .
\]
By Lemma~\ref{lem:hat}(a), $k\dim L=\dim\tau(V_{f_j})=k$, so $L$ is a line, $u_{f_j}$ is defined, and $\tau(V_{f_j})=\widehat{\langle u_{f_j}\rangle}$.

Finally, for every $X\subseteq E$, Lemma~\ref{lem:hat} gives
\[
k\,\rk_M(X)=\dim V_X=\dim\sum_{e\in X}\widehat{\langle u_e\rangle}=\dim\widehat{\langle u_e:e\in X\rangle}=k\dim\langle u_e:\ e\in X\rangle .
\]
So the vectors $u_e$ form a linear representation of $M$.
\end{proof}

\subsection{Two Small Matroids}

\begin{definition}\label{def:Np}
Let $p$ be a prime. The matroid $N_p$ is the vector matroid over $\F_p$ of the following $2p+3$ vectors of $\F_p^3$:
\[
Y=(0,1,0),\quad Z=(0,0,1),\quad W=(0,1,-1),\quad Q_j=(1,j,0),\quad R_j=(1,j,1)\qquad(j\in\F_p).
\]
That is, $N_p$ has these vectors as elements and its rank function is the dimension of the span. The \emph{non-Fano matroid} $F_7^-$ is the vector matroid over $\Q$ of the seven nonzero vectors of $\{0,1\}^3$.
\end{definition}

For $p=2$, the seven vectors of $N_2$ are the seven nonzero vectors of $\F_2^3$, so $N_2$ is the Fano matroid. No two of the vectors defining $N_p$ are proportional, so $N_p$ has no loops and no parallel elements. The following triples are collinear (they have rank $2$), as one checks with $3\times3$ determinants over $\F_p$:
\begin{equation}\label{eq:Nplines}
\{Y,Q_0,Q_j\},\ \{Y,R_0,R_j\}\ (j\neq0),\qquad\{Z,Q_j,R_j\},\ \{W,R_j,Q_{j+1}\}\ (j\in\F_p),\qquad\{Y,Z,W\}.
\end{equation}
In particular $\{W,R_{p-1},Q_0\}$ is collinear. Over the integers,
\begin{equation}\label{eq:closing}
\det\begin{pmatrix}0&1&-1\\1&p-1&1\\1&0&0\end{pmatrix}=p .
\end{equation}

\begin{lemma}\label{lem:gadgets}
\begin{enumerate}[label=(\alph*)]
\item $N_p$ is connected and constructible. For a field $\F$, the matroid $N_p$ is multilinear over $\F$ if and only if $\charop\F=p$, and then it is $k$-linear over $\F$ for every $k\ge1$.
\item $F_7^-$ is connected and constructible. For a field $\F$, the matroid $F_7^-$ is multilinear over $\F$ if and only if $\charop\F\neq2$, and then it is $k$-linear over $\F$ for every $k\ge1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Connectivity.} A collinear triple of pairwise non-parallel elements is a circuit. By~\eqref{eq:Nplines}, every element other than $Y$ lies in such a triple together with $Y$, so $N_p$ is connected by Fact~\ref{fact:conn}.

\emph{Construction sequence.} Start with $Q_0,Y,Z,R_1$, whose vectors $(1,0,0)$, $(0,1,0)$, $(0,0,1)$, $(1,1,1)$ have all $3\times3$ determinants equal to $\pm1$. Then add, in this order,
\[
R_0\in\cl\{Z,Q_0\}\cap\cl\{Y,R_1\},\qquad Q_1\in\cl\{Z,R_1\}\cap\cl\{Y,Q_0\},\qquad W\in\cl\{Y,Z\}\cap\cl\{R_0,Q_1\},
\]
and then, for $j=1,\dots,p-2$,
\[
Q_{j+1}\in\cl\{W,R_j\}\cap\cl\{Y,Q_0\},\qquad R_{j+1}\in\cl\{Z,Q_{j+1}\}\cap\cl\{Y,R_0\}.
\]
All these memberships follow from~\eqref{eq:Nplines}. In each step the two pairs have rank $2$, since there are no parallel elements, and the four elements have rank $3$, as one checks with a determinant equal to $\pm1$.

\emph{Characteristic.} Let $\F$ be any field, and run the construction over $\F$, reading the integer $j$ as the element $j\cdot1$ of $\F$. It gives $u_{Q_0}=(1,0,0)$, $u_Y=(0,1,0)$, $u_Z=(0,0,1)$, $u_{R_1}=(1,1,1)$, then $u_{R_0}=(1,0,1)$, $u_{Q_1}=(1,1,0)$ and $u_W=(0,1,-1)$, and inductively $u_{Q_j}=(1,j,0)$ and $u_{R_j}=(1,j,1)$. For instance, the vectors of $\langle(0,1,-1),(1,j,1)\rangle$ with third coordinate $0$ are the multiples of $(1,j+1,0)$. Suppose that $N_p$ is $k$-linear over $\F$. By Lemma~\ref{lem:rigid}, these vectors represent $N_p$. Since $\{W,R_{p-1},Q_0\}$ has rank $2$ in $N_p$, the determinant~\eqref{eq:closing} vanishes in $\F$, that is, $p\cdot1=0$ in $\F$, and $\charop\F=p$. Conversely, if $\charop\F=p$, then $\F$ contains $\F_p$ (Fact~\ref{fact:prime}), so $N_p$ is linear over $\F$ by Lemma~\ref{lem:klinear}(d), and $k$-linear for every $k$ by Lemma~\ref{lem:klinear}(c).

(b) Label $Q_0=(1,0,0)$, $Y=(0,1,0)$, $Z=(0,0,1)$, $U_0=(1,1,1)$, $U_1=(1,1,0)$, $U_2=(1,0,1)$ and $U_3=(0,1,1)$. Over $\Q$, the collinear triples of $F_7^-$ are the six triples $\{Q_0,Y,U_1\}$, $\{Q_0,Z,U_2\}$, $\{Y,Z,U_3\}$, $\{Z,U_0,U_1\}$, $\{Y,U_0,U_2\}$, $\{Q_0,U_0,U_3\}$; the triple $\{U_1,U_2,U_3\}$ is independent, because
\[
\det\begin{pmatrix}1&1&0\\1&0&1\\0&1&1\end{pmatrix}=-2 .
\]
The sequence $Q_0,Y,Z,U_0,U_1,U_2,U_3$ is a construction sequence, with $U_1\in\cl\{Q_0,Y\}\cap\cl\{Z,U_0\}$, $U_2\in\cl\{Q_0,Z\}\cap\cl\{Y,U_0\}$ and $U_3\in\cl\{Y,Z\}\cap\cl\{Q_0,U_0\}$. Over any field the construction gives the seven vectors of $\{0,1\}^3\setminus\{0\}$. Every triple of them other than $\{U_1,U_2,U_3\}$ has determinant $0$ or $\pm1$, so these vectors represent $F_7^-$ over $\F$ if and only if $-2\neq0$ in $\F$, that is, if and only if $\charop\F\neq2$. By Lemma~\ref{lem:rigid}, $F_7^-$ is multilinear over $\F$ only if $\charop\F\neq2$. Conversely, if $\charop\F\neq2$ then $F_7^-$ is linear over $\F$, hence $k$-linear for every $k$. Connectivity follows as in (a): every element other than $Q_0$ lies on a collinear triple through $Q_0$, since $Y,U_1$ lie on $\{Q_0,Y,U_1\}$, $Z,U_2$ on $\{Q_0,Z,U_2\}$, and $U_0,U_3$ on $\{Q_0,U_0,U_3\}$.
\end{proof}

\begin{remark}[Rigidity and the ports of matroids of rank $3$]\label{rem:rank3}
Lemma~\ref{lem:rigid} shows that every constructible rank-$3$ matroid $M$ without loops is multilinear over exactly the same fields over which it is linear. For example, the multilinear characteristics of the Fano and non-Fano matroids are the classical ones. In secret sharing terms, if $M$ is moreover connected, then by Theorem~\ref{thm:ports} its ports admit ideal multilinear schemes over $\F_q$ if and only if they admit ideal linear schemes over $\F_q$. So, for the ports of these matroids of rank $3$, whose minimal authorized sets have at most three parties~\cite{Far20}, multilinear schemes give no advantage over linear ones in the ideal case. The non-Pappus matroid~\cite{SA98} and the Dowling geometries of rank $3$ of the Frobenius complements that are not cyclic~\cite{MB20} are multilinear and not linear, so they are not constructible.
\end{remark}

\subsection{Parallel Connection and Composition}

Let $M_1$ and $M_2$ be matroids on $E_1$ and $E_2$, with $E_1\cap E_2=\{e_0\}$, where $e_0$ is neither a loop nor a coloop of $M_1$ or of $M_2$. For $X\subseteq E=E_1\cup E_2$ write $X_1=X\cap E_1$ and $X_2=X\cap E_2$ (so $e_0$ belongs to both if $e_0\in X$), and let
\begin{equation}\label{eq:parrank}
\hat r(X)=\rk_1(X_1)+\rk_2(X_2)-\iota(X),\qquad \iota(X)=\begin{cases}1&\text{if }e_0\in\cl_1(X_1)\text{ and }e_0\in\cl_2(X_2),\\0&\text{otherwise,}\end{cases}
\end{equation}
where $\rk_i$ and $\cl_i$ refer to $M_i$. The \emph{parallel connection} $\mathrm{P}(M_1,M_2)$ is the matroid on $E$ with this rank function; it is always a matroid~\cite[Section~7.1]{Oxl11}. We only use it when $M_1$ and $M_2$ are $k$-linear over a common field, and then the next lemma also proves directly that $\hat r$ is a matroid rank function.

\begin{lemma}\label{lem:parallel}
Suppose that $M_1$ and $M_2$ are $k$-linear over the same field $\F$, and let $\widehat M=\mathrm{P}(M_1,M_2)$.
\begin{enumerate}[label=(\alph*)]
\item $\hat r$ is the rank function of a matroid, $\widehat M$ is $k$-linear over $\F$, and $\widehat M|E_i=M_i$ for $i=1,2$.
\item If $M_1$ and $M_2$ are connected, then $\widehat M$ is connected.
\item Let $d\in E_1\setminus\{e_0\}$. A set $A\subseteq E\setminus\{d\}$ belongs to $\Gamma_d(\widehat M)$ if and only if $A_1\in\Gamma_d(M_1)$, or both $A_1\cup\{e_0\}\in\Gamma_d(M_1)$ and $A\cap(E_2\setminus\{e_0\})\in\Gamma_{e_0}(M_2)$.
\end{enumerate}
\end{lemma}

Part (c) says that $\Gamma_d(\widehat M)$ is obtained from $\Gamma_d(M_1)$ by allowing the authorized sets of $\Gamma_{e_0}(M_2)$ to act on behalf of the party $e_0$. The proof of (a) shows how to obtain a scheme for $\Gamma_d(\widehat M)$: share the secret with the scheme for $\Gamma_d(M_1)$, give its share to $e_0$, and in addition share this share of $e_0$ among the parties of $E_2\setminus\{e_0\}$ with a scheme for $\Gamma_{e_0}(M_2)$ and fresh randomness.

\begin{proof}
(a) Let $(\Phi^i_e)_{e\in E_i}$ be a $k$-linear representation of $M_i$ by matrices with $D_i$ rows. Multiplying all the matrices $\Phi^i_e$ on the left by the same invertible matrix does not change the ranks of the matrices $\Phi^i_X$. Since $\rank(\Phi^i_{e_0})=k$, its columns can be completed to a basis of $\F^{D_i\times1}$; multiplying by the inverse of the matrix formed by this basis, we may therefore assume that $\Phi^i_{e_0}$ is formed by the first $k$ columns of the $D_i\times D_i$ identity matrix. We write $\Phi^i_e=\big[\begin{smallmatrix}\Theta^i_e\\ \Psi^i_e\end{smallmatrix}\big]$, with $\Theta^i_e$ formed by the first $k$ rows. Let $D=D_1+D_2-k$ and define $\Phi_e\in\F^{D\times k}$ by
\[
\Phi_e=\begin{bmatrix}\Theta^1_e\\ \Psi^1_e\\ 0\end{bmatrix}\ (e\in E_1),\qquad \Phi_e=\begin{bmatrix}\Theta^2_e\\ 0\\ \Psi^2_e\end{bmatrix}\ (e\in E_2),
\]
where the three blocks of rows have $k$, $D_1-k$ and $D_2-k$ rows. Both definitions give the same matrix for $e=e_0$, namely the first $k$ columns of the identity. In the language of schemes, the first $k$ coordinates of the random vector form the share of $e_0$, the second block is the randomness of the first scheme, and the third block is the randomness of the second scheme.

Let $X\subseteq E$, and let $U_i=\colsp(\Phi_{X_i})$. Then $\colsp(\Phi_X)=U_1+U_2$ and $\dim U_i=k\,\rk_i(X_i)$, because the rows of zeros do not change ranks. The space $U_1$ is contained in the space of vectors whose third block is $0$, and $U_2$ in the space of vectors whose second block is $0$. The intersection of these two spaces is $T=\colsp(\Phi_{e_0})$, the space of vectors supported on the first block. So $U_1\cap U_2=(U_1\cap T)\cap(U_2\cap T)$. By~\ref{L:grassmann},
\[
\dim(U_i\cap T)=\dim U_i+k-\dim(U_i+T)=k\big(\rk_i(X_i)+1-\rk_i(X_i\cup\{e_0\})\big),
\]
which is $k$ if $e_0\in\cl_i(X_i)$ and $0$ otherwise. Since $\dim T=k$, each $U_i\cap T$ is $T$ or $0$. Hence $\dim(U_1\cap U_2)=k\iota(X)$, and
\[
\rank(\Phi_X)=\dim U_1+\dim U_2-\dim(U_1\cap U_2)=k\,\hat r(X).
\]
By Lemma~\ref{lem:klinear}(a), $\hat r$ is the rank function of a matroid $\widehat M$, and $(\Phi_e)$ is a $k$-linear representation of it. For $X\subseteq E_1$ we have $X_2\subseteq\{e_0\}$, and~\eqref{eq:parrank} gives $\hat r(X)=\rk_1(X)$; indeed $\iota(X)=1$ exactly when $e_0\in X$, since $e_0$ is not a loop of $M_2$. So $\widehat M|E_1=M_1$, and similarly $\widehat M|E_2=M_2$.

(b) By (a), every circuit of $M_i$ is a circuit of $\widehat M$. Let $e\in E_1\setminus\{e_0\}$ and $f\in E_2\setminus\{e_0\}$. Since $M_1$ and $M_2$ are connected, there are circuits $C_1\ni e,e_0$ of $M_1$ and $C_2\ni f,e_0$ of $M_2$. Let $X=(C_1\cup C_2)\setminus\{e_0\}$. Then $e_0\in\cl_i(C_i\setminus\{e_0\})$, so $\hat r(X)=(|C_1|-1)+(|C_2|-1)-1=|X|-1$, and $X$ is dependent. For $x\in X$, say $x\in C_1$, the set $C_1\setminus\{x\}$ is independent, so $e_0\notin\cl_1(C_1\setminus\{x,e_0\})$ and $\hat r(X\setminus\{x\})=(|C_1|-2)+(|C_2|-1)=|X\setminus\{x\}|$. The case $x\in C_2$ is symmetric. So every proper subset of $X$ is independent, and $X$ is a circuit of $\widehat M$ that contains $e$ and $f$. Two elements of the same $E_i$ lie in a common circuit of $M_i$. Hence $\widehat M$ is connected.

(c) Let $A\subseteq E\setminus\{d\}$, so that $(A\cup\{d\})_2=A_2$. We have $d\in\cl_{\widehat M}(A)$ if and only if $\hat r(A\cup\{d\})=\hat r(A)$. If $e_0\in\cl_2(A_2)$, then by~\eqref{eq:parrank} and the identity $\rk_1(X)-\iota=\rk_1(X\cup\{e_0\})-1$, valid for $X=A_1$ and $X=A_1\cup\{d\}$ with $\iota=1$ if $e_0\in\cl_1(X)$ and $\iota=0$ otherwise, we get
\[
\hat r(A\cup\{d\})-\hat r(A)=\rk_1(A_1\cup\{d,e_0\})-\rk_1(A_1\cup\{e_0\}),
\]
so $d\in\cl_{\widehat M}(A)$ if and only if $A_1\cup\{e_0\}\in\Gamma_d(M_1)$. If $e_0\notin\cl_2(A_2)$, then $\iota=0$ for both sets and $d\in\cl_{\widehat M}(A)$ if and only if $A_1\in\Gamma_d(M_1)$. Finally, $e_0\in\cl_2(A_2)$ holds if and only if $e_0\in A$ or $A\cap(E_2\setminus\{e_0\})\in\Gamma_{e_0}(M_2)$, and if $e_0\in A$ then $A_1\cup\{e_0\}=A_1$. Combining the cases gives (c).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:char}}

\begin{proof}[Proof of Theorem~\ref{thm:char}]
(a) Let $p$ be a prime, $N\ge2p+9$ and $n=N+1$. Let $n'=n-(2p+2)\ge8$ and $m=\lfloor n'/8\rfloor=\lfloor(N-2p-1)/8\rfloor$. Consider the fat cycle $H_{4m}$ with the dealer's edge $d=e_{(1,1),0}$, and let $e_0=e_{(2,1),0}$ and $\tilde e=e_{(3,1),0}$. For $S\subseteq\Z_2^m$, let $M'_S$ be the matroid on $n'$ elements obtained from $M_S$ by adding $n'-8m$ elements parallel to $\tilde e$ (Lemma~\ref{lem:pad}). Take a copy of $N_p$ whose element $Y$ is identified with $e_0$ and whose other $2p+2$ elements are new, and let
\[
\widehat M_S=\mathrm{P}(M'_S,N_p),
\]
a matroid on $n'+2p+2=n$ elements. It is well defined: both matroids are connected (Lemmas~\ref{lem:connected}, \ref{lem:pad} and~\ref{lem:gadgets}), so $e_0$ is neither a loop nor a coloop of either of them; and both are $k_0$-linear over $\F_p$, where $k_0=a\,2^mc^{2^m}$ is the secret length of Corollary~\ref{cor:schemes} for $q=p$ (for $N_p$ use Lemma~\ref{lem:gadgets}(a)). By Lemma~\ref{lem:parallel}, $\widehat M_S$ is a connected matroid. Let $\Gamma'_S=\Gamma_d(\widehat M_S)$, an access structure on the $N$ elements other than $d$.

Let $q$ be a power of $p$. By Corollary~\ref{cor:schemes} and Lemma~\ref{lem:pad}, $M'_S$ is $k'$-linear over $\F_q$ for some $k'$, and $N_p$ is $k'$-linear over $\F_q$ by Lemma~\ref{lem:gadgets}(a). By Lemma~\ref{lem:parallel}(a), $\widehat M_S$ is $k'$-linear over $\F_q$, and by Theorem~\ref{thm:ports}(a), $\Gamma'_S$ admits an ideal multilinear scheme over $\F_q$. Conversely, let $q$ be a prime power, and suppose that $\Gamma'_S$ admits an ideal multilinear scheme over $\F_q$. By Theorem~\ref{thm:ports}(b), $\widehat M_S$ is multilinear over $\F_q$. So is its restriction $N_p$ (Lemma~\ref{lem:parallel}(a) and Lemma~\ref{lem:klinear}(b)), and $q$ is a power of $p$ by Lemma~\ref{lem:gadgets}(a).

Finally, the access structures $\Gamma'_S$ are pairwise different. Indeed, $\widehat M_S|E(H_{4m})=M_S$ by Lemmas~\ref{lem:parallel}(a) and~\ref{lem:pad}(a). So, for $A\subseteq E(H_{4m})\setminus\{d\}$, we have $A\in\Gamma'_S$ if and only if $A\in\Gamma_d(M_S)=\Gamma_S$, and the access structures $\Gamma_S$ are pairwise different by Lemma~\ref{lem:distinct}.

(b) The proof is the same, with the non-Fano matroid $F_7^-$ instead of $N_p$, with $e_0$ identified with any element of $F_7^-$, with $n'=n-6$ and $m=\lfloor(N-5)/8\rfloor$, and with Lemma~\ref{lem:gadgets}(b) instead of Lemma~\ref{lem:gadgets}(a). The parallel connection is well defined because $M'_S$ and $F_7^-$ are both $k_0$-linear over $\F_3$, where $k_0$ is the secret length of Corollary~\ref{cor:schemes} for $q=3$.
\end{proof}

\appendix

\section{Self-Contained Proofs}\label{app:elementary}

The proofs of Theorem~\ref{thm:gainscheme}, Propositions~\ref{prop:GB} and~\ref{prop:GammaB}, and Lemmas~\ref{lem:connected} and~\ref{lem:distinct} rely on Zaslavsky's theorem on frame matroids (Theorem~\ref{thm:zaslavsky}). In this appendix, we give proofs that only use linear algebra and the facts on matroids recalled in Section~\ref{sec:matroids}. For Theorem~\ref{thm:gainscheme}, the proof is complete. For the results of Section~\ref{sec:fat}, the self-contained route defines $\Gamma_B$ combinatorially and the matroid $M_B$ by its rank function, and it covers the sets $B$ that are realized by some gain function; by Theorem~\ref{thm:realize}, these include the sets $\cC_S$, which are the only ones used in Sections~\ref{sec:gadget} to~\ref{sec:char}. The rest of the paper uses these results only through their statements. So readers who are not familiar with biased graphs can read Sections~\ref{sec:gains} and~\ref{sec:fat} together with this appendix, without Theorem~\ref{thm:zaslavsky}.

\subsection*{Perfect Gain Graphs}

Let $(H,g)$ be a perfect gain graph with gains in $\GL_k(\F)$, where $H=(V,E)$. Without Theorem~\ref{thm:zaslavsky}, we define $M(H,g)$ by its rank function $r(X)=|V|-\beta(X)$, where $\beta(X)$ is the number of balanced components of $X$ (Definition~\ref{def:balanced}). The following proposition shows that this is a matroid, and it proves Theorem~\ref{thm:gainscheme} for it.

\begin{proposition}\label{prop:elemgain}
Let $(H,g)$ be a perfect gain graph with gains in $\GL_k(\F)$, and let $r(X)=|V|-\beta(X)$ for $X\subseteq E$.
\begin{enumerate}[label=(\alph*)]
\item The function $r$ is the rank function of a matroid $M(H,g)$ on $E$, and the matrices $(\Phi_e)_{e\in E}$ form a $k$-linear representation of $M(H,g)$ over $\F$.
\item Let $d\in E$ and $A\subseteq E\setminus\{d\}$, and let $\delta=\beta(A)-\beta(A\cup\{d\})$. Then $\delta\in\{0,1\}$, and $\delta=0$ if and only if $A$ satisfies~\ref{R1} or~\ref{R2} for the edge $e=d$.
\end{enumerate}
Consequently, Theorem~\ref{thm:gainscheme} holds for this matroid $M(H,g)$.
\end{proposition}

\begin{proof}
(a) As in the proof of Theorem~\ref{thm:gainscheme}, Lemma~\ref{lem:zero}(d) and~\ref{L:nullity} give $\rank(\Phi_X)=k\,r(X)$ for every $X\subseteq E$, which is~\eqref{eq:rankframe}. So Lemma~\ref{lem:klinear}(a) applies.

(b) Let $K^-$ and $K^+$ be the components of $A$ that contain $d^-$ and $d^+$. Adding $d$ to $A$ only affects these components.

\emph{Case $K^-\neq K^+$.} In $A\cup\{d\}$ they merge into one component $K=K^-\cup K^+\cup\{d\}$. Since $d$ is the only edge of $K$ between $K^-$ and $K^+$, it lies in no cycle of $K$. So the cycles of $K$ are those of $K^-$ and $K^+$, and $K$ is balanced if and only if both $K^-$ and $K^+$ are. Thus $\delta=1$ if at least one of $K^-,K^+$ is balanced, and $\delta=0$ if both are unbalanced, which is~\ref{R2}. Condition~\ref{R1} cannot hold, since $A$ contains no path between the ends of $d$.

\emph{Case $K^-=K^+=K$.} If $K$ is unbalanced, then so is $K\cup\{d\}$, so $\delta=0$, and~\ref{R2} holds. Suppose that $K$ is balanced. Then~\ref{R2} fails, and $\delta=0$ if $K\cup\{d\}$ is balanced, while $\delta=1$ otherwise. The cycles of $K\cup\{d\}$ are the cycles of $K$, which are balanced, and the cycles $W\cup\{d\}$ for the paths $W$ in $K$ from $d^+$ to $d^-$. Read from $d^+$, the gain of $W\cup\{d\}$ is $g(W)g_d$. For two such paths $W,W'$, the closed walk $WW'^{-1}$ lies in $K$, so $g(W)g(W')^{-1}=I$ by Lemma~\ref{lem:zero}(b). Hence all the cycles through $d$ have the same gain, and $K\cup\{d\}$ is balanced if and only if one of them is balanced, that is, if and only if~\ref{R1} holds.

Finally, $d\in\cl(A)$ if and only if $r(A\cup\{d\})=r(A)$, that is, if and only if $\delta=0$. So, by (b), the authorized sets of $\Gamma_d(M(H,g))$ are those described in Theorem~\ref{thm:gainscheme}(b). Since $\Phi_d$ has rank $k$, part (a) and Theorem~\ref{thm:ports}(a) show that $\Sigma(H,g,d)$ realizes $\Gamma_d(M(H,g))$.
\end{proof}

By Theorem~\ref{thm:zaslavsky}(a), this matroid is the frame matroid of $(H,g)$, but we do not need this fact here.

\subsection*{The Fat Cycle}

For the fat cycle, the elementary route is as follows. For every set $B\subseteq\{0,1\}^t$, let $\beta_B(X)$ be the number of components of $X$ that contain no digon and no long cycle $C_z$ with $z\notin B$, and call the other components \emph{unbalanced}. Let $\Gamma_B$ be the family of the sets $A\subseteq P$ that satisfy condition~\ref{GB1} or~\ref{GB2} of Proposition~\ref{prop:GB}. In this appendix, this combinatorial definition replaces Definition~\ref{def:GammaB}; by Proposition~\ref{prop:GB}, the two definitions agree when any two words of $B$ are at distance at least $2$. This family is monotone, because adding edges to $A$ preserves both conditions; for~\ref{GB2}, a component of a larger set that contains an unbalanced component of $A$ is unbalanced.

Suppose that a gain function $g$ realizes $B$. By Lemma~\ref{lem:cycles}, a component is unbalanced for the gains $g$ if and only if it contains a digon or a long cycle $C_z$ with $z\notin B$, so $\beta(X)=\beta_B(X)$ for every $X$. By Proposition~\ref{prop:elemgain}, $r_B(X)=t-\beta_B(X)$ is the rank function of a matroid $M_B$, which does not depend on $g$, the matrices $\Phi_e$ of $(H_t,g)$ form a $k$-linear representation of $M_B$, and $\Sigma(H_t,g,d)$ realizes the port $\Gamma_d(M_B)$, whose authorized sets are the sets that satisfy~\ref{R1} or~\ref{R2} for the edge $d$. The proof of Proposition~\ref{prop:GB}, which only uses Lemma~\ref{lem:cycles}, shows that these are the sets of $\Gamma_B$. This proves Propositions~\ref{prop:GB} and~\ref{prop:GammaB} for every set $B$ that is realized by some gain function. By Theorem~\ref{thm:realize}, this includes the sets $\cC_S$ of Section~\ref{sec:code}, which are the only sets used in Sections~\ref{sec:gadget} to~\ref{sec:char}. The following two lemmas replace Lemmas~\ref{lem:connected} and~\ref{lem:distinct}.

\begin{lemma}\label{lem:elemconnected}
Let $B\subseteq\{0,1\}^t$. For every party $e$, the set $A_e$ of Lemma~\ref{lem:connected} is a minimal authorized set of $\Gamma_B$ that contains $e$. Consequently, $\Gamma_B$ is connected, and if a gain function realizes $B$, then $M_B$ is connected.
\end{lemma}

\begin{proof}
In each case $A_e$ is connected, contains the vertices $0$ and $1$, and contains a digon, so it satisfies~\ref{GB2}. In each case $A_e$ has no edge at some position $i\in\{1,\dots,t-1\}$: at position $2$ in the first case (recall that $t\ge3$), at position $t-1$ in the second case, and at position $1$ in the third case. So no subset of $A_e$ satisfies~\ref{GB1}, and no subset of $A_e$ contains a long cycle. Let $f\in A_e$. If $f$ belongs to the digon of $A_e$, then $A_e\setminus\{f\}$ has no cycles. Otherwise, $A_e\setminus\{f\}$ leaves the vertex $0$ or the vertex $1$ in a component without cycles: in the first case, the vertex $0$ becomes isolated; in the second case, removing $e_{0,1}$ isolates the vertex $0$, and removing $e_{j,0}$ leaves the vertices $0$ and $1$ on a path; in the third case, removing $e_{0,1}$ isolates the vertex $1$. In all cases~\ref{GB2} fails for $A_e\setminus\{f\}$, so $A_e$ is a minimal authorized set.

If a gain function realizes $B$, then $\Gamma_B=\Gamma_d(M_B)$, as shown above. So $A_e\cup\{d\}$ is a circuit of $M_B$ that contains $e$ and $d$ (Section~\ref{sec:matroids}), and $M_B$ is connected by Fact~\ref{fact:conn}.
\end{proof}

\begin{lemma}\label{lem:elemdistinct}
Let $B\subseteq\{0,1\}^t$ be a set of words any two of which differ in at least two positions, and let $z\in\{0,1\}^t$.
\begin{enumerate}[label=(\alph*)]
\item If $z_0=0$, then $C_z\setminus\{d\}\in\Gamma_B$ if and only if $z\in B$.
\item If $z_0=1$, then $C_z\in\Gamma_B$ if and only if $z\notin B$.
\end{enumerate}
Consequently, if $B_1\neq B_2$ are two such sets, then $\Gamma_{B_1}\neq\Gamma_{B_2}$.
\end{lemma}

\begin{proof}
Recall that $C_z$ contains $d=e_{0,0}$ if and only if $z_0=0$.

(a) The set $A=C_z\setminus\{d\}=\{e_{i,z_i}:1\le i\le t-1\}$ is a path through all the vertices. It has no cycles, so~\ref{GB2} fails. The only word $z'$ with $z'_0=0$ and $\{e_{i,z'_i}:1\le i\le t-1\}\subseteq A$ is $z$ itself, so~\ref{GB1} holds if and only if $z\in B$.

(b) The set $A=C_z$ is connected, contains all the vertices, and its only cycle is $C_z$. If $z\notin B$, then this component is unbalanced, and~\ref{GB2} holds. If $z\in B$, then~\ref{GB2} fails, and~\ref{GB1} would require the word $(0,z_1,\dots,z_{t-1})$, which differs from $z$ only in the position $0$, to belong to $B$; this is impossible. So $A\notin\Gamma_B$.

Finally, if $z\in B_1\setminus B_2$ or $z\in B_2\setminus B_1$, then the set given by (a) or (b) is authorized in exactly one of $\Gamma_{B_1}$ and $\Gamma_{B_2}$.
\end{proof}

\section{Facts about Finite Fields}\label{app:algebra}

This appendix collects the algebraic facts used in the paper. Facts~\ref{fact:prime} and~\ref{fact:ext} are standard results on fields and finite fields, which we quote; see~\cite[Chapters~1 and~2]{Lidl96}. Everything else is proved here from basic linear algebra and group theory.

\begin{fact}[Prime fields]\label{fact:prime}
Every field $\F$ contains a smallest subfield, the subfield generated by $1$. If $p\cdot1=1+\dots+1$ ($p$ terms) is $0$ for some prime $p$, then $p$ is the \emph{characteristic} of $\F$, and this subfield is $\{0,1,2\cdot1,\dots,(p-1)\cdot1\}$, a copy of $\F_p=\Z_p$. Otherwise $\F$ has characteristic $0$, and this subfield is a copy of $\Q$. A finite field $\F$ has prime characteristic $p$; it is a vector space over $\F_p$, of some dimension $b$, and therefore has $q=p^b$ elements.
\end{fact}

\begin{fact}[Existence and uniqueness of finite fields]\label{fact:ext}
For every prime power $q$ there is a field with $q$ elements, and any two fields with $q$ elements are isomorphic~\cite[Theorem~2.5]{Lidl96}; we denote it by $\F_q$. If $q'$ is a power of $q$, then $\F_{q'}$ contains a subfield with $q$ elements~\cite[Theorem~2.6]{Lidl96}. Consequently, for every $a\ge1$ the field $\F_{q^a}$ contains a copy of $\F_q$, and $\F_{q^a}$ is a vector space of dimension $a$ over it.
\end{fact}

The last statement follows from counting: a vector space of dimension $\delta$ over $\F_q$ has $q^\delta$ elements. Concretely, if $f\in\F_q[X]$ is an irreducible polynomial of degree $a$, then $\F_q[X]/(f)$ is a field with $q^a$ elements, with basis $1,X,\dots,X^{a-1}$ over $\F_q$. A familiar example is the field $\F_{2^8}=\F_2[X]/(X^8+X^4+X^3+X+1)$ used in the AES block cipher. Isomorphic fields give the same schemes, up to renaming the field elements, so the access structures that admit ideal multilinear schemes over $\F_q$ do not depend on the choice of the field with $q$ elements.

\begin{fact}\label{fact:cyclic}
The multiplicative group $\F^*=\F\setminus\{0\}$ of a finite field $\F$ is cyclic: there is $\theta\in\F^*$ of multiplicative order $|\F|-1$.
\end{fact}

\begin{proof}
Let $n=|\F|-1$. The order of every element of $\F^*$ divides $n$, by Lagrange's theorem. For a divisor $e$ of $n$, let $\psi(e)$ be the number of elements of order $e$, and let $\varphi(e)$ be the number of integers $1\le i\le e$ with $\gcd(i,e)=1$. If $\psi(e)>0$, let $\alpha$ have order $e$. The $e$ distinct elements $1,\alpha,\dots,\alpha^{e-1}$ are roots of $X^e-1$, a polynomial with at most $e$ roots in $\F$. So every element of order $e$ is a power $\alpha^i$, and $\alpha^i$ has order $e$ if and only if $\gcd(i,e)=1$. Hence $\psi(e)\in\{0,\varphi(e)\}$ for every $e$. On the other hand $\sum_{e\mid n}\psi(e)=n$, and also $\sum_{e\mid n}\varphi(e)=n$, because writing $i/n$ in lowest terms as $j/e$ gives a bijection between $\{1,\dots,n\}$ and the pairs $(e,j)$ with $e\mid n$, $1\le j\le e$ and $\gcd(j,e)=1$. Therefore $\psi(e)=\varphi(e)$ for every $e\mid n$, and in particular $\psi(n)=\varphi(n)\ge1$.
\end{proof}

\begin{lemma}\label{lem:roots}
\begin{enumerate}[label=(\alph*)]
\item If $q$ is odd, then $-1\neq1$ in $\F_q$, so $-1$ has multiplicative order $2$.
\item If $q$ is even and $a$ is even, then $3$ divides $q^a-1$. If moreover $\theta$ has order $q^a-1$ in $\F_{q^a}^*$, then $\zeta=\theta^{(q^a-1)/3}$ has order $3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The characteristic of $\F_q$ is an odd prime, so $1+1\neq0$. (b) Write $q=2^b$. Then $q^a=4^{ab/2}\equiv1\pmod3$. Clearly $\zeta^3=\theta^{q^a-1}=1$, and $\zeta\neq1$ because $(q^a-1)/3<q^a-1$. Since $3$ is prime, $\zeta$ has order $3$.
\end{proof}

\begin{lemma}[Rank and field extensions]\label{lem:rankext}
Let $\F\subseteq\K$ be fields and let $A$ be a matrix with entries in $\F$. Then the rank of $A$ over $\F$ equals its rank over $\K$.
\end{lemma}

\begin{proof}
By Gaussian elimination over $\F$, there is an invertible matrix $L$ with entries in $\F$ such that $LA$ is in row echelon form. Let $\rho$ be the number of nonzero rows of $LA$, which is the rank of $A$ over $\F$. The matrix $L$ is also invertible over $\K$, and the $\rho$ nonzero rows of $LA$ are linearly independent over $\K$, because their leading entries lie in different columns. So the rank of $A$ over $\K$ is also $\rho$.
\end{proof}

\begin{lemma}[Restriction of scalars for representations]\label{lem:rofs}
Fix a basis $\omega_1,\dots,\omega_a$ of $\F_{q^a}$ over $\F_q$, and let $\kappa:\F_{q^a}^{D\times1}\to\F_q^{aD\times1}$ map a vector to the list of the coordinates of its entries in this basis.
\begin{enumerate}[label=(\alph*)]
\item If $V\subseteq\F_{q^a}^{D\times1}$ is an $\F_{q^a}$-subspace of dimension $\delta$, then $\kappa(V)$ is an $\F_q$-subspace of dimension $a\delta$.
\item If $(\Phi_e)_{e\in E}$ is a $k$-linear representation of a matroid $M$ over $\F_{q^a}$, then $M$ has an $ak$-linear representation over $\F_q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The map $\kappa$ is an $\F_q$-linear bijection, so it suffices to show that $V$ has dimension $a\delta$ as a vector space over $\F_q$. Let $v_1,\dots,v_\delta$ be a basis of $V$ over $\F_{q^a}$. The $a\delta$ vectors $\omega_iv_j$ span $V$ over $\F_q$, because every $v\in V$ is $\sum_jc_jv_j$ with $c_j\in\F_{q^a}$, and $c_j=\sum_ic_{ij}\omega_i$ with $c_{ij}\in\F_q$. They are linearly independent over $\F_q$: if $\sum_{i,j}c_{ij}\omega_iv_j=0$ with $c_{ij}\in\F_q$, then $\sum_j\big(\sum_ic_{ij}\omega_i\big)v_j=0$, so $\sum_ic_{ij}\omega_i=0$ for every $j$, and all $c_{ij}$ vanish.

(b) For each $e$, let $\widetilde\Phi_e$ be the matrix over $\F_q$ whose $ak$ columns are the vectors $\kappa(\omega_i\phi)$, where $\phi$ runs over the $k$ columns of $\Phi_e$ and $i=1,\dots,a$. By the proof of (a), $\colsp(\widetilde\Phi_e)=\kappa(V_e)$, where $V_e$ is the $\F_{q^a}$-column space of $\Phi_e$. For $X\subseteq E$, the sum $V_X=\sum_{e\in X}V_e$ is an $\F_{q^a}$-subspace of dimension $k\,\rk_M(X)$, and $\colsp(\widetilde\Phi_X)=\sum_{e\in X}\kappa(V_e)=\kappa(V_X)$. By (a), $\rank(\widetilde\Phi_X)=ak\,\rk_M(X)$.
\end{proof}

\section*{AI Disclosure}

The research questions studied in this paper were posed by the author, and the results were discovered in conversations prompted by the author with Claude Opus 5.5 and 5.6. Claude was also used for drafting and editing the text and the proofs. 

\section*{Acknowledgements}

The author is supported by grant 2025 SGR 01676 from the Government of Catalonia and by the project MATSE PID2024-156636NB-C22 funded by MCIN/AEI/10.13039/501100011033.

\bibliographystyle{alpha}
\bibliography{bib}

@string{EUROCRYPT19 = {EUROCRYPT 2019}}

@string{ccc93 = {8th Structure in Complexity Theory}}

@string{crypto84 = {CRYPTO '84}}

@string{CRYPTO21 = "CRYPTO 2021"}

@string{dcoc = {Designs, Codes and Cryptography}}

@string{eprint = {IACR Cryptology ePrint Archive}}

@string{ecrypt94 = {EUROCRYPT '94}}

@string{ieee-it = {IEEE Trans. on Information Theory}}

@string{jcmcc = {Journal of Combin. Math. and Combin. Comput.}}

@string{jcryptology = {J. of Cryptology}}

@string{jcss = {J. of Computer and System Sciences}}

@string{lncs = {LNCS}}

@string{springer = {Springer-Verlag}}

@string{tcc05 = {Proc. of the Second Theory of Cryptography Conference -- TCC 2005}}

@string{tcc08 = {Proc. of the Fifth Theory of Cryptography Conference -- TCC 2008}}

@inproceedings{BBPT14,
  author    = {Amos Beimel and
               Aner Ben{-}Efraim and
               Carles Padr{\'{o}} and
               Ilya Tyomkin},
  title     = {Multi-linear Secret-Sharing Schemes},
  booktitle = {{TCC}
               2014},
  series    = {LNCS},
  volume    = {8349},
  pages     = {394--418},
  year      = {2014},
}

@inproceedings{AA18,
  author    = {Benny Applebaum and
               Barak Arkis},
  title     = {On the Power of Amortization in Secret Sharing: $d$-Uniform Secret Sharing
               and {CDS} with Constant Information Rate},
  booktitle = {TCC 2018},
  series    = {LNCS},
  volume    = {11239},
  pages     = {317--344},
  year      = {2018},

}

@inproceedings{PR18,
  author    = {Toniann Pitassi and
               Robert Robere},
  title     = {Lifting {N}ullstellensatz to monotone span programs over any field},
  booktitle = {50th STOC},
  pages     = {1207--1219},
  year      = {2018},
}

@inproceedings{ABFNP19,
  author    = {Benny Applebaum and
               Amos Beimel and
               Oriol Farr{\`{a}}s and
               Oded Nir and
               Naty Peter},
  title     = {Secret-Sharing Schemes for General and 
                Uniform Access Structures},
  booktitle     = EUROCRYPT19,
  series    = LNCS,
  volume    = {11478},
  pages     = {441--471},
  year      = {2019},
}

@inproceedings{LV18,
    author = {Tianren Liu and
               Vinod Vaikuntanathan},
    title = {Breaking the Circuit-Size Barrier in Secret Sharing},
    booktitle = {50th STOC},	
	pages     = {699--708},
    year = {2018},
}

@inproceedings{BFMP17,
    author    = {Amos Beimel and
                 Oriol Farr{\`{a}}s and
                 Yuval Mintz and
                 Naty Peter},
	  title = {Linear Secret-Sharing Schemes for Forbidden Graph Access Structures},
    series = LNCS,
		volume = {10678},
		pages = {394--423},
		booktitle = {{TCC} 2017},
	  year = {2017}}

@inproceedings{Bla79,
	Author = {Blakley, George Robert},
	Booktitle = {Proc. of the 1979 AFIPS National Computer Conference},
	Pages = {313-317},
	tttSeries = {AFIPS Conference proceedings},
	Title = {Safeguarding Cryptographic Keys},
	ttteditor = {R. E. Merwin and J. T. Zanca and M. Smith},
	Volume = {48},
	Year = {1979}}

@article{BC94,
	Author = {Amos Beimel and Benny Chor},
	Journal = IEEE-IT,
	Number = {3},
	Pages = {786--794},
	Title = {Universally ideal secret-sharing schemes},
	Volume = {40},
	Year = {1994}}

@article{BD91,
	Author = {Ernest F. Brickell and Daniel M. Davenport},
	Journal = Jcryptology,
	Pages = {123-134},
	Title = {On the Classification of Ideal Secret Sharing Schemes},
	Volume = {4},
	Year = {1991}}

@article{BDSV95,
	Author = {Blundo, C. and D{e S}antis, A. and Stinson, D. R. and Vaccaro, U.},
	Journal = Jcryptology,
	Number = {1},
	Pages = {39-64},
	Title = {Graph Decomposition and Secret Sharing Schemes},
	Volume = {8},
	Year = {1995}}

@inproceedings{BF20,
  author    = {Amos Beimel and
               Oriol Farr{\`{a}}s},
  title     = {The Share Size of Secret-Sharing Schemes for Almost All Access Structures
               and Graphs},
  booktitle = { {TCC} 2020},
  series    = {LNCS},
  volume    = {12552},
  pages     = {499--529},
  year      = {2020},
}

@article{BGW99,
	Author = {L{\'{a}}szl{\'{o}} Babai and
               Anna G{\'{a}}l and
               Avi Wigderson},
	Journal = {Combinatorica},
	Number = {3},
	Pages = {301-319},
	Title = {Superpolynomial Lower Bounds for Monotone Span Programs},
	Volume = {19},
	Year = {1999}}

@inproceedings{BI93,
  author    = {Michael Bertilsson and
               Ingemar Ingemarsson},
  title     = {A Construction of Practical Secret Sharing Schemes using Linear Block
               Codes},
  booktitle = {AUSCRYPT '92},
  series    = {LNCS},
  volume    = {718},
  pages     = {67--79},
  year      = {1992},
  ttturl       = {https://doi.org/10.1007/3-540-57220-1\_53},
  tttdoi       = {10.1007/3-540-57220-1\_53},
  tttbiburl    = {https://dblp.org/rec/bib/conf/asiacrypt/BertilssonI92},
  bibsource = {dblp computer science bibliography, https://dblp.org}
}

@inproceedings{BLP08,
	Author = {Amos Beimel and N. Livne and C. Padr{\'o}},
	Booktitle = TCC08,
	Pages = {194--212},
	Series = LNCS,
	Title = {Matroids Can Be Far From Ideal Secret Sharing},
	editor = {R. Canetti},
	Volume = {4948},
	Year = {2008}}

@article{BO11,
author = {Beimel, A. and Orlov, I.},
journal = {IEEE Trans. Inform. Theory},
pages = {5634--5649},
title = {Secret Sharing and Non-{S}hannon Information Inequalities},
volume = {57},
year = {2011},
}

@inproceedings{BP08,
	Author = {Amos Beimel and A. Paskin},
	Booktitle = {Proc. of the Sixth Conference on Security and Cryptography for Networks},
	Pages = {172--184},
	Publisher = {Springer-Verlag},
	Series = LNCS,
	Title = {On linear secret sharing for connectivity in directed graphs},
	editor = {R. Ostrovsky and R. De Prisco and I. Visconti},
	Volume = {5229},
	Year = {2008}}

@misc{BR89,
	Author = {Benaloh, J. and Rudich, S.},
	Title = {Private Communication},
	Year = {1989}}

@inproceedings{BTW05,
	Author = {Amos Beimel and Tamir Tassa and Enav Weinreb},
	Booktitle = TCC05,
	Pages = {600-619},
	Publisher = Springer,
	Series = LNCS,
	Title = {Characterizing Ideal Weighted Threshold Secret Sharing},
	Volume = {3378},
	Year = {2005}}

@article{Bri89,
	Author = {Ernest F. Brickell},
	Journal = JCMCC,
	Pages = {105-113},
	Title = {Some Ideal Secret Sharing Schemes},
	Volume = {6},
	Year = {1989}}

@inproceedings{Csi94,
  author    = {L{\'a}szl{\'o} Csirmaz},
  editor    = {A. De Santis},
  title     = {The Size of a Share Must Be Large},
  booktitle = {EUROCRYPT '94},
  series    = {LNCS},
  volume    = {950},
  pages     = {13--22},
  publisher = {Springer-Verlag},
  year      = {1994},
  url       = {https://doi.org/10.1007/BFb0053420},
  doi       = {10.1007/BFb0053420},
  bibsource = {dblp computer science bibliography, https://dblp.org}
}

@inproceedings{Dij94,
	Author = {Dijk, Marten van},
	Booktitle = ECRYPT94,
	Pages = {23-34},
	Publisher = Springer,
	Series = LNCS,
	Title = {A Linear Construction of Perfect Secret Sharing Schemes},
	editor = {A. {De Santis}},
	Volume = {950},
	Year = {1995}}

@article{FMP12,
	Author = {Oriol Farr{\`{a}}s and Jaume Mart{\'{\i}}{-}Farr{\'{e}} and Carles Padr{\'{o}}},
	Journal = {J. Cryptology},
	Number = {3},
	Pages = {434--463},
	Title = {Ideal Multipartite Secret Sharing Schemes},
	Volume = {25},
	Year = {2012}
}

@article{FKMP20,
	author = {Oriol Farr\`as and Tarik Kaced and Sebasti\`a Mart\'{\i}n and Carles Padr\'o},
	journal = {IEEE Transactions on Information Theory},
	title = {Improving the Linear Programming Technique in the Search for Lower Bounds in Secret Sharing},
   volume       = {66},
  number       = {11},
  pages        = {7088--7100},
  year         = {2020}
}

@article{GIKM00,
	Author = {Yael Gertner and
               Yuval Ishai and
               Eyal Kushilevitz and
               Tal Malkin},
	Journal = {JCSS},
	Number = {3},
	Pages = {592-629},
	Title = {Protecting Data Privacy in Private Information Retrieval Schemes},
	ttttnote = {Conference version in {\em Proc. of the 30th ACM Symp. on the Theory of Computing}, pages 151--160, 1998.},
	Volume = {60},
	Year = {2000}}

@inproceedings{ISN93,
	Author = {Mitsuru Ito and
               Akira Saito and
               Takao Nishizeki},
	Booktitle = {Globecom 87},
	Note = {{Journal version: Multiple assignment scheme for sharing secret. \emph{J. of Cryptology}, 6(1), 15-20, 1993.}},
	Pages = {99-102},
	Title = {Secret Sharing Schemes Realizing General Access Structure},
	Year = {1987}}

@inproceedings{K,
	Author = {Kothari, S. C.},
	Booktitle = CRYPTO84,
	Pages = {231-241},
	Publisher = Springer,
	Series = LNCS,
	Title = {Generalized Linear Threshold Scheme},
	editor = {Blakley, G. R. and Chaum, D.},
	Volume = {196},
	Year = {1985}}

@article{KGH,
	Author = {Ehud D. Karnin and Jonathan W. Greene and Martin E. Hellman},
	Journal = IEEE-IT,
	Number = {1},
	Pages = {35-41},
	Title = {On Secret Sharing Systems},
	Volume = {29},
	Year = {1983}}

@inproceedings{KW93,
	Author = {Mauricio Karchmer and
               Avi Wigderson},
	Booktitle = CCC93,
	Pages = {102-111},
	Title = {On Span Programs},
	Year = {1993}}

@article{MP10,
	Author = {Jaume {Mart{\'\i}-Farr{\'e}} and Carles Padr{\'o}},
	Journal = {J. Mathematical Cryptology},
	Number = {2},
	Pages = {95--120},
	Title = {On secret sharing schemes, matroids and polymatroids},
	Volume = {4},
	Year = {2010}}

@article{Mat99,
	Author = {Franti\v{s}ek {Mat\'{u}\v{s}}},
	Journal = {Discrete Mathematics},
	Pages = {169--194},
	Title = {Matroid representations by partitions},
	Volume = {203},
	Year = {1999}}

@article{PS00,
	Author = {C. Padr{\'o} and G. S{\'a}ez},
	Journal = IEEE-IT,
	Pages = {2596-2605},
	Title = {Secret sharing schemes with bipartite access structure},
	Volume = {46},
	Year = {2000}}

@article{RBG01,
	Author = {Lajos  R\'{o}nyai and L{\'{a}}szl{\'{o}} Babai and Murali K. Ganapathy},
	Journal = {Journal of the AMS},
	Number = {3},
	Pages = {717-735},
	Title = {On the number of zero-patterns of a sequence of polynomials},
	Volume = {14},
	Year = {2001}}

@article{SA98,
	Author = {Juriaan Simonis and Alexei Ashikhmin},
	Journal = DCoC,
	Number = {2},
	Pages = {179-197},
	Title = {Almost Affine Codes},
	Volume = {14},
	Year = {1998}}

@article{Sey92,
	Author = {Paul D. Seymour},
	Journal = {J. of Combinatorial Theory, Series B},
	Pages = {69-73},
	Title = {On Secret-Sharing Matroids},
	Volume = {56},
	Year = {1992}}

@article{Sha79,
	Author = {Adi Shamir},
	Journal = {Communications of the ACM},
	Pages = {612-613},
	Title = {How to Share a Secret},
	Volume = {22},
	Year = {1979}}

@article{Tut58,
	Author = {William T. Tutte},
	Journal = {Transactions of the American Mathematical Society},
	Pages = {144--174},
	Title = {A Homotopy Theorem for Matroids {I, II}},
	Volume = {88},
	Year = {1958}}

@inbook{W,
	Author = {I. Wegener},
	Chapter = {8. Formula size},
	Pages = {235-266},
	Publisher = {B. G. Teubner and John Wiley},
	Series = {Wiley-Teubner Series in Computer Science},
	Title = {{The Complexity of {Boolean} Functions}},
	Year = {1987}}

@article{b,
	Author = {P.~F. Blanchard},
	Journal = {J. Combin. Theory Ser. A},
	Number = {1},
	Pages = {189--195},
	Title = {On regressive {R}amsey numbers},
	Volume = {100},
	Year = {2002}}

@book{c,
	Address = {North-Holland, Amsterdam},
	Author = {C.~Calude},
	Publisher = {Annals of Discrete Mathematics},
	Title = {Theories of computational complexity},
	Volume = {35},
	Year = {1988}}

@article{p,
	Author = {J.~B. Paris},
	Journal = {J. Symbolic Logic},
	Number = {4},
	Pages = {725--731},
	Title = {Some independence results for {P}eano arithmetic},
	Volume = {43},
	Year = {1978}}

@inproceedings{ABNP20,
  author    = {Benny Applebaum and
               Amos Beimel and
               Oded Nir and
               Naty Peter},
  title     = {Better secret sharing via robust conditional disclosure of secrets},
  booktitle = {{52nd STOC}},
  pages     = {280--293},
  year      = {2020},
}

@article{Nel18,
author = {Nelson, Peter},
title = {Almost all matroids are nonrepresentable},
journal = {Bulletin of the London Mathematical Society},
volume = {50},
number = {2},
pages = {245-248},
doi = {10.1112/blms.12141},
url = {https://londmathsoc.onlinelibrary.wiley.com/doi/abs/10.1112/blms.12141},
eprint = {https://londmathsoc.onlinelibrary.wiley.com/doi/pdf/10.1112/blms.12141},
year = {2018}
}

@inproceedings{AN21,
  author    = {Benny Applebaum and
               Oded Nir},
  ttteditor    = {Tal Malkin and
               Chris Peikert},
  title     = {Upslices, Downslices, and Secret-Sharing with Complexity of $1.5$\({}^{\mbox{$n$}}\)},
  booktitle = CRYPTO21, 
  series    = LNCS,
  volume    = {12827},
  pages     = {627--655},
  tttpublisher = Springer,
  year      = {2021},
}

@article{AARV21,
  author    = {Benny Applebaum and
               Barak Arkis and
               Pavel Raykov and
               Prashant Nalini Vasudevan},
  title     = {Conditional Disclosure of Secrets: Amplification, Closure, Amortization,
               Lower-bounds, and Separations},
  journal   = {{SIAM} J. Comput.},
  volume    = {50},
  number    = {1},
  pages     = {32--67},
  year      = {2021},
}

@book{Oxl11,
address = {The Clarendon Press, Oxford University Press, New York},
author = {Oxley, James G.},
edition = {Second},
publisher = {Oxford Science Publications},
title = {Matroid theory},
year = {2011},
}

@article{Ben16,
author = {{Ben-Efraim}, Aner},
journal = {Discrete Mathematics},
number = {8},
pages = {2136--2145},
title = {Secret-sharing matroids need not be algebraic},
volume = {339},
year = {2016},
}

@article{Mat18,
author = {Mat\'u\v{s}, Franti\v{s}ek},
journal = {Combinatorica},
pages = {935--954},
title = {Classes of matroids closed under minors and principal extensions},
volume = {38},
year = {2018},
}

@article{Mat24,
author = {Mat\'u\v{s}, Franti\v{s}ek},
journal = {Proc. Amer. Math. Soc.},
title = {Algebraic matroids are almost entropic},
pages = {1--6},
volume = {152},
year = {2024},
}

@article{Far20,
	author    = {Farr{\`{a}}s, Oriol},
	title     = {Secret sharing schemes for ports of matroids of rank 3},
	journal   = {Kybernetika},
	volume    = {56},
	number    = {5},
	pages     = {903--915},
	year      = {2020},
	url       = {\url{https://doi.org/10.14736/kyb-2020-5-0903}},
}

@article{Pen13,
  author       = {Rudi Pendavingh and
                  Stefan H. M. van Zwam},
  title        = {Skew partial fields, multilinear representations of matroids, and
                  a matrix tree theorem},
  journal      = {Adv. Appl. Math.},
  volume       = {50},
  number       = {1},
  pages        = {201--227},
  year         = {2013},
  url          = {https://doi.org/10.1016/j.aam.2011.08.003},
  doi          = {10.1016/J.AAM.2011.08.003},
  bibsource    = {dblp computer science bibliography, https://dblp.org}
}

@inproceedings{GuRo2019,
	author    = {G\"urpinar, Emirhan and Romashchenko, Andrei},
	title     = {How to Use Undiscovered Information Inequalities: Direct Applications
	of the Copy Lemma},
	booktitle = {{IEEE} International Symposium on Information Theory, {ISIT} 2019,
	Paris, France, July 7-12, 2019},
	pages     = {1377--1381},
	publisher = {{IEEE}},
	year      = {2019},
}

@article{BBFP21,
  author       = {Michael Bamiloshin and
                  Aner Ben{-}Efraim and
                  Oriol Farr{\`{a}}s and
                  Carles Padr{\'{o}}},
  title        = {Common information, matroid representation, and secret sharing for
                  matroid ports},
  journal      = {Des. Codes Cryptogr.},
  volume       = {89},
  number       = {1},
  pages        = {143--166},
  year         = {2021}
}

@techreport{ABL24,
  author       = {Bar Alon and
                  Amos Beimel and
                  Or Lasri},
  title        = {Simplified {PIR} and {CDS} Protocols and Improved Linear Secret-Sharing
                  Schemes},
  institution = eprint,
  journal      = {{IACR} Cryptol. ePrint Arch.},
  year         = {2024},
  number = {2024/1599}
}

@misc{Bei25,
      author = {Amos Beimel},
      title = {Secret-Sharing Schemes for General Access Structures: An Introduction},
      howpublished = {Cryptology {ePrint} Archive, Paper 2025/518},
      year = {2025},
      url = {https://eprint.iacr.org/2025/518}
}

@book{Lidl96, place={Cambridge}, edition={2}, series={Encyclopedia of Mathematics and its Applications}, title={Finite Fields}, publisher={Cambridge University Press}, author={Lidl, Rudolf and Niederreiter, Harald}, year={1996}, collection={Encyclopedia of Mathematics and its Applications}}

@article{GGK00,
  author  = {James F. Geelen and  Albertus M. H. Gerards and Ajai Kapoor},
  title   = {The excluded minors for {GF}(4)-representable matroids},
  journal = {Journal of Combinatorial Theory, Series B},
  volume  = {79},
  number  = {2},
  pages   = {247--299},
  year    = {2000},
  doi     = {10.1006/jctb.2000.1963},
  publisher = {Academic Press}
}

@article{KY26,
      title={On entropic and almost multilinear representability of matroids}, 
      author={Lukas Kühne and Geva Yashfe},
      journal={Duke Mathematical Journal},
      year={2026},
      volume={175},
      number={8},
      pages={1363--1451}
}

@article{KY22,
   title={Representability of matroids by c-arrangements is undecidable},
   volume={252},
   number={1},
   journal={Israel Journal of Mathematics},
   publisher={Springer Science and Business Media LLC},
   author={Kühne, Lukas and Yashfe, Geva},
   year={2022},
   month=sep, pages={95–147} }

@article{BFP25,
title = {A note on extension properties and representations of matroids},
journal = {Discrete Applied Mathematics},
volume = {376},
pages = {270-280},
year = {2025},
issn = {0166-218X},
doi = {https://doi.org/10.1016/j.dam.2025.06.028},
url = {https://www.sciencedirect.com/science/article/pii/S0166218X2500349X},
author = {Michael Bamiloshin and Oriol Farràs and Carles Padró}
}

@article{MR08,
title = {Matroids with nine elements},
journal = {Journal of Combinatorial Theory, Series B},
volume = {98},
number = {2},
pages = {415-431},
year = {2008},
issn = {0095-8956},
doi = {https://doi.org/10.1016/j.jctb.2007.07.005},
url = {https://www.sciencedirect.com/science/article/pii/S0095895607000871},
author = {Dillon Mayhew and Gordon F. Royle}
}

@phdthesis{Boll18,
title = {Frobenius flocks and algebraicity of matroids},
author = "Guus P. Bollen",
year = "2018",
month = dec,
day = "7",
language = "English",
isbn = "978-90-386-4650-3",
publisher = "Technische Universiteit Eindhoven",
type = "{PhD} thesis",
school = "Technische Universiteit Eindhoven",
}

@article{Mat93,
author = {Franti\v{s}ek Mat\'u\v{s}},
title = {Probabilistic Conditional Independence Structures and Matroid Theory: Background},
journal = {International Journal of General Systems},
volume = {22},
number = {2},
pages = {185--196},
year = {1993},
publisher = {Taylor \& Francis},
doi = {10.1080/03081079308935205},
}

@article{Sey79,
title = {Matroid representation over {GF}(3)},
journal = {Journal of Combinatorial Theory, Series B},
volume = {26},
number = {2},
pages = {159-173},
year = {1979},
issn = {0095-8956},
doi = {https://doi.org/10.1016/0095-8956(79)90055-8},
url = {https://www.sciencedirect.com/science/article/pii/0095895679900558},
author = {Paul D. Seymour}
}

@article{Bix79,
title = {On {R}eid's characterization of the ternary matroids},
journal = {Journal of Combinatorial Theory, Series B},
volume = {26},
number = {2},
pages = {174-204},
year = {1979},
issn = {0095-8956},
doi = {https://doi.org/10.1016/0095-8956(79)90056-X},
url = {https://www.sciencedirect.com/science/article/pii/009589567990056X},
author = {Robert E. Bixby}
}

@inproceedings{Rota70,
  title={Combinatorial theory, old and new},
  author={Rota, Gian-Carlo},
  booktitle={Actes du Congres International des Math{\'e}maticiens (Nice, 1970)},
  volume={3},
  pages={229--233},
  year={1970}
}

@article{Zas89,
title = {Biased graphs. {I}. {B}ias, balance, and gains},
journal = {Journal of Combinatorial Theory, Series B},
volume = {47},
number = {1},
pages = {32-52},
year = {1989},
issn = {0095-8956},
doi = {https://doi.org/10.1016/0095-8956(89)90063-4},
url = {https://www.sciencedirect.com/science/article/pii/0095895689900634},
author = {Thomas Zaslavsky}
}

@article{Zas91,
title = {Biased graphs. {II}. {T}he three matroids},
journal = {Journal of Combinatorial Theory, Series B},
volume = {51},
number = {1},
pages = {46-72},
year = {1991},
issn = {0095-8956},
doi = {https://doi.org/10.1016/0095-8956(91)90005-5},
url = {https://www.sciencedirect.com/science/article/pii/0095895691900055},
author = {Thomas Zaslavsky}
}

@article{Zas03,
title = {Biased graphs. {IV}: Geometrical realizations},
journal = {Journal of Combinatorial Theory, Series B},
volume = {89},
number = {2},
pages = {231-297},
year = {2003},
issn = {0095-8956},
doi = {https://doi.org/10.1016/S0095-8956(03)00035-2},
url = {https://www.sciencedirect.com/science/article/pii/S0095895603000352},
author = {Thomas Zaslavsky}
}

@article{Dow73,
title = {A class of geometric lattices based on finite groups},
journal = {Journal of Combinatorial Theory, Series B},
volume = {14},
number = {1},
pages = {61-86},
year = {1973},
issn = {0095-8956},
doi = {https://doi.org/10.1016/S0095-8956(73)80007-3},
url = {https://www.sciencedirect.com/science/article/pii/S0095895673800073},
author = {T.A. Dowling}
}

@article{MB20,
author = {Matúš, František and Ben-Efraim, Aner},
journal = {Kybernetika},
language = {eng},
number = {5},
pages = {934-947},
publisher = {Institute of Information Theory and Automation AS CR},
title = {A note on representing {D}owling geometries by partitions},
url = {http://eudml.org/doc/297015},
volume = {56},
year = {2020},
}

@article{GJ98,
  title={On Matroid Characterization of Ideal Secret Sharing Schemes},
  author={Goli{\'c}, Jovan Dj},
  journal={Journal of Cryptology},
  volume={11},
  number={2},
  pages={75--86},
  year={1998},
  publisher={Springer}
}

@article{GGW14,
  author  = {Geelen, Jim and Gerards, Bert and Whittle, Geoff},
  title   = {Solving {R}ota's Conjecture},
  journal = {Notices of the American Mathematical Society},
  volume  = {61},
  number  = {7},
  pages   = {736--743},
  year    = {2014},
  doi     = {10.1090/noti1139}
}

@article{MPY16,
author = {Mart\'{\i}n, Sebasti\`a and Padr\'o, Carles and Yang, An},
journal = {IEEE Trans. Inform. Theory},
pages = {599--609},
title = {Secret sharing, rank inequalities, and information inequalities},
volume = {62},
year = {2016},
}

@article{PVY13,
author = {Padr\'o, Carles and V\'azquez, Leonor and Yang, An},
journal = {Discrete Applied Mathematics},
pages = {1072--1084},
title = {Finding Lower Bounds on the Complexity of Secret Sharing Schemes by Linear Programming},
volume = {161},
year = {2013},
}

@article{Leh64,
  title={A Solution of the {S}hannon Switching Game},
  author={Lehman, Alfred},
  journal={Journal of the Society for Industrial and Applied Mathematics},
  volume={12},
  number={4},
  pages={687--725},
  year={1964},
  publisher={SIAM},
}

@techreport{KK26,
      title={Four-Entropic Matroids Are Quaternary}, 
      author={Mohammad Hossein Kalantari and Shahram Khazaei},
      year={2026},
      Institution = {arxiv.org},
      number={2608.20553},
      Note = {\url{https://arxiv.org/abs/2608.20553}}
}

@inproceedings{BBFMtech,
  author    = {Amos Beimel and Aner Ben{-}Efraim and Oriol Farr{\`{a}}s and Adriana Moya},
  title     = {Ideal Secret Sharing Schemes over Small Domains},
  booktitle = {{TCC} 2026},
  series    = {LNCS},
  volume    = {17191},
  pages     = {3--37},
  year      = {2026},
}

@techreport{Nir26,
      author = {Oded Nir},
      title = {Resolving the Complexity of Linear Secret Sharing},
      institution = eprint,	
		number = {2026/1667},
      year = {2026},
      Note = {\url{https://eprint.iacr.org/2026/1667}}
}

@article{MP09,
  author  = {Jaume {Mart{\'\i}-Farr{\'e}} and Carles Padr{\'o}},
  title   = {Ideal secret sharing schemes whose minimal qualified subsets have at most three participants},
  journal = {Des. Codes Cryptogr.},
  volume  = {52},
  number  = {1},
  pages   = {1--14},
  year    = {2009}
}

@incollection{Ing71rep,
  author    = {Aubrey W. Ingleton},
  title     = {Representation of matroids},
  booktitle = {Combinatorial Mathematics and its Applications},
  editor    = {D. J. A. Welsh},
  publisher = {Academic Press},
  address   = {London},
  pages     = {149--167},
  year      = {1971}
}

@article{IM75,
  author  = {Aubrey W. Ingleton and R. A. Main},
  title   = {Non-algebraic matroids exist},
  journal = {Bull. London Math. Soc.},
  volume  = {7},
  pages   = {144--146},
  year    = {1975}
}

@article{Kah82,
  author  = {Jeff Kahn},
  title   = {Characteristic sets of matroids},
  journal = {J. London Math. Soc. (2)},
  volume  = {26},
  number  = {2},
  pages   = {207--217},
  year    = {1982}
}

@article{KK82,
  author  = {Jeff Kahn and Joseph P. S. Kung},
  title   = {Varieties of combinatorial geometries},
  journal = {Trans. Amer. Math. Soc.},
  volume  = {271},
  pages   = {485--499},
  year    = {1982}
}

@article{Knu74,
  author  = {Donald E. Knuth},
  title   = {The asymptotic number of geometries},
  journal = {J. Combin. Theory Ser. A},
  volume  = {16},
  pages   = {398--400},
  year    = {1974}
}

@article{BPvdP15,
  author  = {Nikhil Bansal and Rudi A. Pendavingh and Jorn G. van der Pol},
  title   = {On the number of matroids},
  journal = {Combinatorica},
  volume  = {35},
  number  = {3},
  pages   = {253--277},
  year    = {2015}
}

@article{MNWW11,
  author  = {Dillon Mayhew and Mike Newman and Dominic Welsh and Geoff Whittle},
  title   = {On the asymptotic proportion of connected matroids},
  journal = {European J. Combin.},
  volume  = {32},
  number  = {6},
  pages   = {882--890},
  year    = {2011}
}

@article{PvdP15,
  author  = {Rudi Pendavingh and Jorn van der Pol},
  title   = {Counting matroids in minor-closed classes},
  journal = {J. Combin. Theory Ser. B},
  volume  = {111},
  pages   = {126--147},
  year    = {2015}
}

@techreport{DFZ09,
  author      = {Randall Dougherty and Christopher F. Freiling and Kenneth Zeger},
  title       = {Linear rank inequalities on five or more variables},
  institution = {arXiv.org},
  number      = {0910.0284},
  year        = {2009}
}

@incollection{BK94,
  author    = {George R. Blakley and Grigory A. Kabatianskii},
  title     = {Linear algebra approach to secret sharing schemes},
  booktitle = {Error Control, Cryptology, and Speech Compression},
  series    = {LNCS},
  volume    = {829},
  pages     = {33--40},
  publisher = {Springer},
  year      = {1994}
}

@book{GT87,
  author    = {Jonathan L. Gross and Thomas W. Tucker},
  title     = {Topological Graph Theory},
  publisher = {Wiley},
  address   = {New York},
  year      = {1987}
}

@article{Zas82,
  author  = {Thomas Zaslavsky},
  title   = {Signed graphs},
  journal = {Discrete Appl. Math.},
  volume  = {4},
  number  = {1},
  pages   = {47--74},
  year    = {1982}
}

@article{Zas94,
  author  = {Thomas Zaslavsky},
  title   = {Frame matroids and biased graphs},
  journal = {European J. Combin.},
  volume  = {15},
  number  = {3},
  pages   = {303--307},
  year    = {1994}
}

@article{DFP14,
  author  = {Matt DeVos and Daryl Funk and Irene Pivotto},
  title   = {When does a biased graph come from a group labelling?},
  journal = {Adv. in Appl. Math.},
  volume  = {61},
  pages   = {1--18},
  year    = {2014}
}

@article{Bar89,
  author  = {David A. Mix Barrington},
  title   = {Bounded-width polynomial-size branching programs recognize exactly those languages in {NC}$^1$},
  journal = {J. Comput. System Sci.},
  volume  = {38},
  number  = {1},
  pages   = {150--164},
  year    = {1989}
}

@article{Ago13,
  author  = {Ian Agol},
  title   = {The virtual {H}aken conjecture (with an appendix by {I}an {A}gol, {D}aniel {G}roves, and {J}ason {M}anning)},
  journal = {Doc. Math.},
  volume  = {18},
  pages   = {1045--1087},
  year    = {2013}
}

@article{HW08,
  author  = {Fr{\'e}d{\'e}ric Haglund and Daniel T. Wise},
  title   = {Special cube complexes},
  journal = {Geom. Funct. Anal.},
  volume  = {17},
  number  = {5},
  pages   = {1551--1620},
  year    = {2008}
}

@article{Har53,
  author  = {Frank Harary},
  title   = {On the notion of balance of a signed graph},
  journal = {Michigan Math. J.},
  volume  = {2},
  number  = {2},
  pages   = {143--146},
  year    = {1953/1954}
}

@article{Syl1882,
  author  = {James Joseph Sylvester},
  title   = {A word on nonions},
  journal = {Johns Hopkins Univ. Circ.},
  volume  = {1},
  pages   = {241--242},
  year    = {1882}
}

@misc{Wey50,
  author = {Hermann Weyl},
  title  = {{\emph{The Theory of Groups and Quantum Mechanics}}},
  note   = {Translated from the second German edition by H. P. Robertson},
  year   = {1950}
}

@article{Wis04,
  author  = {Daniel T. Wise},
  title   = {Cubulating small cancellation groups},
  journal = {Geom. Funct. Anal.},
  year    = {2004}
}

\end{document}